\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage{lipsum}

\usepackage{amsmath, amssymb,amsfonts,amsthm,mathtools}
\usepackage{xspace,graphicx,relsize,bm,bbm,xcolor}
\usepackage{soul} 

\usepackage{parskip}  

\usepackage{libertine}
\usepackage{libertinust1math}
\usepackage{dsfont}
\usepackage[T1]{fontenc}
\usepackage{enumitem}
\usepackage{nicefrac}
\usepackage{comment}

\usepackage{sepfootnotes}
\newendnotes{x}
\renewcommand\xnotesize\normalsize

\usepackage{hyperref}
\usepackage[margin=1.75cm,bottom=2cm,footskip=9mm]{geometry}
\definecolor{linkcol}{rgb}{0.0,0.55,0.7}
\definecolor{citecol}{rgb}{0.0, 0.6, 0.45}
\definecolor{urlcol}{rgb}{0.7, 0.0, 0.55}
\hypersetup{
	colorlinks,
	linkcolor=teal,
	citecolor=teal,
	urlcolor=teal
}

\usepackage{url}
\usepackage{subcaption}
\usepackage{mleftright}
\usepackage{hyperref}
\usepackage{multirow}
\usepackage{physics}  

\usepackage{algpseudocodex}[indLines = true,italicComments = false]

\usepackage{zref-clever}
\zcsetup{cap = true}
\newcommand{\Cref}{\zcref}

\usepackage{authblk}  

\usepackage{microtype,booktabs,titlesec,tikz,caption}
\usetikzlibrary{positioning,arrows.meta,calc,patterns}
\definecolor{ink}{HTML}{162E42}
\definecolor{teal}{HTML}{006862}
\definecolor{sea}{HTML}{007969}
\definecolor{pale}{HTML}{ECF6F4}
\definecolor{rust}{HTML}{9A432A}
\definecolor{light}{HTML}{F9EBE4}
\definecolor{muted}{HTML}{485E70}
\definecolor{grey}{HTML}{E8EDF1}

\def\01{\{0,1\}}

\let\Pr\relax
\DeclareMathOperator*{\Pr}{Pr}

\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Pset}{\mathcal P}
\renewcommand{\tr}{\operatorname{Tr}}
\newcommand{\tv}{\operatorname{TV}}
\newcommand{\dist}{\operatorname{D}}
\renewcommand{\var}{\operatorname{Var}}
\newcommand{\cov}{\operatorname{Cov}}
\renewcommand{\rank}{\operatorname{rank}}

\renewcommand{\ket}[1]{\lvert #1\rangle}
\renewcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\renewcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\donepf}{\unskip\nobreak\hspace{.3em plus 1fill}\(\square\)}
\newcommand{\C}{\mathcal C}
\newcommand{\M}{\mathcal M}
\newcommand{\QS}{\mathsf{QSZK}}
\newcommand{\NI}{\mathsf{QNISZK}}
\newcommand{\QA}{\mathsf{QEA}}
\newcommand{\A}{\mathcal A}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\up}{\varepsilon_{\mathrm{up}}}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Ber}{\operatorname{Ber}}

\newcommand{\lo}{\varepsilon_{\mathrm{lo}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheoremstyle{mydefinitionsty}
{10pt}
{10pt}
{\itshape}
{}
{\color{ink}}
{.}
{.5em}
{\textbf{\thmname{#1}~\thmnumber{#2} }\thmnote{(#3)}}

\newtheoremstyle{myproblemsty}
{10pt}
{10pt}
{}
{}
{}
{}
{.5em}
{\textbf{\thmname{#1}~\thmnumber{#2}:  }\thmnote{(#3)}\newline}

\newtheoremstyle{mythmsty}
{10pt}
{10pt}
{\itshape}
{}
{\color{ink}}
{.}
{.5em}
{\textbf{\thmname{#1}~\thmnumber{#2} }\thmnote{(#3)}}
\theoremstyle{mythmsty}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\AddToHook{env/theorem/begin}{%
\zcsetup{countertype={theorem=theorem}}}
\AddToHook{env/proposition/begin}{%
\zcsetup{countertype={theorem=proposition}}}
\AddToHook{env/lemma/begin}{%
\zcsetup{countertype={theorem=lemma}}}
\AddToHook{env/corollary/begin}{%
\zcsetup{countertype={theorem=corollary}}}
\AddToHook{env/claim/begin}{%
\zcsetup{countertype={theorem=claim}}}
\AddToHook{env/conjecture/begin}{%
\zcsetup{countertype={theorem=conjecture}}}
\AddToHook{env/fact/begin}{%
\zcsetup{countertype={theorem=fact}}}
\zcRefTypeSetup{fact}{
Name-sg = Fact ,
name-sg = fact ,
Name-pl = Facts ,
name-pl = facts ,
}
\zcRefTypeSetup{assumption}{
  Name-sg = Assumption,
  name-sg = assumption,
  Name-pl = Assumptions,
  name-pl = assumptions,
}

\AddToHook{env/question/begin}{%
\zcsetup{countertype={theorem=question}}}

\theoremstyle{mydefinitionsty}
\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/definition/begin}{%
\zcsetup{countertype={theorem=definition}}}
\AddToHook{env/notation/begin}{%
\zcsetup{countertype={theorem=notation}}}
\AddToHook{env/example/begin}{%
\zcsetup{countertype={theorem=example}}}
\AddToHook{env/assumption/begin}{%
\zcsetup{countertype={theorem=assumption}}}
\AddToHook{env/remark/begin}{%
\zcsetup{countertype={theorem=remark}}}

\theoremstyle{myproblemsty}

\AddToHook{env/problem/begin}{%
\zcsetup{countertype={theorem=problem}}}

\numberwithin{equation}{section}

\title{The computational cost of constructing Pauli boxes}

\author[1,2]{Sofiene Jerbi}
\affil[1]{Dahlem Center for Complex Quantum Systems, Freie Universit\"{a}t Berlin, Germany}
\affil[2]{Helmholtz-Zentrum Berlin f{\"u}r Materialien und Energie, Germany}

\titleformat{\section}{\bfseries\color{ink}\Large}{\textcolor{teal}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{14pt plus 2pt}{6pt}
\titleformat{\subsection}{\bfseries\color{teal}\large}{\thesubsection}{.65em}{}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt}{3pt}
\newcommand{\parthead}[2]{\section{#2}\markright{#1}}
\newcommand{\hd}[1]{\par\addvspace{4pt}\textbf{#1.}\enspace\ignorespaces}
\newcommand{\step}[1]{\par\addvspace{4pt}\emph{#1.}\enspace\ignorespaces}
\newenvironment{aside}[1]{\par\addvspace{5pt}\begingroup\small\color{ink}
  \leftskip=1em\relax\rightskip=.3em\relax\noindent
  {\bfseries\color{teal}#1.}\enspace}{\par\endgroup\addvspace{4pt}}

\date{\today}

\begin{document}
\maketitle

\begin{abstract}
\noindent Can we discard the copies of an unknown quantum state \(\rho\) today and still estimate any Pauli expectation tomorrow? A Pauli box is a short classical program that answers all these queries to additive error \(\eps>0\). A previous result from King \emph{et al.} \cite{king} shows that, for any constant error \(\eps>0\), such a Pauli box exists, but its construction takes exponential processing time in the number of qubits of \(\rho\). For every \(\eps \gtrsim 0.779944\), we give a uniform polynomial-time construction using \(O(n)\) copies of an arbitrary \(n\)-qubit state. Bell measurements give the Pauli magnitudes, while a single commuting measurement based on a self-orthogonal code preserves the signs. In the opposite direction, assume Learning Parity with Noise (LPN) at rate \(\nu\) is hard with a quantum statistical zero-knowledge oracle (i.e., $\mathsf{LPN}(\nu)\notin\mathsf{BPP}^{\QS}$). Then, for every fixed error below \((1-2\nu)/\sqrt2\), we rule out every polynomial-time construction, even for separable states with one nontrivial Pauli coefficient. The lower bound allows unbounded decoding time and even a small linear number of qubits to be retained in memory. For adaptive Clifford measurements, ordinary classical LPN hardness (i.e., $\mathsf{LPN}(\nu)\notin\mathsf{BPP}$) suffices and gives the bound \((1-2\nu)/2\). We conjecture that the threshold for efficient construction is \(1/\sqrt2\).
\end{abstract}

\vspace{0.5em}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\small,>=Latex,
 phase/.style={font=\sffamily\bfseries\footnotesize,text=teal},
 stage/.style={rounded corners=2pt,draw=teal!55,fill=pale,align=center,minimum height=1.09cm,text=ink},
 arr/.style={->,draw=muted,line width=.78pt}]
\node[phase,anchor=west] at (0,1.22) {Construction};
\node[phase,anchor=west] at (5.38,1.22) {Stored record};
\node[phase] at (11.41,1.25) {Later query \(Q\)};
\draw[grey,line width=.6pt] (5.17,-1.23)--(5.17,1.39) (9.62,-1.23)--(9.62,1.39);
\foreach \x/\y in {0.39/.20,0.28/.10,0.17/0}{
  \draw[fill=white,draw=teal,rounded corners=1.6pt] (\x,{\y-.41}) rectangle ({\x+.78},{\y+.41});}
\node[text=ink] at (.56,0){\(\rho\)};
\node[text=muted,font=\sffamily\footnotesize] at (.69,-.79){\(t\) copies};
\node[stage,minimum width=2.77cm] (prep) at (3.40,0) {Measure and\\process};
\node[stage,minimum height=.76cm,minimum width=3.12cm] (data) at (7.4,.51) {Classical program \(A\)};
\node[stage,minimum height=.76cm,minimum width=3.12cm,fill=light,draw=rust!70,dashed] (mem) at (7.4,-.54) {Optional \(q\) qubits};
\node[stage,minimum width=2.02cm] (box) at (11.41,0) {\textbf{Pauli box}\\[-1pt]\footnotesize Evaluate};
\draw[arr](1.22,0)--(prep);
\draw[arr](prep.east)--(data.west);
\draw[arr,dashed,rust](prep.east)--(mem.west);
\draw[arr](data.east)--([yshift=5pt]box.west);
\draw[arr,dashed,rust](mem.east)--([yshift=-5pt]box.west);
\draw[arr](11.41,1.04)--(box.north);
\draw[arr](box.east)--(13.17,0);
\node[text=ink,align=center] at (14.33,0) {\(\widehat\mu_Q\)\\\footnotesize\(\approx\tr(\rho Q)\pm\eps\)};
\end{tikzpicture}
\par\vspace{1pt}
{\small\color{muted}\textbf{A Pauli box.} The classical program is reusable. A single query may consume the optional quantum memory.}
\end{center}

\section{Introduction}
\label{sec:introduction}

A laboratory can estimate the expectation of a known Pauli observable by measuring it on independent copies. Suppose instead that the experiment must end before the observable is chosen. A useful record should answer any of the \(4^n\) possible questions, without reserving a copy for each one. The cost of this task has three components. How many copies are needed? How much computation goes into the record? How long does each answer take?

Consider the family
\[
  \rho_{R,b,\gamma}=2^{-n}(I+b\gamma R),\qquad
  R\in\{I,X,Y,Z\}^{\otimes n}\setminus\{I\},\quad b\in\{\pm1\},\quad 0<\gamma<1.
\]
Only \(R\) has a nonzero nonidentity expectation. At fixed known bias \(\gamma\), the label and sign give an exact box in \(2n+1\) bits. A linear number of copies suffices to find them by exhaustive search. Yet showing that it is hard to \emph{find} \(R\) would leave open a program that recognizes the right query when asked, without explicitly learning \(R\) beforehand. We therefore ask whether the record preserves even the sign \(b\) once a decoder is \emph{given} \(R\). This question isolates the cost of constructing the record.

\subsection{Results and assumptions}\label{sec:overview}
Throughout, \(\eps\in(0,1)\) denotes a fixed additive error unless stated otherwise. In Figure~\ref{fig:map}, \(\mathsf{LPN}(\nu)\notin\mathcal Z\) means that algorithms in \(\mathcal Z\) have negligible advantage in distinguishing noisy parity samples at rate \(\nu\) from uniform samples. This is average-case notation. We specify the distributions and the promise-oracle convention in Section~\ref{sec:gap}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\footnotesize]
\def\start{6.80}\def\plotwidth{8.74}
\node[anchor=west,font=\sffamily\bfseries\small,text=ink] at (0,0.5){Constructor and sufficient hypothesis};
\node[anchor=west,font=\sffamily\bfseries\small,text=ink] at (9.60,0.5){Additive error \(\varepsilon\)};
\foreach \x/\lab in {0/0,.25/{.25},.353553/{.354},.5/{.50},.707107/{.707},.779944/{.780},1/1}{
 \draw[muted!25,very thin] ({\start+\plotwidth*\x},-0.18)--({\start+\plotwidth*\x},-4.11);
 \node[font=\sffamily\scriptsize,text=muted] at ({\start+\plotwidth*\x},0.03){\lab};}
\foreach \y in {-.61,-1.69,-2.89}{
 \fill[grey] (\start,\y-.15) rectangle ({\start+\plotwidth},\y+.15);
 \fill[sea] ({\start+\plotwidth*.779944},\y-.15) rectangle ({\start+\plotwidth},\y+.15);
 \draw[sea,fill=white,line width=.9pt] ({\start+\plotwidth*.779944},\y) circle (1.7pt);}
\foreach \y/\fixed/\lim in {-1.69/.25/.5,-2.89/.353553/.707107}{
 \fill[rust] (\start,\y-.15) rectangle ({\start+\plotwidth*\fixed},\y+.15);
 \fill[rust!40] ({\start+\plotwidth*\fixed},\y-.15) rectangle ({\start+\plotwidth*\lim},\y+.15);
 \foreach \x/\lab in {\fixed/{\nu=\tfrac14},\lim/{\nu\downarrow 0}}{
  \draw[rust,fill=white,line width=1.1pt] ({\start+\plotwidth*\x},\y) circle (2.1pt);
  \node[fill=white,inner sep=.65pt,font=\scriptsize,text=rust] at ({\start+\plotwidth*\x},\y+.36){\(\lab\)};}}
\node[anchor=west,font=\sffamily\bfseries\footnotesize,text=ink] at (0,-.46){General polynomial time};
\node[anchor=west,text=muted] at (0,-.81){Unconditional};
\node[anchor=west,font=\sffamily\bfseries\footnotesize,text=ink] at (0,-1.50){Adaptive Clifford};
\node[anchor=west,text=muted] at (0,-1.91){\(\mathsf{LPN}(\nu)\notin\mathsf{BPP}\)};
\node[anchor=west,font=\sffamily\bfseries\footnotesize,text=ink] at (0,-2.67){General poly time (w/ \(q \leq cm\) qubits memory)};
\node[anchor=west,font=\footnotesize,text=muted] at (0,-3.11){\(\mathsf{LPN}(\nu)\notin\mathsf{BPP}^{\QS}\ \text{or}\ \mathsf{LPN}(\nu)\notin\mathsf{BPP}^{\NI}\)};
\draw[muted!35] (0,-3.48)--(15.34,-3.48);
\node[anchor=west,font=\sffamily\bfseries\footnotesize,text=ink] at (0,-3.86){Exponential classical processing};
\node[anchor=west,text=muted] at (0,-4.21){Two-copy Clifford, unconditional};
\fill[sea] (\start,-4.22) rectangle (15.34,-3.84);
\draw[sea,fill=white,line width=.9pt] (\start,-4.03) circle (1.65pt);
\node[text=white] at (10.97,-4.03){Every fixed positive error};
\foreach \x/\col/\name in {0/rust/{Hard at \(\nu=1/4\)},4.12/rust!40/{Extension as \(\nu\downarrow0\)},9.22/grey/{Open},12.01/sea/{Construction}}{
 \fill[\col] (\x,-4.96) rectangle (\x+.40,-4.70);
 \node[anchor=west,text=ink] at (\x+.45,-4.83){\name};}
\end{tikzpicture}
\caption{\textbf{Error regimes with polynomially many copies.} Green gives a construction in the indicated time. The two dots on each hardness row mark strict bounds at noise \(1/4\) and in the limit of arbitrarily small \emph{fixed positive} noise. The light extension requires the corresponding hardness assumptions at those smaller rates. Either oracle assumption in the third row suffices separately. The oracle is available to the LPN distinguisher only. Here \(q\le c n\) qubits may survive construction for one query, with \(c>0\) depending on the parameters. All positive results use classical records. Endpoints are rounded and open. The last row uses King \emph{et al.}~\cite[Corollary 12]{king}.}\label{fig:map}
\end{figure}

\hd{An unconditional construction}
Write \(h_2(u)=-u\log_2u-(1-u)\log_2(1-u)\) for binary entropy, and invert it on \([0,1/2]\). Theorem~\ref{thm:upper} gives a polynomial-time constructor and evaluator for all states whenever
\[
 \eps>\up:=1-2h_2^{-1}(1/2)=0.779944271\ldots .
\]
A nonadaptive Clifford measurement on \(O_\eps(n)\) copies records enough parity information to recover the sign of every large expectation. We rely on an error-correcting code to construct this Clifford measurement, whose central constraint comes from requiring all of its checks to commute and translates in the code being self-orthogonal.

\hd{General polynomial-time measurements}
For fixed \(0<\nu<1/2\), either of the two oracle assumptions in Figure~\ref{fig:map} rules out efficient construction for
\[
 \eps<\lo(\nu):=\frac{1-2\nu}{\sqrt2}.
\]
The lower bound holds with unrestricted decoding and a small linear number of retained qubits. For example, with \(\nu=1/4\), \(\gamma=1/8\) and \(\eps=1/32\) we may retain \(\lfloor n/10\rfloor\) qubits. Theorem~\ref{thm:average} uses quantum statistical zero knowledge (\(\QS\)). Theorem~\ref{thm:qea} uses just one classical query to entropy approximation in quantum noninteractive statistical zero knowledge (\(\NI\)).

\hd{Adaptive Clifford measurements}
Under \(\mathsf{LPN}(\nu)\notin\mathsf{BPP}\), Theorem~\ref{thm:clifford} rules out efficient construction for \(\eps<(1-2\nu)/2\) by classically controlled Clifford circuits with classical output. They can act jointly on all copies. A classical simulation of their transcripts replaces the oracle.

\hd{A common measurement bound}
At the core of these lower bounds is an unconditional information-theoretic result (Theorem~\ref{lem:random}) showing an exponential damping in distinguishability of pair of quantum states after arbitrary classical-output measurements. A measurement receives states encoding a sign, while the labels needed to read the sign arrive only after the measurement. We bound how well any classical record, even supplemented by a small quantum register, can preserve the sign. The result holds for independent sign noise of any fixed bias below \(1/\sqrt2\).

\subsection{On the plausibility of our oracle hardness assumptions}
\label{sec:motivation}

\hd{The role of the oracle}
Ideally, we would like to turn an efficient Pauli-box constructor
into an efficient algorithm for distinguishing planted LPN samples
from uniformly random ones. Our reduction associates with each
sample list two efficiently describable quantum circuits whose
output states are nearly orthogonal in the planted experiment
and nearly identical in the uniform experiment. The difficulty
is that the measurement witnessing their distinguishability
may require knowledge of the unknown LPN secret. A statistical zero-knowledge oracle allows us to detect this
gap directly from the circuit descriptions, either through
trace distance ($\QS$) or through entropy ($\NI$).
The price is a stronger computational assumption on LPN.
For adaptive Clifford measurements, the stabilizer formalism
allows us to evaluate the relevant measurement transcript
probabilities efficiently, removing the need for the oracle.

\hd{The complexity of LPN across noise regimes}
Standard LPN at a constant noise rate $0<\nu<1/2$ is widely
conjectured to resist even certain subexponential-time
algorithms. Whether considerably more powerful computational
models can solve it remains poorly understood. In particular,
we know of no inclusion of constant-noise LPN in either
$\mathsf{BPP}^{\mathsf{SZK}}$ or
$\mathsf{BPP}^{\QS}$~\cite{bf,dj}.
The situation changes considerably at extremely low noise
rates. Brakerski \emph{et al.}~\cite{blvw} show that LPN at noise rate
$\nu=O(\log^2 m/m)$ lies in
$\mathsf{BPP}^{\mathsf{SZK}}$. However, this regime also
admits quasipolynomial-time algorithms without any
oracle~\cite{dj}.
An interesting intermediate situation arises when one
modifies the distribution of the public matrix.
Dao and Jain~\cite{dj} introduce Dense-Sparse LPN, a
structured variant in which the public matrix is the product of a random dense matrix and a random sparse
matrix. Their assumption lies in
$\mathsf{BPP}^{\mathsf{SZK}}$, and hence in
$\mathsf{BPP}^{\QS}$~\cite{sv,watrous}, while remaining conjecturally subexponentially hard for suitable
parameters. This illustrates that substantial computational
hardness can coexist with efficient solvability given a
statistical zero-knowledge oracle.

\hd{A cryptographic motivation}
For over two decades, the simplicity of LPN has made it an attractive foundation for lightweight authentication
and encryption~\cite{jw,grs}. Extending its applications
to more sophisticated cryptographic primitives has proved
considerably more challenging. One particularly relevant
obstacle concerns primitives with \emph{lossy} properties,
whose security is intimately connected to the complexity
of statistical zero knowledge~\cite{bf,dj}.\\[0.25em]
Consider, for example, lossy public-key encryption. Such a
scheme admits two computationally indistinguishable types
of public keys. Under an ordinary key, encryptions of two
distinct messages have nearly disjoint distributions,
since decryption recovers the message. Under a lossy key,
these distributions are statistically close. Given the
public key, anyone can describe the two encryption circuits.
An $\mathsf{SZK}$ oracle can therefore distinguish the two
types of keys~\cite{sv}. Consequently, a classical black-box security reduction
basing such a primitive on standard LPN would place the
corresponding LPN problem in
$\mathsf{BPP}^{\mathsf{SZK}}$~\cite{bf,dj}.
This observation helps explain why the absence of such
an inclusion has been viewed as a barrier to constructing
lossy cryptography from standard LPN.\\[0.25em]
By contrast, suitable decisional versions of Learning
with Errors (LWE) are known to lie in
$\mathsf{SZK}$~\cite{blvw}. Both LWE and Dense-Sparse LPN
support constructions of lossy trapdoor
functions~\cite{peiw,dj}, a powerful primitive with numerous
cryptographic applications.
An efficient reduction of constant-noise LPN to statistical
distinguishability would therefore be of independent
cryptographic interest. Depending on the structure of the
reduction, it could suggest new approaches to constructing
lossy primitives from standard LPN. Class membership alone,
however, does not imply the existence of such constructions.\\[0.25em]
Our oracle hardness hypotheses are motivated by this
long-standing gap in the cryptographic literature.
Extending the conjectured hardness to quantum statistical
zero-knowledge oracles is an additional assumption, whose
necessity for our general lower bounds remains an
interesting open question.

\subsection{Relation to previous work}

Aaronson's shadow tomography problem asks whether the outcome
probabilities of many specified measurements can be estimated
simultaneously from few copies of an unknown quantum
state~\cite{aaronson}. Applied to the family of all Pauli
observables, this result establishes that polynomially many
copies suffice, while leaving open whether the resulting
information can be extracted and organized into an efficiently
queryable representation in polynomial time.
Classical shadows~\cite{hkp} provide efficient constructions
for several important families of observables, including
local observables. However, their sample complexity depends
on the measurement ensemble and the observables of interest,
and the standard constructions require exponentially many
copies to estimate arbitrary Pauli expectations.

A complementary line of work investigates how the sample
complexity of quantum learning depends on the measurement
resources available to the learner. Huang \emph{et al.}~\cite{huang}
and Chen \emph{et al.}~\cite{chen} establish exponential
separations between learning protocols with and without
quantum memory, while Chen, Gong and Ye~\cite{cgy} characterize
sample complexity tradeoffs for Pauli estimation under
various measurement restrictions. These results leave open
whether a computational obstruction persists when the learner
is allowed arbitrary collective measurements on polynomially
many copies. This is precisely the regime we investigate.
In particular, when we impose a bound on quantum memory,
it concerns only the quantum information retained
\emph{after} construction, with no restriction on the
polynomial amount of quantum memory used during construction.

King, Gosset, Kothari and Babbush~\cite{king} address the closest formulation. Their Theorem~7 learns the entire list of Pauli expectations using \(O(n\log(n/\eps)/\eps^4)\) copies in time polynomial in \(2^n,1/\eps\). Their Corollary~12 gives rapid retrieval from a polynomial-size classical description for fixed positive error using two-copy Clifford measurements and \(2^{O(n)}\) construction time. This distinction matters because explicitly writing all \(4^n\) answers takes exponential time. Here the output is a program, and the cost in question is that of producing it.

A difference in quantifiers separates our computational question from a sample lower bound. After an efficient measurement the distribution of the classical record might still contain the answer in a form that is expensive to decode. Our conditional argument rules out even that possibility at the hidden query. It does so by comparing the distributions of records generated for opposite signs. The strength of the oracle hypothesis is the price of detecting this comparison for a general constructor.

The coding argument used in the positive result draws on self-orthogonal codes in quantum error correction~\cite{css} and polynomial evaluation codes~\cite{rs}. We use them to protect the outcome of an odd parity test selected by a later query. The lower bound uses a finite-field intersection argument related to Golovnev and Haviv~\cite{gh} and a comparison of measurement norms in the spirit of Matthews, Wehner and Winter~\cite{mww}. We derive the quantitative versions we need.

\hd{Organization}
Section~\ref{sec:basics} gives the model and elementary benchmarks. Section~\ref{sec:upper} proves the efficient construction. Sections~\ref{sec:gap} and~\ref{sec:oracles} isolate a common distinction between two experiments and give three ways of detecting it. Sections~\ref{sec:dual}--\ref{sec:memory} prove the underlying measurement bound. The appendices supply the coding details, the localization argument the two oracle protocols and the reduction to uniform Pauli labels.

\parthead{Model and benchmarks}{Pauli boxes and the cost of a sign}\label{sec:basics}

\subsection{The output of a constructor}
Let \(\Pset_n=\{I,X,Y,Z\}^{\otimes n}\) be the unsigned Hermitian Pauli strings and put \(\mu_Q=\tr(\rho Q)\). We count a query by its \(2n\)-bit label. A sign on the query can be handled by changing the sign of the answer.
\begin{definition}[Pauli box]\label{def:pauli-box}
An \(\eps\)-box for \(\rho\) is a classical string \(A\) and a fixed evaluation procedure such that
\[
  \max_{Q\in\Pset_n}\left|\mathrm{Eval}(A,Q)-\mu_Q\right|\le\eps.
\]
We require polynomial description length and polynomial evaluation time in \(n,1/\eps\). A constructor receives independent copies of \(\rho\) and succeeds if its output is an \(\eps\)-box with probability at least \(2/3\), for each input state.
\end{definition}

Efficiency of construction means uniform polynomial time, including measurements, preparation of auxiliary registers and all processing. Uniformity means that one classical polynomial-time algorithm generates the circuits, over a fixed universal gate set containing Clifford gates. The query arrives after the input copies have been discarded. We can pad to a fixed polynomial copy bound \(t\), discarding unused copies. In lower bounds, we relax the task to one later query. The decoder may be randomized, spend unbounded time and, where specified, consume an additional \(q\)-qubit register. There is no shared side information or prior entanglement with the decoder.

\hd{Labels and parities}
We use the single-qubit matrices
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&-i\\ i&0\end{pmatrix},\qquad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Represent \(P_p\) by \(p=(x,z)\in\F^{2n}\), with local factors \(i^{x_jz_j}X^{x_j}Z^{z_j}\). For \(p'=(x',z')\) put \([p,p']=x\cdot z'+z\cdot x'\) over \(\F\). Then \(P_pP_{p'}=(-1)^{[p,p']}P_{p'}P_p\). For a mask \(w\in\F^t\) define \(P^w=\bigotimes_{i=1}^t P^{w_i}\), with \(P^0=I\) on one register. The label \(p\) chooses an observable within a copy. The mask \(w\) chooses the copies on which to use it. Moving one such operator past another gives
\begin{equation}\label{eq:masks}
 P_p^w P_{p'}^{w'}=(-1)^{[p,p'](w\cdot w')}P_{p'}^{w'}P_p^w .
\end{equation}
The dot product is the parity of the overlap of the two supports. We write \([t]=\{1,\ldots,t\}\) and identify a subset of positions with its binary indicator vector, extending a mask by zero when specified.

\hd{Measurements and distances}
A classical outcome \(a\) of a measurement has a positive semidefinite effect \(M_a\), with \(\sum_a M_a=I\) and probability \(\tr(M_a\rho)\). For distributions let \(\tv(p,q)=\frac12\sum_x|p_x-q_x|\). For states let \(\dist(\rho,\sigma)=\frac12\norm{\rho-\sigma}_1\), where the trace norm sums singular values. On Hermitian matrices this is the sum of absolute eigenvalues. The operator norm \(\norm{\cdot}_\infty\) is the largest singular value. If \(H=\rho-\sigma\), its positive and negative parts have equal trace. Diagonalizing \(H\) proves
\[
 \dist(\rho,\sigma)=\max_{0\le M\le I}\tr(MH)
 =\tfrac12\max_{-I\le B\le I}\tr(BH).
\]
Choose the positive spectral projector or the spectral sign, respectively. Thus the optimal probability of identifying a fair binary alternative is \((1+\dist)/2\). The same proof applies to classical distributions. Processing cannot increase distance since any test after processing is a test on the input. Classical flags give block diagonal matrices, whose trace norms add. Finally, tensoring with a fixed state preserves trace norm by multiplying singular values. Replacing factors one at a time therefore bounds the distance of two product states by the sum of their individual distances.

\subsection{What Bell measurements record}\label{sec:bell}
Take two fresh copies. On each pair of corresponding qubits measure the commuting observables \(X\otimes X\) and \(Z\otimes Z\). Their simultaneous eigenbasis is the Bell basis. A controlled-NOT from the first to the second qubit followed by a Hadamard on the first and computational-basis measurements implements this measurement, as one sees by conjugating the two measured \(Z\)'s backwards.

If the two recorded signs are \(u,v\), the sign of \(Y\otimes Y\) is \(-uv\) because \((X\otimes X)(Z\otimes Z)=-Y\otimes Y\). The sign for identity is \(1\). Multiplying the appropriate signs across qubits gives a value \(L_Q\in\{\pm1\}\) for every \(Q\). It has expectation
\[
 \E L_Q=\tr((Q\otimes Q)(\rho\otimes\rho))=\tr(Q\rho)^2=\mu_Q^2 .
\]
Thus one pair supplies a statistic for every label. The sign of \(\mu_Q\) has disappeared.

\begin{lemma}[Magnitude estimates]\label{lem:bell}
For \(0<\delta,\zeta<1\), there is a classical record obtained by Bell measurements on \(O((n+\log(1/\zeta))/\delta^4)\) copies which, with probability \(1-\zeta\) or greater, provides \(u_Q\) satisfying \(\big|u_Q-|\mu_Q|\big|\le\delta\) simultaneously for all \(Q\). Construction and query time are polynomial in these parameters.
\end{lemma}
\begin{proof}
For independent signs \(U_1,\ldots,U_N\), their sample mean deviates from its mean by at least \(a>0\) with probability at most \(2\exp(-Na^2/2)\). Indeed, the second derivative of \(\log\E e^{zU_i}\) is the variance under probabilities proportional to \(e^{zU_i}\), hence is at most one. Integrating twice gives \(\E e^{z(U_i-\E U_i)}\le e^{z^2/2}\). Multiply over \(i\), apply Markov's inequality at \(z=a\), and repeat for \(-U_i\). A one-sided bound omits the factor two. Logarithms in exponential estimates are natural unless a base is given.

Apply this estimate with \(a=\delta^2\) and take a union bound over the \(4^n\) possible labels. The evaluator averages the signs \(L_Q\) from the stored outcomes, clips the result to \([0,1]\) and takes its square root. The inequality \(|\sqrt{x}-\sqrt{y}|\le\sqrt{|x-y|}\) proves the claim. One can halve the working tolerance and round the output to leave room for finite precision.
\end{proof}

\subsection{One hidden Pauli and one hidden sign}\label{sec:family}
The following family lets us separate the effort of \emph{writing down} a box from the effort of \emph{learning} it. Fix a known bias \(0<\gamma<1\). Choose a nonidentity Pauli \(R\) on \(n\) qubits and a sign \(b\). With \(D=2^n\), set
\[
  \rho_{R,b,\gamma}=\frac{I+b\gamma R}{D}.
\]

\hd{What the box must remember}
A nonidentity single-qubit Pauli has trace zero, and traces multiply under tensor products. In particular, \(\tr(QQ')=D\one_{Q=Q'}\) for our unsigned Pauli labels. Expanding the trace now gives the entire answer function,
\[
 \tr(\rho_{R,b,\gamma}Q)
 =D^{-1}\tr Q+b\gamma D^{-1}\tr(RQ)
 =\begin{cases}
  1& Q=I,\\
  b\gamma& Q=R,\\
  0&\text{otherwise}.
 \end{cases}
\]
For example, if \(R=X\otimes Z\) and \(b=-1\), the query \(X\otimes Z\) returns \(-\gamma\) and \(Z\otimes X\) returns zero. The program stores \(R\) and \(b\) in \(2n+1\) bits and evaluates the three cases in linear time. We regard the fixed bias as specified in advance, with an exact representation for the exact-box statement.

There are two accuracy scales. If \(\eps<\gamma/2\), exhaustive evaluation identifies \(R\) by looking for the unique nonidentity answer of magnitude greater than \(\gamma/2\). For the larger range \(\eps<\gamma\), the answer at the \emph{given} query \(R\) still has sign \(b\). We will use the latter implication.

\hd{Why this is a physical state}
The eigenvalues of \(R\) are \(+1\) and \(-1\), each with multiplicity \(D/2\) since \(R\) is traceless. Thus the eigenvalues of the state are \((1+\gamma)/D\) and \((1-\gamma)/D\). They are positive and sum with multiplicities to one. Each local Pauli has a single-qubit eigenbasis. Taking their tensor product, with an arbitrary basis at identity factors, diagonalizes \(R\). In this basis, the state is a probability mixture of product vectors, so it is fully separable.

\hd{Preparing a copy when the labels are known}
The total probability of the eigenspace with \(R\)-eigenvalue \(a\in\{\pm1\}\) is \((1+b\gamma a)/2\). Draw \(a\) according to these probabilities. Pick one nonidentity position as a pivot, sample the other basis bits uniformly and set the pivot bit so that the local eigenvalues multiply to \(a\). This samples uniformly within the desired eigenspace. For \(X\otimes Z\), for instance, choose the \(X\)-sign fairly and multiply it by \(a\) to obtain the \(Z\)-sign. Only classical parity and single-qubit basis changes are needed. The rule also works at biases \(0,1\) and is efficient for the fixed dyadic biases used in the circuits.

\hd{What an exhaustive learner does}
The Bell record of Section~\ref{sec:bell} contains a signal at \(R\) of size \(\gamma^2\), independent of \(b\). Search that record for \(R\), then spend fresh copies to learn \(b\). The following calculation places the exponential cost in the search alone.

\begin{proposition}[Exhaustive construction]\label{prop:exhaustive}
For a fixed specified bias \(0<\gamma<1\), \(O(n)\) copies and measurements on at most two copies at a time suffice to construct an exact box for this family with probability at least \(2/3\). Only the classical search takes exponential time.
\end{proposition}
\begin{proof}
For \(0<\zeta<1\), take
\[
 N=\left\lceil 8\gamma^{-4}\log(4\cdot4^n/\zeta)\right\rceil
\]
independent pairs. With probability at least \(1-\zeta/2\), every nonidentity empirical mean is within strictly less than \(\gamma^2/2\) of its expectation. This follows by the union bound, which needs no independence across candidates. Enumerate them and select the unique one above \(\gamma^2/2\), reporting failure if there is no unique choice.

On fresh copies measure the selected Pauli and take the majority sign. Given correct selection, the signed mean is \(\gamma\), so \(\lceil 2\gamma^{-2}\log(2/\zeta)\rceil\) copies suffice to make the probability of failure at most \(\zeta/2\). Thus with probability \(1-\zeta\) the resulting box is exact. For fixed \(\gamma,\zeta\), the measurement work is polynomial, the copy count is \(O(n)\), and straightforward enumeration costs \(O(4^n n N)\) classical operations.
\end{proof}

\begin{aside}{A compact representation for low purity}
For any state, \(\sum_Q\mu_Q^2=2^n\tr(\rho^2)\) by orthogonality. Run the full-list algorithm of~\cite[Theorem 7]{king} to error \(\eps/4\) and store estimates of magnitude at least \(3\eps/4\) in a sorted dictionary. An omitted answer is within \(\eps\) of zero and every retained one has true magnitude at least \(\eps/2\). Thus at most \(4\cdot2^n\tr(\rho^2)/\eps^2\) entries suffice. This yields rapid retrieval at inverse-polynomial error whenever \(2^n\tr(\rho^2)\) is polynomial, including the family above where it equals \(1+\gamma^2\).
\end{aside}

\parthead{Efficient construction}{Efficient construction at coarse accuracy}\label{sec:upper}
We have seen how to estimate the magnitude of every Pauli expectation. If the magnitude is small enough, returning zero is already accurate. Our remaining task is therefore quite specific. From a second block of copies, we must produce \emph{one} classical record that can supply the sign of any large expectation.

\begin{theorem}[Uniform upper bound]\label{thm:upper}
For every fixed \(\up<\eps<1\), one can construct an \(\eps\)-box for every \(n\)-qubit state in polynomial time from \(O_\eps(n)\) copies. The measurements are nonadaptive Clifford measurements and the evaluator is classical. Conversely, every fixed \(0<\eps<1\) requires \(\Omega(n)\) copies for general states, even with unlimited computation and a classical output.
\end{theorem}

\subsection{What information would answer a query?}
Fix a candidate query \(P=P_p\) with binary label \(p\in\F^{2n}\). Imagine for the moment that we knew \(P\) before measuring. If \(|\mu_P|\ge\beta>0\), its outcomes on \(t\) independent copies would have the form
\[
 X_i=b(-1)^{e_i},\qquad b=\sgn(\mu_P),\qquad
 e_i\sim\Ber(\theta),\qquad
 \theta=(1-|\mu_P|)/2\le(1-\beta)/2.
\]
The \(e_i\) are independent. We call \(e_i=1\) an error because \(X_i\) then has the opposite sign from the mean. This describes ordinary measurement randomness, even with a perfect apparatus.

The product on positions selected by a mask \(u\in\F^t\) is the outcome of the observable \(P^u\). Its value in this experiment is
\begin{equation}\label{eq:parities}
 \prod_{i:u_i=1}X_i=b^{|u|}(-1)^{u\cdot e}.
\end{equation}
An odd mask \(u\) preserves the desired sign, multiplied by one unknown error parity. An even mask \(u\) cancels \(b\) and reports the error parity \(u\cdot e\). We want one odd product to learn the sign and enough even products to statistically remove the unwanted factor. Using only a long odd product would be unreliable, since its expectation is \(\mu_P^{|u|}\).

\begin{aside}{Three copies and a known query}
Suppose the recorded products are \(X_1\), \(X_1X_2\) and \(X_2X_3\). If at most one outcome is wrong, the two even products locate it. For example, \((-1,+1)\) for these two checks identifies an error in \(X_1\), so we negate the odd product. These particular checks work for one known query. For different queries the corresponding observables may anticommute. We next impose exactly the conditions needed for a common measurement.
\end{aside}

\subsection{Designing a measurement before the query is known}\label{sec:maskdesign}
We must specify the masks for every label without listing exponentially many objects. Recall from \eqref{eq:masks} that two anticommuting Paulis become commuting products whenever their masks overlap in an even number of positions. For one qubit, measuring \(X,Y,Z\) on different copies uses the masks \(100,010,001\). For more qubits, allocating one position per label would be too expensive. We can reuse positions by controlling overlap parity.

\hd{First build the odd masks}
We seek one mask \(w_p\) per label with
\begin{equation}\label{eq:geometry}
 w_p\cdot w_{p'}=1+[p,p'],\qquad w_p\cdot\one=1 ,
\end{equation}
where \(\one\) is the all-ones vector. Taking \(p=p'\) makes each mask odd. If the labels anticommute, \([p,p']=1\), so the overlap is even.

Start with \(t=2n+1\). On the even-weight space \(V=\one^\perp\), every vector pairs to zero with itself. This is called an alternating form. It is nondegenerate, meaning only zero pairs to zero with every vector in \(V\). Indeed, \(V^\perp=\langle\one\rangle\) and \(\one\) has odd weight. Thus each nonzero \(a\in V\) has a partner \(b\) with \(a\cdot b=1\). Select such a pair and continue in the subspace orthogonal to both. The pair spans a nondegenerate plane, so this removes exactly two dimensions and preserves nondegeneracy.

The resulting \(n\) pairs \(a_j,b_j\) have exactly the pairings of the elementary \(X\)- and \(Z\)-labels. For \(p=(x,z)\) define
\[
 T(p)=\sum_{j=1}^n(x_j a_j+z_j b_j),\qquad w_p=\one+T(p).
\]
Then \(T(p)\cdot T(p')=[p,p']\). Adding \(\one\) contributes one to every pairing, proving \eqref{eq:geometry}. Everything so far uses binary linear algebra.

\hd{Reserve room for even checks}
Allow a larger odd \(t\). Let \(C\subseteq\F^t\) be the span of the check masks. We require \(c\cdot c'=0\) for every \(c,c'\in C\). Such a code is called \emph{self-orthogonal}. Taking \(c=c'\) shows that each check is even. We require the odd masks to lie in \(C^\perp\), the space orthogonal to all checks. The measurement we seek consists of
\begin{equation}\label{eq:family}
 \underbrace{\{P_p^c:p\in\F^{2n},\ c\in C\}}_{\text{even checks}}
 \quad\cup\quad
 \underbrace{\{P_p^{w_p}:p\in\F^{2n}\}}_{\text{one odd product per label}} .
\end{equation}
Two checks commute by self-orthogonality. A check commutes with an odd product because \(w_p\in C^\perp\). Two odd products commute by \eqref{eq:geometry}.

\hd{Construct the odd masks in the remaining space}
Adding a check to any vector in \(C^\perp\) leaves its pairings with all vectors of \(C^\perp\) unchanged. We can therefore work with cosets \(u+C\), identifying vectors that differ by a check. The quotient \(C^\perp/C\) has dimension \(t-2\dim C\). Its dot product is nondegenerate since the vectors in \(C^\perp\) orthogonal to all of \(C^\perp\) are exactly \(C\).

Assume \(t-2\dim C\ge2n+1\). The coset of \(\one\) has self-pairing one. Its orthogonal complement is nondegenerate and alternating, since \(u\cdot u=u\cdot\one\). It has room for \(n\) pairs. Repeat the preceding construction there and choose a representative in \(C^\perp\) for each basis vector. This gives a linear \(T\) and odd masks \(w_p=\one+T(p)\) with all the required properties.

\subsection{Turning the commuting family into a short record}
There are two computational issues. We have to measure a generating list in polynomial time. We also have to recover the outcome of a requested product, including its sign, without storing the whole family.

\hd{Generate a short list}
On \(nt\) qubits the binary label of \(P_p^u\) is \(u\otimes p\). Check labels are spanned by taking the tensor product of a basis of \(C\) and the \(2n\) elementary Pauli labels. The label of the odd product is the function
\[
 L(p)=(\one+T(p))\otimes p.
\]
Each coordinate is a polynomial in the \(2n\) bits of degree at most two with zero constant term. Squares of bits equal the bits themselves. For coordinate vectors \(e_j\), the linear coefficients are \(L(e_j)\), and the quadratic coefficients are
\[
 L(e_i+e_j)+L(e_i)+L(e_j)\qquad(i<j).
\]
Consequently the actual observables at labels of weight one and two span all odd-product labels. We can generate this list directly. Keep an independent sublist of the combined list by Gaussian elimination.

\hd{Measure and reconstruct}
For a generator \(G\), prepare an ancilla in \(\ket{+}\), apply controlled \(G\) and measure the ancilla in the \(X\) basis. This implements the projectors \((I\pm G)/2\). Controlled single-qubit Paulis are Clifford gates, and all generators commute. Store their labels and measured signs, together with the code and \(T\).

For a requested observable, express its binary label as a sum of the stored labels by elimination. Multiply the corresponding measured signs. The product of the actual generator matrices may equal the negative of the requested matrix, as in the Bell example \((X\otimes X)(Z\otimes Z)=-Y\otimes Y\). Compute this sign by ordinary Pauli multiplication and correct for it. This supplies every check and odd product needed for one query in polynomial time.

\subsection{Correcting the sign and answering all queries}
We now justify why the independent-error model of
\eqref{eq:parities} remains valid when all queries are
handled by a single joint measurement. Fix a Pauli $P$
and consider the commuting products associated with this
query. Their joint outcome distribution can be obtained
in two ways. One may measure $P$ separately on each copy
and multiply the corresponding outcomes, or measure the entire commuting
family and retain only the outcomes associated with $P$.
Both procedures are refinements of the same joint
measurement of the chosen products. Indeed, summing over
the outcomes that are discarded recovers, in either case,
the joint spectral projectors of these products.
Consequently, the marginal distribution for each fixed
query is exactly the one described in \eqref{eq:parities}.
This argument applies separately to every $P$ and requires
no simultaneous assignment of individual measurement
outcomes to incompatible Pauli observables. Therefore, we can use the independent-error model to analyze the decoding failure probability for each \(P\) separately, and then take a union bound over all \(4^n\) Paulis.

\hd{What the decoder must learn}
Write \(c_1,\ldots,c_h\) for a basis of \(C\). The check signs determine the \emph{syndrome} \((c_j\cdot e)_{j=1}^h\). Two error strings have the same syndrome exactly when their difference lies in \(C^\perp\). This alone leaves the odd product ambiguous. An estimate \(\widehat e\) with \(e+\widehat e\in C\) removes that ambiguity, because
\[
 \underbrace{b(-1)^{w_p\cdot e}}_{\text{observed odd product}}\cdot
 \underbrace{(-1)^{w_p\cdot\widehat e}}_{\text{computed correction}}
 = b(-1)^{w_p\cdot(e+\widehat e)}=b,
\]
where we have used \(w_p\in C^\perp\). Therefore, we only need an \(\widehat e\) in the coset \(e+C\), without having to identify \(e\) itself.
\vspace{-0.25em}
\begin{lemma}[Efficient syndrome correction]\label{lem:code}
Fix \(0<\theta_0<1/2\) with \(h_2(\theta_0)<1/2\). For every \(n\) one can sample in polynomial time a self-orthogonal binary code of odd length \(t=O_{\theta_0}(n)\) with \(t-2\dim C\ge2n+1\). Given the code and the syndrome of independent \(\Ber(\theta)\) errors with \(0\le\theta\le\theta_0\), a polynomial-time decoder returns \(e\) modulo \(C\) except with probability at most \(2^{-4n-4}\) over errors and code choice.
\end{lemma}
\vspace{-0.25em}
The construction in Appendix~\ref{sec:code} splits the positions into logarithmic blocks. Within each block, it enumerates likely errors and compares their syndromes. An outer code corrects occasional block decoding failures. The origin of the error threshold can be understood by considering two competing requirements on the dimension of $C$. Correcting independent errors of rate $\theta$ requires roughly $t h_2(\theta)$ independent checks, corresponding to the number of bits needed to distinguish typical error patterns. On the other hand, self-orthogonality imposes $\dim C\leq t/2$. Furthermore, constructing the odd masks requires \(\dim(C^\perp/C)=t-2\dim C\geq 2n+1\).

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:upper}]
Choose rational constants \(\up<\beta<\eps\), \(0<\delta<(\eps-\beta)/2\), and a rational cutoff \(u_*\) strictly between \(\beta+\delta\) and \(\eps-\delta\). Then \(\theta_0=(1-\beta)/2\) satisfies the entropy condition of Lemma~\ref{lem:code}.

\step{Construction}
On one block use Lemma~\ref{lem:bell} with tolerance \(\delta\) and failure probability \(1/12\). Sample the code of Lemma~\ref{lem:code} and measure the generators of \eqref{eq:family} on a second block. The two measurements can be scheduled in advance.

\step{Evaluation}
Answer \(I\) by one. For any other query \(P\), compute its magnitude estimate \(u_P\). If \(u_P<u_*\), return zero. Otherwise reconstruct the checks and odd product for \(P\), decode the syndrome and return \(u_P\) times the corrected sign.

\step{Simultaneous guarantee}
On success of the Bell block, every omitted magnitude is below \(u_*+\delta<\eps\). Every query passed to the decoder has magnitude above \(u_*-\delta>\beta\), so its error probability per position is at most \(\theta_0\). For each such fixed query, decoding fails with probability at most \(2^{-4n-4}\) over the independent second block and code. Summing over all \(4^n\) labels gives overall failure at most \(1/12+4^n2^{-4n-4}<1/3\). With a correct sign the magnitude error is at most \(\delta\). Both blocks have linear size in \(n\) and both algorithms run in polynomial time for each fixed \(\eps\).
\end{proof}

\subsection{Why a linear number of copies is necessary}
\begin{proof}[Proof of the copy lower bound in Theorem~\ref{thm:upper}]
Use the endpoint \(\gamma=1\) of the family in Section~\ref{sec:family}, with uniform \(R\ne I\) and a fair sign \(b\). After construction, give \(R\) to the decoder. Every answer of error less than one reveals \(b\), so the average total variation between the two classical output laws must be at least \(1/3\).

Write \(D=2^n\). For each nonzero measurement effect set \(u_a=\tr(M_a)/D^t\) and \(\sigma_a=M_a/\tr M_a\). The coefficients \(u_a\) are nonnegative and sum to one. Expanding \((I+bR)^{\otimes t}\) gives a term \(b^{|S|}R^S\) for each subset \(S\) of copies. Subtracting the two sign choices removes every even term. Taking absolute values and dividing by two bounds the average distance by
\[
 \sum_a u_a\sum_{\substack{S\subseteq[t]\\ |S|\ \mathrm{odd}}}
 \E_{R\ne I}|\tr(\sigma_a R^S)|.
\]
For each odd \(S\), consider one qubit position across the copies in \(S\). The repeated \(X\) and \(Z\) anticommute. Choose a basis of the \(+1\) eigenspace of the repeated \(Z\) and its image under the repeated \(X\) as a basis of the other half. In these coordinates, the two operators act as ordinary \(X,Z\) on one qubit and as identity on the remaining degrees of freedom. Repeated \(Y\) agrees up to sign with \(Y\) on that qubit. Do this at all \(n\) positions. Tracing out the unused degrees of freedom gives an \(n\)-qubit state \(\sigma'\) with \(|\tr(\sigma_a R^S)|=|\tr(\sigma'R)|\) simultaneously for every \(R\).

By Pauli orthogonality the sum of the squares over \(R\ne I\) is \(D\tr((\sigma')^2)-1\le D-1\). Cauchy--Schwarz bounds the mean absolute value by \(\sqrt{(D-1)/(D^2-1)}=1/\sqrt{D+1}\). There are \(2^{t-1}\) odd sets. Hence \(1/3\le 2^{t-1}/\sqrt{D+1}\), which forces \(t\ge n/2-O(1)\).
\end{proof}

\parthead{The two experiments}{The common reduction from LPN to detecting a hidden sign}\label{sec:gap}

\hd{General idea} Our lower bounds use the same pair of experiments. In each, a circuit uses some input data \(W\) (defined from LPN instances) and a hidden Pauli \(P\) to prepare an input \(\Sigma_{P,B}(W)\) to a proposed constructor \(\C\) and saves its output. The circuit has a switch \(B\in\{\pm1\}\) that reverses a sign. With planted data \(W\), a successful constructor must leave a record that depends strongly on the switch. With uniform data \(W\), we will prove that almost no dependence survives. Section~\ref{sec:oracles} gives three ways to detect the resulting gap using either a zero-knowledge oracle for general measurements or direct classical simulation for adaptive Clifford measurements.

\subsection{Learning Parity with Noise}
Fix \(0<\nu<1/2\). The data \(W=(X,Y)\) consist of \(T=\poly(m)\) classical rows \((x_i,y_i)\in\F^m\times\F\). The features \(x_i\) are independent and uniform in both experiments.
\begin{itemize}
 \item \emph{Planted.} Choose one uniform \(s\in\F^m\) for the entire sample and put \(y_i=x_i\cdot s+e_i\) with independent \(e_i\sim\Ber(\nu)\).
 \item \emph{Uniform.} Choose the \(y_i\) as independent fair bits independent of \(X\).
\end{itemize}
The two distributions define decision Learning Parity with Noise, abbreviated \(\mathsf{LPN}(\nu)\). The input contains only classical samples.

\hd{Meaning of the class notation}
For a class of uniform algorithms \(\mathcal Z\) we write \(\mathsf{LPN}(\nu)\notin\mathcal Z\) when, for every polynomial sample count and every distinguisher \(D\) in the class,
\[
 \left|\Pr_{\rm planted}[D(W)=1]-\Pr_{\rm uniform}[D(W)=1]\right|
\]
is negligible, meaning eventually below \(m^{-c}\) for each fixed \(c>0\). This convention specifies an average-case advantage, since the two sample distributions have overlapping support. A worst-case language separation would have different quantifiers.

We use \(\mathsf{BPP}\) for randomized polynomial time. In the oracle notation \(\mathsf{BPP}^{\mathcal Z}\), one may use a fixed promise problem in \(\mathcal Z\). We count a distinguisher as successful only if it achieves its claimed advantage uniformly over all completions of the promise problem, allowing arbitrary answers off the promise. In fact, our reductions have a uniform advantage bound over all completions and make a single classical query. The oracle is used only in the reduction. The proposed constructor has no oracle access.

\subsection{Constructing input states from LPN data}
Split \(n=2m\) qubits into two equal parts (odd lengths can be dealt with trivially by adding a dummy dimension). Let \(d=2^m\), \(P\in\Pset_m\setminus\{I\}\), and \(b\in\{\pm1\}\). Given a classical row \((x,y)\in\F^m\times\F\) from \(W\), we can efficiently prepare the state
\begin{equation}
	\sigma_{P,b}^\alpha(x,y) = \proj{x}\otimes\frac{I+b\alpha(-1)^yP}{d}
\end{equation}
following the construction in Section~\ref{sec:family}.

In the planted experiment, the mean sign multiplier from the error bit is \(\E(-1)^e=1-2\nu\). After averaging a row at fixed \(s,P,b\) we therefore have 
\begin{equation}
	\E_{x,e} \sigma_{P,b}^\alpha(x,y) = 2^{-m}\sum_{x\in\F^m}\proj x \otimes  \frac{I+b\gamma(-1)^{x\cdot s}P}{d}
\end{equation}
with
\begin{equation}\label{eq:bias}
 \gamma=(1-2\nu)\alpha .
\end{equation}
Using the identity \(Z^s\ket x=(-1)^{x\cdot s}\ket x\), we can identify this averaged state to \(\rho_{R,b,\gamma}\) in Section~\ref{sec:family}, for \(R=Z^s\otimes P\). For any fixed \(\eps<(1-2\nu)/\sqrt2\) one can choose a dyadic \(0<\alpha<1/\sqrt2\) with \(\gamma>\eps\).

\subsection{The hidden sign problem and the reductions used}\label{sec:hsp}

Given a list \(W = (x_i,y_i)_{i=1}^t\) of length \(t = t(m)\) polynomial in \(m\), define the state 
\begin{equation}
\Sigma_{P,b}(W) = \bigotimes_i \sigma_{P,b}(x_i,y_i).
\end{equation}
Now consider two circuits $C_W^+$ and $C_W^-$, one for each sign \(b\). For each run, the execution of $C_W^b$ follows:
\begin{enumerate}[label=\textup{(\roman*)}]
	\itemsep0em
	\item uniformly sample \(P\in\Pset_m\), (if \(P=I\), output a dummy symbol and abort)
	\item prepare \(\Sigma_{P,b}(W)\),
	\item run a hypothetical constructor \(\C\) on this state (the constructor does not know \(P,b\)),
	\item append \(P\) to the output of the constructor.
\end{enumerate}

\hd{The hidden sign problem}
Let $C_W^+$ and $C_W^-$ be two quantum circuits with output states $\omega_W^+$ and $\omega_W^-$, respectively. In the hidden sign problem, an observer receives classical descriptions of both circuits, together with a single copy of $\omega_W^b$ for a uniformly random sign $b\in\{\pm1\}$. The task is to guess $b$.

We denote by $p_{\rm opt}(W)$ the maximum success probability of any observer, allowing computationally unbounded measurements and processing. By the characterization of trace distance in Section~\ref{sec:basics},
\[
 p_{\rm opt}(W) =\frac12+\frac12\dist(\omega_W^+,\omega_W^-).
\]

\hd{The idea of the reduction}
Ideally, we would like to turn an efficient Pauli-box constructor into an efficient algorithm for distinguishing planted LPN samples
from uniformly random ones. Our construction will allow us to associate with each sample list $W$ an instance of the hidden sign problem whose optimal success probability depends strongly on which distribution generated $W$.

There is, however, a computational obstacle. In the planted case, the observer witnessing a high success probability may need to know the secret $s$. Although the existence of such an observer establishes a lower bound on $p_{\rm opt}(W)$, the reduction itself does not know $s$ and hence cannot necessarily implement this observer.

We overcome this obstacle by considering two decision problems associated with the hidden sign problem. Both take classical circuit descriptions as input and allow us to detect a statistical distinction between the two experiments without having to recover the hidden sign ourselves.

\begin{enumerate}[leftmargin=6mm]
 \item \textbf{Quantum State Distinguishability.}
 Given descriptions of $C_W^+$ and $C_W^-$, decide whether
 \[
    p_{\rm opt}(W)\leq\frac12+\eps_1
    \qquad\text{or}\qquad
    p_{\rm opt}(W)\geq\frac12+\eps_2,
 \]
 where $0<\eps_1<\eps_2<1/2$ are suitable thresholds. We will arrange that the first case holds with overwhelming probability for uniform samples and the second with overwhelming probability for planted samples. Equivalently, this is a promise problem about the trace distance between the two output states. For the thresholds obtained by our amplification argument, it belongs to $\QS$.

 \item \textbf{Quantum Entropy Approximation.}
 Given a description of a quantum circuit $C$ with output state $\omega$ and an integer threshold $k$, decide whether
 \[
    S_2(\omega)\leq k-1
    \qquad\text{or}\qquad
    S_2(\omega)\geq k+1,
 \]
 where $S_2$ denotes the von Neumann entropy in bits. This promise problem belongs to $\NI$.

 To see its relevance, consider the state obtained by choosing the hidden sign uniformly and then forgetting its value,
 \[
    \bar\omega_W=\frac{\omega_W^++\omega_W^-}{2}.
 \]
 The quantity
 \[
    J(W)=S_2(\bar\omega_W)
    -\frac{S_2(\omega_W^+)+S_2(\omega_W^-)}{2}
 \]
 measures the information that the output retains about the hidden sign. It vanishes when the two output states coincide and equals one bit when they have orthogonal supports. We will show that $J(W)$ is large on average for planted samples and negligible on average for uniform samples. By randomizing both the circuit submitted to the oracle and the entropy threshold, we can detect this difference using a single entropy approximation query.
\end{enumerate}

Thus, in both reductions, the role of the oracle is to determine whether the output retains information about the hidden sign, without requiring the reduction to know how to extract that information. The price we pay is a stronger hardness assumption on LPN, namely that it remains hard even for polynomial-time algorithms equipped with the corresponding oracle. When the constructor is restricted to adaptive Clifford measurements, the stabilizer formalism allows us to compute the probabilities of individual measurement transcripts efficiently under either choice of the hidden sign, thereby enabling the reduction to distinguish the two experiments directly, without access to a zero-knowledge oracle.

\subsection{Bounding the success probability of the hidden sign problem}
\label{sub:signgap}

We now establish the statistical distinction underlying our
reductions. Throughout this subsection, we consider the circuits
$C_W^+$ and $C_W^-$ defined above, for a list $W$ of $t$ samples.
We write
\[
 \Delta(W)=\dist(\omega_W^+,\omega_W^-).
\]
Recall that the optimal success probability in the hidden sign
problem is given by \(p_{\rm opt}(W)=\frac12+\frac12\Delta(W)\).
Our objective is to show that, assuming the existence of a
successful constructor, $\Delta(W)$ is large on average in the planted experiment and exponentially
small on average in the uniform experiment.

\hd{The planted experiment and a worst-case hypothesis} Suppose that an efficient constructor $\C$ receives
$t=\poly(m)$ copies of an unknown state and produces a classical
record, possibly accompanied by a register of $q$ qubits.
We allow a computationally unrestricted decoder $\mathcal D$
to access this record and the retained register.

For the moment, we make the following worst-case hypothesis.

\begin{hypothesis}[Worst-case recovery]\label{hyp:worst-case}
There exists a decoder $\mathcal D$ such that, for every
$s\in\F^m$, every $P\in\Pset_m\setminus\{I\}$ and every
$b\in\{\pm1\}$,
\begin{equation}\label{eq:worst-recovery}
 \Pr\left[
 \mathcal D\left(
 \C\left(\rho_{Z^s\otimes P,b,\gamma}^{\otimes t}\right),
 s,P\right)=b
 \right]\geq\frac12+a,
\end{equation}
where $a>0$ is at least inverse polynomial in $m$.
\end{hypothesis}

Any successful Pauli-box constructor of additive accuracy
$\eps<\gamma$ satisfies this hypothesis with $a=1/6$.
Indeed, given $s,P$, the decoder simply queries the box at
$Z^s\otimes P$ and returns the sign of the answer.
The corresponding expectation is $b\gamma$, so an
$\eps$-accurate answer necessarily has the correct sign.

We will use this hypothesis to construct an observer for the
hidden sign problem in the planted experiment. The observer
will be given the secret $s$ as additional information.
Although the reduction does not possess this information,
the existence of such an observer will suffice to establish
a lower bound on the trace distance.

Fix a secret $s$, a nonidentity Pauli $P$ and a sign $b$.
By the calculation in the previous subsection and the
conditional independence of the planted samples,
\begin{equation}\label{eq:planted-product}
 \E_{W\mid s}\Sigma_{P,b}(W)
 =
 \rho_{Z^s\otimes P,b,\gamma}^{\otimes t}.
\end{equation}

Consider now the following observer. Upon receiving the
output of $C_W^b$, it reads the appended label $P$ and
applies $\mathcal D$ to the constructor's record using
$s,P$. On the dummy branch $P=I$, it returns a uniformly
random sign.

By linearity of the constructor and of the decoding
measurement, equation~\eqref{eq:planted-product} implies
that the success probability of this observer, averaged
over planted samples with secret $s$ and conditional on
$P\ne I$, is at least $1/2+a$.

Writing \(\kappa=\Pr[P\ne I]=1-4^{-m}\), we conclude that its success probability, including the
dummy branch, is at least \(\frac12+\kappa a\). For each fixed $s,W$, the success probability of this
particular observer, averaged over the fair hidden sign,
is bounded above by $p_{\rm opt}(W)$. Indeed, the latter
optimizes over all binary measurements on the output,
including the particular measurement specified by $s$.

Averaging over the planted experiment therefore gives
\begin{equation}\label{eq:planted-distance}
 \E_{\rm planted}\Delta(W)\geq 2\kappa a.
\end{equation}
In particular, a successful Pauli-box constructor would give a constant lower bound in the planted experiment.

\hd{The uniform experiment} We now turn to the uniform experiment. Our objective is to
show that the output of the constructor retains almost no
information about the hidden sign, irrespective of how
successfully it behaves on the planted states.

Unlike the preceding argument, the bound we seek will be
entirely information-theoretic. We will make no assumption
on the computational complexity of the constructor. The
only relevant restriction will be the amount of quantum
information it retains.

At first sight, the desired conclusion might seem immediate.
Indeed, when $y$ is a uniform bit, averaging a single input
state over $y$ gives
\[
 \E_y\sigma_{P,b}^\alpha(x,y)
 =\proj{x}\otimes\frac{I}{d},
\]
independently of $b$. Consequently, averaging over the
entire uniform sample gives \(\E_{\rm uniform}\omega_W^+ = \E_{\rm uniform}\omega_W^-\).

There is, however, an important distinction between the distance of the averaged states and the average of their distances. Because the circuits submitted to the oracle contain the actual sample list $W$ in their descriptions, the observer in the hidden sign problem may therefore choose a different distinguishing measurement for each realization of $W$. Therefore, our reduction requires an upper bound on \(\E_{\rm uniform} \dist(\omega_W^+,\omega_W^-)\) instead.

To isolate the resulting information-theoretic question,
fix the feature matrix $X=(x_1,\ldots,x_t)$ and write
$y=(y_1,\ldots,y_t)\in\F^t$ for the string of labels.
Up to a fixed permutation of registers, the input to the
constructor can be written as
\begin{equation}\label{eq:tau}
 \Sigma_{P,b}(W)
 =
 \left(\bigotimes_{i=1}^t\proj{x_i}\right)
 \otimes\tau^\alpha_{P,y,b},\qquad\text{ where }\qquad
  \tau^\alpha_{P,y,b}
 =
 \bigotimes_{i=1}^t
 \frac{I+b\alpha(-1)^{y_i}P}{d}.
\end{equation}

Since the first registers are now fixed, we may incorporate
them into the constructor itself. More precisely, define
the channel
\[
 \M_X(\sigma)
 =
 \C\left(
 \left(\bigotimes_{i=1}^t\proj{x_i}\right)
 \otimes\sigma
 \right),
\]
where the appropriate register ordering is understood. The crucial observation is that $\M_X$ is independent of
$P,y,b$.

We are therefore led to the following question.

\hd{The random-label problem} An observer receives the state $\tau^\alpha_{P,y,b}$ for
independently uniform $P\ne I$, $y$ and $b$. Before learning
$P,y$, the observer must process the state into a classical
record and at most $q$ qubits of quantum memory.
After this processing is complete, the observer learns
both $P$ and $y$ and may perform arbitrary further computation
and measurements on the retained record. How well can the observer recover $b$?

The order in which information becomes available is essential.
The initial channel must be chosen independently of $P,y$,
whereas the final decoding measurement may depend arbitrarily
on both labels. Figure~\ref{fig:timing} illustrates this
distinction.

The following theorem, which constitutes the main
information-theoretic ingredient of our lower bounds,
shows that the observer has exponentially small advantage
in a suitable range of parameters.

\begin{theorem}[Random labels revealed after measurement]\label{lem:random}
Let \(P\) be uniform among nonidentity \(m\)-qubit Paulis and \(y\) uniform and independent. Let \(\M\) be any fixed channel independent of \(P,y,b\) with classical output and at most \(q\) qubits. For fixed \(0<\alpha<1/\sqrt2\) and polynomial \(t\), some \(c_\alpha>0\) satisfies
\begin{equation}\label{eq:random}
 \E_{P,y}\dist\big(\M(\tau^\alpha_{P,y,+}),\M(\tau^\alpha_{P,y,-})\big)
 \le \xi_m := \sqrt{24}\,2^{q/2-c_\alpha m}
\end{equation}
for sufficiently large \(m\). For \(\alpha=1/4\) and \(1\le t\le 2^{m/1000}\) the bound is \(2\sqrt{24}\,2^{q/2-m/9}\). For purely classical output omit \(\sqrt{24}\) in both bounds.
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\sffamily\small,>=Latex,
 stage/.style={draw=teal!55,fill=pale,align=center,rounded corners=2pt,minimum height=1.05cm,text=ink},
 arr/.style={->,line width=.8pt,draw=muted}]
\node[stage,minimum width=2.2cm] (input) at (1.15,0) {\(\tau^\alpha_{P,y,b}\)};
\node[stage,minimum width=3.4cm] (meas) at (4.85,0) {Fixed channel \(\M\)\\\footnotesize no labels};
\node[stage,minimum width=2.7cm] (out) at (8.85,0) {Classical data\\\footnotesize and \(q\) qubits};
\node[stage,minimum width=2.65cm] (dec) at (12.65,0) {Decoder\\\footnotesize unrestricted};
\draw[arr](input)--(meas);\draw[arr](meas)--(out);\draw[arr](out)--(dec);
\draw[arr](dec.east)--++(.93,0) node[right,text=ink]{\(\hat b\)};
\node[anchor=west,text=rust] at (0,-1.15){Labels \(P,y\) held separately};
\draw[->,draw=rust,line width=.9pt] (4.52,-1.15)-|(dec);
\end{tikzpicture}
\caption{\textbf{The order of disclosure in Theorem~\ref{lem:random}.} A single channel must work before the labels arrive. The decoder can choose a different test for every pair \(P,y\).}\label{fig:timing}
\end{figure}

\begin{aside}{Why the input trace distance can be large}
For fixed \(P,y\), appending their labels to both input states preserves trace distance. Measuring \((-1)^{y_i}P\) directly on each register yields independent signs of mean \(b\alpha\), so the input distance is at least \(1-2e^{-t\alpha^2/2}\). Such a measurement depends on the labels. Equation~\eqref{eq:random} first applies the same channel for every label and then averages the resulting distances. The freedom to choose a label-dependent test survives only on the output.
\end{aside}

Sections~\ref{sec:dual}--\ref{sec:memory} prove Theorem~\ref{lem:random} without a computational assumption. Until then choose \(q\le c_\alpha m\) in the general bound, or \(q\le m/5\) at \(\alpha=1/4\), so that the right hand side is exponentially small.

We can now apply Theorem~\ref{lem:random} to the uniform
experiment.

For each fixed $W$, the output states of the two circuits
are block diagonal in the classical register containing $P$.
The probability of each block is the same for both signs.
Moreover, the dummy block $P=I$ is identical in both states
and hence contributes nothing to their trace distance.

By additivity of the trace norm across classical blocks,
we therefore have
\begin{equation}\label{eq:uniform-blocks}
 \Delta(W)
 =
 \kappa\,\E_{P\ne I}
 \dist\left(
 \M_X(\tau^\alpha_{P,y,+}),
 \M_X(\tau^\alpha_{P,y,-})
 \right).
\end{equation}

Taking expectations over uniform samples and applying
Theorem~\ref{lem:random} for each fixed $X$ gives
\begin{align*}
 \E_{\rm uniform}\Delta(W)
 &=
 \kappa\,\E_X\E_{P\ne I,y}
 \dist\left(
 \M_X(\tau^\alpha_{P,y,+}),
 \M_X(\tau^\alpha_{P,y,-})
 \right)\\
 &\leq \kappa\xi_m
 \leq \xi_m.
\end{align*}
Since the output length $\ell$ is polynomial and $\xi_m$
is exponentially small for the memory bounds under
consideration, this quantity is exponentially small.

\hd{The resulting statistical gap} Combining the analyses of the planted and uniform
experiments gives:
\vspace{-0.5em}
\begin{lemma}[Statistical gap under worst-case recovery]
\label{lem:worst-gap}
Suppose that $\C$ satisfies the worst-case recovery
hypothesis (Hypothesis~\ref{hyp:worst-case}) with advantage $a$.
Let $C_W^+$ and $C_W^-$ be the circuits of
Section~\ref{sec:hsp}, and let
$\kappa=1-4^{-m}$.

For the parameters of Theorem~\ref{lem:random}, with
$\xi_m$ denoting the applicable upper bound, we have
\[
 \E_{\rm planted}[\Delta(W)]\geq 2\kappa a,
 \qquad
 \E_{\rm uniform}\Delta(W)\leq \xi_m.
\]
\end{lemma}

\subsection{Average-case recovery and amplification}
\label{sub:circuits}

We now strengthen Lemma~\ref{lem:worst-gap} in two directions.
We first weaken the recovery hypothesis by allowing the
constructor to perform poorly on some input states. We
then amplify the statistical gap so that the two output
states are nearly orthogonal for most planted sample lists
and nearly identical for most uniform ones.

\hd{An average-case hypothesis} The worst-case recovery hypothesis requires successful
decoding for every choice of $s,P,b$. For the purpose of
ruling out efficient Pauli-box construction, it is enough
to consider this hypothesis. We can, however, establish
a stronger impossibility result by requiring substantially
less of the constructor.

Suppose that the constructor preserves enough information
to recover the hidden sign with a nonnegligible advantage
only on average over uniformly random input labels.

\begin{hypothesis}[Average-case recovery]\label{hyp:avg-case}
There exists a decoder $\mathcal D$ such that
\begin{equation}\label{eq:average-recovery}
 \E_{s,P\ne I,b}
 \Pr\left[
 \mathcal D\left(
 \C\left(\rho_{Z^s\otimes P,b,\gamma}^{\otimes t}\right),
 s,P\right)=b
 \right]
 \geq\frac12+a,
\end{equation}
where $s$, $P$ and $b$ are independently uniform over
their respective domains and $a>0$ is at least inverse
polynomial in $m$.
\end{hypothesis}

This hypothesis is weaker than Hypothesis~\ref{hyp:worst-case}, since the constructor may now
discard the sign information entirely on some instances,
provided it preserves enough information on the remaining
ones. Ruling out even this possibility gives a stronger
hardness result. Naturally, any successful Pauli-box constructor of additive accuracy
$\eps<\gamma$ also satisfies this hypothesis with $a=1/6$.

For the purpose of establishing a gap in expectation, this
average-case guarantee already suffices. A difficulty arises,
however, when we attempt to amplify the gap through independent
repetitions. All planted samples share the same secret $s$,
and all repetitions must encode the same hidden sign.
Consequently, a decoder whose advantage is concentrated on
a small fraction of secrets may fail in every repetition
for the remaining secrets.

\hd{Randomizing the secret and the sign}
We overcome this difficulty by randomizing the effective
secret and sign independently in each repetition. Write
$B\in\{\pm1\}$ for the external sign that distinguishes
the two circuits.

Given a block $W$ of $t$ rows, choose independently uniform
$r\in\F^m$, $c_0\in\{\pm1\}$ and $P\in\Pset_m$.
On $P=I$ output a common dummy symbol. Otherwise feed $\C$
the product of the $t$ states
\begin{equation}\label{eq:shift}
 \proj{x_i}\otimes
 \frac{I+Bc_0\alpha(-1)^{y_i+x_i\cdot r}P}{d}.
\end{equation}
Return the constructor's output together with the classical
labels $r,c_0,P$, which are withheld from $\C$ throughout
the construction. Denote the resulting output state by
$\Omega_B(W)$.

To see the effect of these randomizations, observe that
for planted samples,
\[
 y_i+x_i\cdot r=x_i\cdot(s+r)+e_i.
\]
Thus, adding the parity of $r$ to the observed labels
replaces the secret $s$ by $s+r$, while multiplying the
external sign by $c_0$ replaces $B$ by $Bc_0$.
Both transformations can be performed without knowing $s$.

For every fixed $s,B$, the effective labels
$s+r,P,Bc_0$ are independently uniform conditional on
$P\ne I$. We can therefore invoke the average-case recovery
hypothesis for each fixed secret and external sign.

\begin{lemma}[Statistical gap under average-case recovery]
\label{lem:block}
Suppose that $\C$ satisfies the average-case recovery
hypothesis (Hypothesis \ref{hyp:avg-case}) with advantage $a$.
Let \(\widetilde\Delta(W)=\dist(\Omega_+(W),\Omega_-(W))\).
Then, for every fixed secret $s\in\F^m$, we have
\[
 \E_{\rm planted}\left[
 \widetilde\Delta(W)\mid s
 \right]\geq 2\kappa a,\qquad  \E_{\rm uniform}\widetilde\Delta(W)\leq\xi_m,
\]
where $\kappa=1-4^{-m}$.
\end{lemma}

\begin{proof}
\step{Planted samples}
Fix an arbitrary secret $s$ and external sign $B$.
Conditional on $r,c_0,P\ne I$, averaging the input
in \eqref{eq:shift} over the planted rows gives
\[
 \rho_{Z^{s+r}\otimes P,Bc_0,\gamma}^{\otimes t}.
\]
An observer given $s$ applies $\mathcal D$ using the
effective labels $s+r,P$ and multiplies its answer by
$c_0$. On the dummy branch it returns a fair random guess.

Since $s+r,P,Bc_0$ are independently uniform conditional
on $P\ne I$, the average-case recovery hypothesis implies
that this observer succeeds with probability at least
\[
 \frac12+\kappa a
\]
for every fixed $s,B$, averaged over the planted rows
and circuit randomness.

Averaging over a fair external sign and using the
optimality of the trace-distance distinguishing measurement
therefore gives
\[
 \frac12+\frac12
 \E_{\rm planted}\left[\widetilde\Delta(W)\mid s\right]
 \geq\frac12+\kappa a,
\]
which proves the first inequality.

\step{Uniform samples}
Condition on $X,r,c_0$. The shifted label string $Y+Xr$
remains uniform and independent of $P$. The argument of
Section~\ref{sub:signgap} therefore applies unchanged,
with $c_0$ possibly interchanging the signs.
Since the classical labels $r,c_0,P$ have the same
distribution under both external signs, the trace distance
is the average of the conditional distances.
Theorem~\ref{lem:random} gives the second inequality.
\end{proof}

The essential improvement over Lemma~\ref{lem:worst-gap}
is that we obtain the same statistical gap under a weaker
recovery hypothesis. Moreover, the planted lower bound
holds conditionally on every secret $s$. The proof also
exhibits a single decoding procedure given $s$ whose
success probability is at least $1/2+\kappa a$ for each
external sign $B$ separately. This stronger property will
allow us to amplify the gap by independent repetitions.

\hd{Amplifying the statistical gap}
The preceding lemma gives a decoding guarantee averaged
over the input rows. The oracle, however, receives circuit
descriptions with a particular sample list $W$ hardwired
into them. We would therefore like the statistical distinction
to hold with overwhelming probability over the choice of $W$.

To achieve this, we repeat the randomized construction on
independent blocks of rows, keeping the external sign $B$
fixed throughout.

\begin{lemma}[Amplified statistical gap]\label{lem:amplify}
Divide a list $W$ of $Lt$ rows into
$L=\lceil16m/a^2\rceil$ blocks $W_1,\ldots,W_L$.
With independent random choices in each block, define
\[
 \Theta_B(W)=\bigotimes_{j=1}^L\Omega_B(W_j),
 \qquad
 \Delta_*(W)=\dist(\Theta_+(W),\Theta_-(W)).
\]
Then
\[
 \E_{\rm planted}[1-\Delta_*(W)]\leq 2e^{-8m},
 \qquad
 \E_{\rm uniform}\Delta_*(W)\leq L\xi_m.
\]
\end{lemma}

\begin{proof}
\step{Planted samples}
Condition on the secret $s$ and the external sign $B$.
An observer given $s$ applies the decoder of
Lemma~\ref{lem:block} separately to each block and returns
the majority of its guesses.

Under this conditioning the guesses are independent, and
each is correct with probability at least
$1/2+\kappa a\geq1/2+a/2$. By the concentration bound
in Lemma~\ref{lem:bell}, their majority has error at most
\[
 e^{-La^2/2}\leq e^{-8m}.
\]
For each fixed $s,W$, the optimal error probability with
equal priors on $B$ is $(1-\Delta_*(W))/2$, which is at
most the conditional error probability of this particular
majority decoder. Averaging over $s,W$ proves the first
inequality.

\step{Uniform samples}
Replacing the tensor factors one at a time and applying
the triangle inequality gives
\[
 \Delta_*(W)\leq\sum_{j=1}^L\widetilde\Delta(W_j).
\]
Taking expectations and applying Lemma~\ref{lem:block}
gives the second inequality.
\end{proof}

Since $L$ is polynomial and $\xi_m$ is exponentially
small for the memory bounds under consideration,
Markov's inequality implies that, for some constant $c'>0$,
\begin{equation*}
 \Pr_{\rm planted}\left[
 \Delta_*(W)\geq1-2^{-c'm}
 \right]\geq1-2^{-c'm},\qquad
 \Pr_{\rm uniform}\left[
 \Delta_*(W)\leq2^{-c'm}
 \right]\geq1-2^{-c'm}.
\end{equation*}

The amplified circuits remain polynomial in size.
The quantum-memory restriction applies to each invocation
of the constructor separately, even though $\Theta_B(W)$
may contain $Lq$ qubits.

We have thus obtained, from a hypothetical constructor
with nonnegligible average decoding advantage, two efficiently
describable circuits whose output states exhibit an almost
maximal statistical gap between the planted and uniform
experiments. Constructing their descriptions requires only
$W$ and the uniform circuit for $\C$. The secret $s$ and
the decoder entered solely in the proof of the gap.

It remains to detect this gap efficiently, which is the
subject of Section~\ref{sec:oracles}.

\parthead{Oracle and Clifford bounds}{Three hardness consequences}\label{sec:oracles}
The two amplified circuits have a large statistical separation on most planted inputs and a small one on most uniform inputs. We first use an oracle that tests distance directly. We then derive a separate result using a scalar entropy threshold. Finally, under a restriction on the constructor, a classical algorithm can use transcript probabilities in place of an oracle.

\subsection{A single query about trace distance}\label{sub:oraclequery}
\begin{theorem}[General measurements with a \(\QS\) assumption]\label{thm:average}
Assume \(\mathsf{LPN}(\nu)\notin\mathsf{BPP}^{\QS}\) in the sense of Section~\ref{sec:gap}. For each fixed dyadic \(0<\alpha<1/\sqrt2\) and \(\gamma=(1-2\nu)\alpha\), every efficient constructor in Section~\ref{sec:gap} has negligible sign advantage, even with unlimited decoding and \(q\le c_\alpha m\) retained qubits as in Theorem~\ref{lem:random}. At \(\alpha=1/4\) we may take \(q\le m/5\). Hence no efficient universal constructor exists at any fixed \(\eps<(1-2\nu)/\sqrt2\).
\end{theorem}
\begin{proof}
For circuits of combined description length \(N\) let \(\epsilon_N=2^{-10-\lceil\log_2(N+1)\rceil^2}\). The yes instances have output distance at least \(1-\epsilon_N\) and the no instances have distance at most \(\epsilon_N\). This promise problem belongs to \(\QS\) by quantum state distinguishability~\cite{watrous}. Appendix~\ref{sec:oracle} gives a direct verification for this promise.

Write the two descriptions in Lemma~\ref{lem:amplify} in deterministic polynomial time, padding to a common length \(N=\poly(m)\), \(N\ge m\). Submit the pair once and interpret yes as planted. Markov's inequality bounds the probability of missing the respective promise regions by \(2e^{-2m}/\epsilon_N\) and \(L\xi_m/\epsilon_N\). Both are negligible since \(\log(1/\epsilon_N)=O(\log^2 m)\). Thus every oracle completion yields a contradiction. For the box claim choose \(\alpha\) with \(\eps<\gamma\) and query the exceptional label.
\end{proof}

\subsection{A single query about entropy}\label{sec:entropyquery}
For this subsection write \(S_2(\rho)=-\tr(\rho\log_2\rho)\) in bits. Quantum Entropy Approximation (\(\QA\)) takes a circuit and an integer \(k\). It accepts when the output entropy is at least \(k+1\) and rejects when it is at most \(k-1\). This problem belongs to \(\NI\), the class of quantum noninteractive statistical zero knowledge with shared maximally entangled pairs~\cite[Theorem 62]{cckv}. Appendix~\ref{sec:ni} supplies a direct membership proof. The statistical qualifier identifies the precise oracle used here.

\begin{theorem}[Noninteractive oracle]\label{thm:qea}
The conclusion of Theorem~\ref{thm:average} holds if decision LPN at rate \(\nu\) is hard for randomized polynomial time with one classical query to \(\QA\), even for inverse-polynomial advantage. In particular, it holds under \(\mathsf{LPN}(\nu)\notin\mathsf{BPP}^{\NI}\). For classical-output constructors the assumption can be restricted to entropy queries about quantum circuits producing classical strings.
\end{theorem}
\begin{proof}
Fix \(W\) and abbreviate \(\Theta_\pm(W)\) by \(\omega_\pm\). Put \(\bar\omega=(\omega_++\omega_-)/2\) and let \(l\ge1\) bound the output length in qubits, padding to a fixed size. The entropy increase upon forgetting a fair sign is
\[
 J(W)=S_2(\bar\omega)-\tfrac12\big(S_2(\omega_+)+S_2(\omega_-)\big).
\]
Our first goal is a constant gap in its expectation. The second is to read this difference of entropies using only one threshold query.

\step{The entropy gap}
Apply Lemma~\ref{lem:entropy} below to the spectral sign of \(\omega_+-\omega_-\), using equal weights and converting from natural units to bits. Its two expectations differ by \(2\Delta_*\). Thus
\[
 J(W)\ge \Delta_*^2/(2\ln 2).
\]
In the other direction, \(S_2(\bar\omega)-S_2(\omega_b)\le h_2(\Delta_*/2)+l\Delta_*/2\). To see this, measure both states in an eigenbasis of \(\omega_b\). The entropy of \(\omega_b\) stays fixed and that of \(\bar\omega\) can only increase, since diagonal entries are a doubly stochastic mixing of eigenvalues. The resulting distributions have variation distance \(u\le\Delta_*/2\). Couple their common mass identically and the remaining mass separately. Describing one outcome given the other costs at most \(h_2(u)+ul\) bits of conditional entropy, by recording whether they disagree and the new symbol on disagreement. This proves the bound since \(u\le1/2\). By Lemma~\ref{lem:amplify} and concavity of \(h_2\), \(\E_{\rm pl}J\ge 1/(2\ln2)-o(1)\) whereas \(\E_{\rm un}J=o(1)\).

\step{Randomizing the threshold}
Let \(M=64\) and let \(D\) be the least power of two at least \(Ml+2\). For any of these states \(\omega\), choose \(k\) uniformly from \(1,\ldots,D\) and query \(\QA\) on \(\omega^{\otimes M},k\). The probability \(p(\omega)\) of yes satisfies
\begin{equation}\label{eq:prob-ent}
 \big|D p(\omega)-M S_2(\omega)\big|\le 2 .
\end{equation}
Indeed, the entropy is additive and every integer threshold except those within one bit of it has a forced answer. This estimate includes the two ends of the interval and allows arbitrary behavior in the promise gap.

Flip a fair coin. On heads query the mixture \(\bar\omega\) and accept on yes. This contributes \(\frac{1}{2}p(\bar\omega)\) to the overall acceptance probability. On tails choose \(b\) fairly, query \(\omega_b\) and accept on no. This contributes \(\frac{1}{4}(1-p(\omega_+))+\frac{1}{4}(1-p(\omega_-))\) to the overall acceptance probability. The mixture circuit draws an independent hidden sign for each tensor factor. Summing up these contributions and applying Equation~\ref{eq:prob-ent} results in the following acceptance probability given \(W\):
\[
 \frac12+\frac{M J(W)+e_W}{2D},\qquad |e_W|\le4 .
\]
The two expectations therefore differ by \(\Omega(1/D)\), an inverse polynomial, for every completion. This contradicts the stated assumption. For a classical record all three circuits can dephase their outputs, so their entropies are Shannon entropies.
\end{proof}

\subsection{Adaptive Clifford measurements without an oracle}\label{sec:clifford}
A Clifford unitary maps signed Pauli strings to signed Pauli strings by conjugation. A classically controlled Clifford constructor may apply these gates, prepare stabilizer ancillas and perform adaptive Pauli measurements across all copies, using polynomial-time randomized classical control. The output here is entirely classical.

\begin{theorem}[Ordinary LPN]\label{thm:clifford}
Assume \(\mathsf{LPN}(\nu)\notin\mathsf{BPP}\). For any fixed dyadic \(0<\alpha<1/2\), the sign advantage of such a constructor at bias \(\gamma=(1-2\nu)\alpha\) is negligible, even for an unbounded decoder. Thus every fixed error \(\eps<(1-2\nu)/2\) is ruled out in this model.
\end{theorem}
\begin{proof}
Use the single block of Section~\ref{sub:circuits}. Independently mark each index with probability \(\alpha\), obtaining a set \(E\). In \eqref{eq:shift}, replace the factor \(\alpha\) by \(\one_{\{i\in E\}}\). Conditioned on the marks each input is a mixed stabilizer state. Forgetting the marks restores exactly \eqref{eq:shift} on each copy. Only the simulator knows \(E\).

For fixed rows, marks and external flags, write \(p_+,p_-\) for the distributions of the entire constructor transcript under the two choices of \(B\), including all controller coins and measurement outcomes. The reported program is a function of this transcript. Under planted samples the decoder of Lemma~\ref{lem:block} still succeeds on average, since its input law is unchanged after averaging the marks. Therefore \(\E_{\rm pl}\tv(p_+,p_-)\ge2\kappa a\). Under uniform samples the marked-input bound of Corollary~\ref{cor:marked} below gives \(\E_{\rm un}\tv(p_+,p_-)=2^{-\Omega_\alpha(m)}\), even with the marks available after measurement.

Draw a fair \(B\), sample \(z\) from \(p_B\), evaluate both \(p_+(z),p_-(z)\), and guess the likelier sign with fair tie breaking. Accept if the guess is correct. The conditional acceptance probability is
\[
  \tfrac12\sum_z\max\{p_+(z),p_-(z)\}=\tfrac12(1+\tv(p_+,p_-)).
\]
Hence the gap is inverse polynomial. It remains to justify the two probability evaluations.

\hd{Representing the state} We use stabilizer simulation~\cite{ag}.
On \(\ell\) qubits, a mixed stabilizer state is a state of the form
\[
 \rho_G=2^{-\ell}\sum_{g\in G}g,
\]
where \(G\) is an abelian group of signed Hermitian Paulis excluding \(-I\). A list of independent generators \(g_1,\ldots,g_h\) specifies it, with \(h\le\ell\).

A computational-basis bit has generator \(Z\) or \(-Z\). A maximally mixed register needs no generators. A marked second register has a single generator, the correctly signed \(P\). Tensor products concatenate generator lists on disjoint supports. The stabilizer ancillas are supplied in the same representation. Clifford gates act by conjugating each generator, so we track a polynomial list of Pauli strings and signs throughout.

\hd{Following a measurement branch}
For a measured Pauli \(Q\), the mean sign \(\tr(\rho_GQ)\) is \(+1\) if \(Q\in G\), \(-1\) if \(-Q\in G\), and zero otherwise. Thus the outcome is deterministic or fair. Membership reduces to binary elimination on Pauli labels, followed by multiplication of the indicated generators to check the sign.

For a possible result \(u\), the postmeasurement state is described by retaining the subgroup of \(G\) commuting with \(Q\) and adjoining \(uQ\) if needed. To verify this, sandwich the Pauli sum by the projector \((I+uQ)/2\). Anticommuting terms vanish. Commuting terms acquire the factor \((I+uQ)/2\), giving the asserted group after normalization. The commuting subgroup is obtained by solving one binary linear equation in the generator exponents. Discarded registers may be kept untouched.

\hd{Evaluating both probabilities}
Sample the controller coins and successive results with these rules. To evaluate the probability of the observed transcript, replay its choices and multiply the conditional probabilities. Replay again under the opposite sign, assigning zero to an impossible branch. All arithmetic has polynomial bit length because the random choices use fair coins and the measurement probabilities are \(0,1/2,1\).

This gives a polynomial-time classical distinguisher. The switch to marked inputs is essential for this simulation. The comparison for larger biases in Section~\ref{sub:comparison} bounds an average statistical distance but provides no efficient likelihood calculation for the unmarked noisy transcript.
\end{proof}

\begin{aside}{Remark on uniform Pauli labels}\label{rem:uniform}
All three hardness conclusions also hold for a uniform nonidentity \(n\)-qubit Pauli \(Q\) and a fair sign in \((I+b\gamma Q)/2^n\). A common random Clifford conjugation of the copies randomizes the hidden label. Its classical description lets the decoder transform the eventual query and correct its sign. Appendix~\ref{sec:uniform} proves this claim, including the cost of sampling and the error in the label distribution.
\end{aside}

\parthead{From measurements to signs}{Reading the record through a distribution of signs}\label{sec:dual}
We now prove Theorem~\ref{lem:random}. We begin with a classical record. Its distribution depends on both a measurement and an input. By changing the order in which we read the Born rule, we can absorb the entire measurement into a collection of ordinary states. The rest of the classical proof will concern a single arbitrary state.

\subsection{Reading a measurement effect as a state}\label{sub:effects}
Let \(\M\) be the fixed measurement and \(a\) one possible classical record. On the input space \(\mathcal H=(\mathbb C^d)^{\otimes t}\), with \(d=2^m\), let \(M_a\) be its positive effect. Omit effects of trace zero. Define
\[
  w_a=\frac{\tr M_a}{d^t},\qquad \sigma_a=\frac{M_a}{\tr M_a}.
\]
The number \(w_a\) is the probability of record \(a\) on a maximally mixed input. In particular, \(\sum_a w_a=1\). The matrix \(\sigma_a\) is positive with trace one. It describes the measurement effect after normalization. It need never be prepared and need not equal any physical state left over after the measurement. Crucially, both \(w_a\) and \(\sigma_a\) are independent of \(P,y,b\).

\hd{One register}
Put \(z=(-1)^y\) for one bit \(y\). With \(t=1\) the probability of the record can be read in two ways,
\[
 \tr\!\left(M_a\frac{I+b\alpha zP}{d}\right)
   =2w_a\,\tr\!\left(\sigma_a\frac{I+b\alpha zP}{2}\right).
\]
The last trace is the probability of observing the sign \(bz\) when measuring \(P\) on \(\sigma_a\) and independently flipping the outcome with probability \((1-\alpha)/2\). Indeed, mixing the projectors for the correct and reversed outcomes with these weights gives the effect \((I+b\alpha zP)/2\). Reversing \(b\) exchanges the two possible noisy signs.

\hd{Several registers}
For an arbitrary state \(\sigma\) on \(\mathcal H\), measure the same \(P\) on each register. Call the resulting string \(Z\in\{\pm1\}^t\). Its coordinates may be correlated. Independently of \(Z\), draw independent signs \(N_i\) of mean \(\alpha\). Let \(D_P^{\sigma,\alpha}\) be the law of \((Z_iN_i)_{i=1}^t\). For any law \(D\) on signs, \(-D\) denotes the law after reversing \emph{all} signs, so \((-D)(z)=D(-z)\).

Write \(z_i=(-1)^{y_i}\). Applying the one-register identity to the tensor product of effects gives
\[
 \Pr[a\mid\tau_{P,y,b}]
 =2^t w_a\,\tr\!\left(\sigma_a\bigotimes_{i=1}^t
                      \frac{I+b\alpha z_iP}{2}\right)
 =2^t w_a D_P^{\sigma_a,\alpha}(bz).
\]
Take the absolute difference of the two record probabilities, sum over \(a\) and divide by two. Averaging over \(y\) means averaging over all \(2^t\) strings \(z\), which cancels the factor \(2^t\). Thus
\begin{equation}\label{eq:noisydual}
 \E_{P,y}\tv(\M(\tau_{P,y,+}),\M(\tau_{P,y,-}))
 =\sum_a w_a\,\E_P\tv(D_P^{\sigma_a,\alpha},-D_P^{\sigma_a,\alpha}).
\end{equation}
For a continuous outcome with a density of effects one integrates instead of summing. The right side is a weighted average. It suffices to bound the reversal distance uniformly over a single state \(\sigma\).

\subsection{Keeping some positions and erasing the rest}\label{sub:retained}
A noisy sign of bias \(p\) can be produced by keeping the true sign with probability \(p\) and replacing it by a fair coin otherwise. Suppose we also tell the observer which positions were kept. The fair coins can then be discarded. We are left with an experiment in which a random subset of the original signs is visible.

Choose \(E\subseteq[t]\) by including each position independently with probability \(p\), independently of the uniformly chosen \(P\ne I\) and of the measurement outcomes. In particular, \(E\) indexes \emph{registers}, and each specific set \(E_0\) occurs with probability \(p^{|E_0|}(1-p)^{t-|E_0|}\). The observer sees both \(E\) and the restriction \(Z_E=(Z_i)_{i\in E}\). For example, if \(t=5\) and \(E=\{2,5\}\), only \((Z_2,Z_5)\) is visible. The observer knows which two registers supplied it. The joint law of these two signs is obtained by summing out coordinates \(1,3,4\).

For fixed \(P,E\) write \(D^\sigma_{P,E}\) for the law of \(Z_E\) before any independent sign noise. Define
\begin{equation}\label{eq:objective}
 \mathcal B_p(\sigma)=\E_{P,E}\tv(D^\sigma_{P,E},-D^\sigma_{P,E}).
\end{equation}
Equivalently, a fair hidden sign multiplies every retained outcome. Given \(P,E\) and these signed outcomes, the best possible probability of guessing that sign is \((1+\mathcal B_p(\sigma))/2\). The empty set contributes zero. If the two signs in our example are equally likely to be \((+,+)\) or \((-,-)\), they are perfectly correlated yet reveal nothing about the hidden sign. If they always equal \((+,+)\), they reveal it perfectly.

\begin{lemma}[Random subsets]\label{lem:subset}
Let \(0<p<1/2\), \(x=p/(1-p)\), \(k=\lfloor2m/25\rfloor\), \(\eta=2^{-m/9}\) and \(v=2^{-5m/16}\). For all sufficiently large \(m\), \(1\le t\le2^{m/1000}\) and every state \(\sigma\),
\begin{equation}\label{eq:subset}
 \mathcal B_p(\sigma)\le B_p:=v+\eta+\frac{t x^{k+1}}{1-x}.
\end{equation}
For fixed \(p<1/2\), put
\[
 \lambda(p)=\min\left\{\frac19,\frac{2}{25}\log_2\frac{1-p}{p}\right\}>0 .
\]
Then \(\mathcal B_p(\sigma)\le (2+t(1-p)/(1-2p))\,2^{-\lambda(p)m}\).
In particular, for polynomial \(t\) and all sufficiently large \(m\),
\[
 \begin{aligned}
 \mathcal B_\alpha(\sigma)&\le 2^{-\lambda(\alpha)m/2}
                 &&(0<\alpha<1/2),\\
 \mathcal B_{\alpha^2}(\sigma)&\le 2^{-\lambda(\alpha^2)m/2}
                 &&(0<\alpha<1/\sqrt2).
 \end{aligned}
\]
Here \(\alpha\) is fixed. For \(0<p\le1/4\), including \(p=1/4\) and \(p=1/16\), the stronger bound \(\mathcal B_p(\sigma)\le 2\cdot 2^{-m/9}\) holds throughout \(1\le t\le2^{m/1000}\).
\end{lemma}

The quantitative consequences follow from \(k+1>2m/25\) and \(x<1\). For \(p\le1/4\), \(x\le1/3\), and the last term of \eqref{eq:subset} is at most \(\tfrac32t\,3^{-k-1}=o(\eta)\) since \((2/25)\log_2 3-1/1000>1/9\). The proof of \eqref{eq:subset} itself occupies Sections~\ref{sec:ops} and~\ref{sec:witness}.

\subsection{What the retained positions mean for the constructor}
The Clifford simulation of Section~\ref{sec:clifford} uses actual marks. We check that the very same quantity \(\mathcal B_p\) controls the simulation even when the marks are disclosed. Fix \(P,E\), choose a uniform sign vector \(z\), and supply the measurement with
\[
 T_{P,E,z,b}=\bigotimes_{i=1}^t\frac{I+\one_{\{i\in E\}} b z_iP}{d}.
\]
The marked registers have a definite \(P\)-sign. Each unmarked register is maximally mixed. In the trace calculation of Section~\ref{sub:effects}, an unmarked register now contributes an identity and puts no constraint on its outcome. Hence
\[
 \Pr[a\mid T_{P,E,z,b}]=w_a 2^{|E|}D^{\sigma_a}_{P,E}(bz_E).
\]
Averaging over the \(2^{|E|}\) values of \(z_E\) gives
\begin{equation}\label{eq:duality}
 \E_z\tv(\M(T_{P,E,z,+}),\M(T_{P,E,z,-}))
 =\sum_a w_a\tv(D^{\sigma_a}_{P,E},-D^{\sigma_a}_{P,E}).
\end{equation}
\begin{corollary}[Disclosed marks]\label{cor:marked}
For any fixed classical-output measurement, averaging the left side of \eqref{eq:duality} over \(P,E\) gives at most \(B_p\) in the range of Lemma~\ref{lem:subset}.
\end{corollary}
\begin{proof}
The average on the right is \(\sum_a w_a\mathcal B_p(\sigma_a)\). Apply the lemma to each state and use \(\sum_a w_a=1\).
\end{proof}

If we forget \(E\), the input averaged over the marks is just \(\tau_{P,y,b}\) with \(\alpha=p\) and \(z_i=(-1)^{y_i}\). Forgetting information cannot increase distance. This already proves a classical bound of \(B_\alpha\) for \(\alpha<1/2\). To reach larger biases, Section~\ref{sub:comparison} will compare the information in a noisy sign with that in a sign retained with probability \(\alpha^2\). We first prove the subset lemma that both comparisons require.

\parthead{Pauli tests and localization}{From reversal probabilities to a single quantum state}\label{sec:ops}
Fix an arbitrary state \(\sigma\) in Lemma~\ref{lem:subset}. Our goal is to show that a random set of observed positions rarely lets us detect a reversal. The obstacle is that the best decision rule may depend on both \(P\) and \(E\). It may even be a complicated function of all observed signs. To compare the information available on two different subsets, we first express every such decision rule in a common language.

\subsection{A test is a rule for guessing which signs were flipped}\label{sub:tests}
Start with two possible laws on the same strings. Under the first, the observer sees a draw from \(\mu\). Under the second, the observer receives the same kind of draw with a specified group of coordinates flipped. Denote the flip by \(R\), so applying it twice gives the original string. Write \(R\mu\) for the resulting law, with \((R\mu)(z)=\mu(Rz)\).

A \emph{test} is a function \(h(z)\in[-1,1]\). We interpret \((1+h(z))/2\) as the probability of guessing the first law. The values \(1,-1,0\) mean respectively to guess the first law, guess the second or toss a fair coin. For equally likely alternatives the success probability is
\[
 \frac12+\frac14\sum_z h(z)\big(\mu(z)-\mu(Rz)\big).
\]
Choose \(h(z)\) to be the sign of the difference, with zero at ties. This maximizes every summand. It also satisfies \(h(Rz)=-h(z)\), since applying \(R\) interchanges the probabilities. For any test with this symmetry, changing variables \(z\mapsto Rz\) gives
\[
 \E_\mu h=\tfrac12\sum_z h(z)\big(\mu(z)-\mu(Rz)\big).
\]
Consequently the best \emph{score}, by which we mean the expected value of the test on the first law, is
\begin{equation}\label{eq:testdual}
 \max_{\substack{|h|\le1\\ h(Rz)=-h(z)}}\E_\mu h
 =\tv(\mu,R\mu).
\end{equation}
For a single sign with \(\Pr[+1]=3/4\), the optimal reversal test is \(h(z)=z\). Its score is \(1/2\), giving success \(3/4\). We will use the same formula for arbitrarily correlated strings.

\textbf{Why use scores?}
Variation distance optimizes a rule separately for each distribution. Once a test has been chosen, its score is linear in the state. We will fix a test that attains the distance for the original state, use linear algebra to change the state, and then allow the test to be optimized again.

\subsection{Encoding a test as an observable}\label{sub:observable}
The Pauli label is known to the person making the guess. Thus a test family \(f=(f_P)_{P\ne I}\) specifies a separate real function \(f_P:\{\pm1\}^t\to[-1,1]\) for each \(P\). A rule that knows only \(Z_E\) is represented by a function on all \(t\) coordinates that ignores those outside \(E\). We impose no limit on the computation used by a test.

Write \(P_i\) for \(P\) on register \(i\) alone. For fixed \(P\) these operators commute. Their joint projector for a string \(z\) is \(\prod_i(I+z_iP_i)/2\). Weighting these projectors by the test values and then averaging over the \(J=d^2-1\) nonidentity Paulis gives
\[
 F_P=\sum_z f_P(z)\prod_{i=1}^t\frac{I+z_iP_i}{2},
 \qquad A(f)=\frac{1}{J}\sum_{P\ne I} F_P .
\]
The eigenvalues of \(F_P\) lie in \([-1,1]\). Thus \(F_P\) and its average \(A(f)\) are Hermitian contractions, meaning their operator norms are at most one. For any state \(\rho\) on these registers, \(\tr(\rho A(f))\) is exactly the expected score when we draw \(P\), measure \(P\) on each register and apply \(f_P\).

\hd{Fixing the score we want to preserve}
For every \(P,E\), use \eqref{eq:testdual} with \(\mu=D^\sigma_{P,E}\) and full reversal on \(E\). Denote a maximizing test by \(f_{P,E}\). We now average these tests into a single family and define its observable,
\begin{equation}\label{eq:fixedscore}
 f^*_P(z)=\E_E f_{P,E}(z_E),\qquad A_0=A(f^*),\qquad
 \tr(\sigma A_0)=\mathcal B_p(\sigma).
\end{equation}
The equality follows by averaging first over \(Z\) and then over \(P,E\). The choice of \(f^*\) depends on \(\sigma\). From this point on \(A_0\) stays fixed. Preserving its expectation will preserve a lower bound on the best attainable average score.

\hd{The next two steps}
We will compare different tests by multiplying their observables. First we need to see how the coordinates used by the tests affect that product. We will then turn an operator bound into a statement about two numerical scores on the same state.

\subsection{Expressing a test as a sum of parities}
A particularly simple test multiplies the signs on some subset \(S\). Its observable is just \(P^S\), whose commutation rules we already know. Fourier expansion lets us reduce every test to such products.

For \(S\subseteq[t]\), let \(\chi_S(z)=\prod_{i\in S}z_i\). Under uniform signs, the mean of \(\chi_S\chi_T\) is zero unless \(S=T\), when it is one. Indeed, any coordinate occurring exactly once has mean zero independently of the others. These \(2^t\) functions therefore form an orthonormal basis of all real functions on the cube. Expanding in this basis gives
\[
 f_P(z)=\sum_S\widehat f_P(S)\chi_S(z),\qquad
 \widehat f_P(S)=2^{-t}\sum_z f_P(z)\chi_S(z).
\]
On a common eigenspace the operator \(P^S=\prod_{i\in S}P_i\) has value \(\chi_S(z)\). Hence
\begin{equation}\label{eq:fourier}
 F_P=\sum_S\widehat f_P(S)P^S .
\end{equation}
The \emph{Fourier support} of the family \(f\) consists of all \(S\) with \(\widehat f_P(S)\ne0\) for at least one \(P\). If a function ignores a coordinate then its coefficients on sets containing that coordinate vanish, by averaging over that sign.

Identify a subset with its indicator vector in \(\F^t\). We write \(S\cdot T=|S\cap T|\bmod 2\). For two Pauli strings \(P,Q\), let \(H_{PQ}\in\{1,-1\}\) be the sign in \(PQ=H_{PQ}QP\). Interchanging \(P^S\) and \(Q^T\) encounters this sign once per common coordinate. Thus
\begin{equation}\label{eq:overlap}
 P^S Q^T=H_{PQ}^{\,S\cdot T} Q^T P^S .
\end{equation}

For instance, products on \(\{1,2\}\) and \(\{2,3\}\) overlap once and inherit the sign \(H_{PQ}\). Products on the same pair overlap twice and commute even when \(P,Q\) anticommute. We will apply the first observation to entire test families when every contributing pair of frequencies overlaps oddly.

\subsection{A cancellation estimate for the commutation signs}
We want to bound a product \(A(f)A(g)\), an average of \(J^2\) terms \(F_P G_Q\), each of norm at most one. Taking absolute values term by term would only give a bound of one. When all the relevant overlaps are odd, \eqref{eq:overlap} lets us reverse the order of the factors at the cost of the sign \(H_{PQ}\). These signs allow cancellation across different pairs of labels, even when the tests depend on the labels. To quantify it, we first compute the norm of the matrix \(H\).

Index \(P\) by \((a,b)\in\F^{2m}\) using factors \(i^{a_jb_j}X^{a_j}Z^{b_j}\). For \(Q\) indexed by \((a',b')\), moving \(X\)'s past \(Z\)'s gives
\[
 H_{PQ}=(-1)^{a\cdot b'+b\cdot a'}.
\]
Include the identity temporarily. The product of two different rows is a nontrivial binary character, meaning a sign of the form \((-1)^{u\cdot x}\) for \(u\ne0\). Its sum is zero by pairing inputs differing where \(u\) is one. Each row has squared length \(d^2\), so the full matrix has norm \(d\). Removing the identity row and column cannot increase this norm.

For arbitrary contractions \(F_P,G_Q\) on a common space,
\begin{equation}\label{eq:cancel}
 \left\|J^{-2}\sum_{P,Q\ne I}H_{PQ} F_PG_Q\right\|_\infty\le d/J .
\end{equation}
To see why the estimate also holds for operator-valued terms, factor the unnormalized sum as
\[
  \sum_{P,Q\ne I}H_{PQ}F_PG_Q
    =\begin{bmatrix}F_{P_1}&\cdots&F_{P_J}\end{bmatrix}
     (H\otimes I)
     \begin{bmatrix}G_{P_1}\\[-2pt]\vdots\\[-2pt]G_{P_J}\end{bmatrix},
\]
where \(P_1,\ldots,P_J\) here enumerate the nonidentity labels and \(H\) is restricted to them. The factors are the block row of the \(F_P\)'s, \(H\otimes I\), and the block column of the \(G_Q\)'s. The column maps \(v\) to \((G_Qv)_Q\), with squared norm at most \(J\norm v^2\). The same argument for the adjoint bounds the row by \(\sqrt J\). Dividing \(\sqrt J\,d\sqrt J\) by \(J^2\) gives the claim. Symmetry gives the same bound in reverse order.

\subsection{Two estimates for averaged tests}
We need two distinct conclusions. Almost commutation will allow us to choose one state with small variances. A small product for tests with odd Fourier overlap will constrain which subsets can simultaneously carry information.
For operators \(A,C\), the commutator is \([A,C]=AC-CA\).
\begin{lemma}[Commutator and product bounds]\label{lem:ops}
All test families satisfy
\begin{equation}\label{eq:commute}
 \norm{[A(f),A(g)]}_\infty\le 2d/J .
\end{equation}
If every \(S\) in the support of \(f\) and every \(T\) in the support of \(g\) satisfy \(S\cdot T=1\), then also
\begin{equation}\label{eq:smallproduct}
 \norm{A(f)A(g)}_\infty\le d/J .
\end{equation}
\end{lemma}
\begin{proof}
When \(H_{PQ}=1\), all \(P_i\) commute with all \(Q_j\), so \([F_P,G_Q]=0\). When \(H_{PQ}=-1\), multiplying by \(-H_{PQ}\) changes nothing. In either case,
\([F_P,G_Q]=-H_{PQ}[F_P,G_Q]\).
Average and apply \eqref{eq:cancel} once for each order of multiplication.

For the second assertion, \eqref{eq:overlap} supplies the same factor \(H_{PQ}\) for every nonzero pair of terms in \eqref{eq:fourier}. Thus \(F_PG_Q=H_{PQ}G_QF_P\). Averaging and applying \eqref{eq:cancel} once gives \eqref{eq:smallproduct}.
\end{proof}

\subsection{Why a special state is needed}
Small operator products do not by themselves make products of expectation values small. For the one-qubit projections \(A=\proj0\), \(C=\proj1\) and vector \((\ket0+\ket1)/\sqrt2\), the two expectations are both \(1/2\) while \(AC=0\).

For a complex unit vector \(\psi\), put \(\br A_\psi=\bra\psi A\ket\psi\) and \(\var_\psi(A)=\norm{(A-\br A_\psi I)\psi}^2\). A small variance means \(A\psi\) is close to a scalar multiple of \(\psi\). By applying Cauchy--Schwarz to the two centered vectors we have
\begin{equation}\label{eq:covariance}
 |\br{AC}_\psi-\br A_\psi\br C_\psi|
 \le\sqrt{\var_\psi(A)\var_\psi(C)}.
\end{equation}
It is therefore enough to find a state that has small variance for \emph{all} averaged tests and still scores well on a particular objective \(A_0\).

\begin{samepage}
\begin{lemma}[Simultaneous localization]\label{lem:local}
Let \(\A\) be any family of Hermitian contractions on a \(D\)-dimensional space, with \(\norm{[A,C]}_\infty\le\delta\) for every \(A,C\in\A\). Fix \(A_0\in\A\), choose \(0<v<1\), and set
\[
 L=\left\lceil 128(1+\log D)/v^2\right\rceil .
\]
If \(L\delta\le v/8\), a unit vector \(\psi\) exists with
\[
 \br{A_0}_\psi\ge\lambda_{\max}(A_0)-v,\qquad
 \var_\psi(A)\le v\quad\text{for every }A\in\A .
\]
\end{lemma}

\end{samepage}
Appendix~\ref{sec:local} proves the lemma with weak binary measurements. Each large variance would leave information in the register. Almost commutation preserves this information. Too many steps would exceed the entropy capacity \(\log D\), regardless of the number of tests.

\subsection{Fixing one state for all later tests}\label{sub:scalar}
We now use the observable \(A_0\) from \eqref{eq:fixedscore}. Apply Lemma~\ref{lem:local} to the family of \emph{all} averaged tests \(A(f)\). The dimension is \(D=2^{mt}\), the commutator bound is \(\delta=2d/J\) from \eqref{eq:commute}, and \(v=2^{-5m/16}\). For \(t\le2^{m/1000}\) the condition holds since
\[
 L\delta/v=O((1+mt)2^{-m/16})=o(1).
\]
Fix the resulting unit vector \(\psi\in(\mathbb C^d)^{\otimes t}\) throughout the proof. Its pure state may be far from \(\sigma\) in trace distance. We preserve one average score. Write
\[
 \Phi(f)=\br{A(f)}_\psi,\qquad \mu_{P,E}=D^{\proj{\psi}}_{P,E}.
\]
Here \(\Phi(f)\) is a real score and \(\mu_{P,E}\) is the sign law on \(E\) in state \(\proj\psi\).

\hd{First consequence: the reversal score survives}
The expectation in \(\sigma\) is at most \(\lambda_{\max}(A_0)\), and localization loses at most \(v\) from this maximum. Therefore
\[
 \mathcal B_p(\sigma)=\tr(\sigma A_0)\le v+\br{A_0}_\psi .
\]
Each of the old tests \(f_{P,E}\) still changes sign under reversal. Its score in the new state is at most the optimum for \(\mu_{P,E}\) by \eqref{eq:testdual}. Averaging gives
\begin{equation}\label{eq:preserved}
 \mathcal B_p(\sigma)\le v+\E_{P,E}\tv(\mu_{P,E},-\mu_{P,E}).
\end{equation}

\hd{Second consequence: odd overlap limits joint scores}
Suppose every frequency \(S\) of \(f\) and every frequency \(T\) of \(g\) satisfy \(S\cdot T=1\). The covariance bound \eqref{eq:covariance} costs at most \(v\), since both variances are at most \(v\). The operator product bound \eqref{eq:smallproduct} then yields
\begin{equation}\label{eq:scalar}
 |\Phi(f)\Phi(g)|\le |\br{A(f)A(g)}_\psi|+v\le d/J+v\le 2v .
\end{equation}
The same \(\psi\) works for tests chosen \emph{after} we learn its sign distributions. We can therefore choose the second test in response to the first and compare many pairs of subsets at once.

\parthead{Binary masks and counting}{From detectable flips to a count of subsets}\label{sec:witness}
Equation~\eqref{eq:preserved} leaves us with one state \(\proj\psi\) and an average over subsets of positions. We first specify exactly which subsets must be counted. We will associate a binary mask to each of them and use \eqref{eq:scalar} to restrict the possible pairings between masks. A rank bound will then control how many of these sets have each size.

\subsection{Which subsets contribute to the average?}
Fix \(E\subseteq[t]\). Let \(\F^E\) denote bit strings whose coordinates are indexed by \(E\). For \(u\in\F^E\), define a flip of the observed signs by
\[
 (R_u z)_i=(-1)^{u_i}z_i\quad(i\in E),\qquad
 \beta_E(u)=\E_P\tv(\mu_{P,E},R_u\mu_{P,E}).
\]
For example, on \(E=\{2,5\}\), \(u=(1,0)\) changes just the second register's sign and \(u=(1,1)\) reverses both. The number \(\beta_E(u)\) is twice the best advantage over random guessing when asked whether this flip occurred, with \(P\) known.

The all-ones vector \(\one_E\) reverses every sign in \(E\). Consequently the average on the right of \eqref{eq:preserved} equals \(\E_E\beta_E(\one_E)\). Set \(\eta=2^{-m/9}\). Call \(E\) \emph{exceptional} if \(\beta_E(\one_E)>\eta\), and denote the family of these subsets by \(\mathcal F\). Membership is decided after averaging over \(P\). Since every distance is at most one,
\begin{equation}\label{eq:payeta}
 \mathcal B_p(\sigma)\le v+\eta+\Pr_E[E\in\mathcal F].
\end{equation}
This elementary split explains the first two terms of Lemma~\ref{lem:subset}. Our remaining goal is to bound the probability in \eqref{eq:payeta} by its third term.

\subsection{Representing detectable flips by one parity condition}
Full reversal tells us which sets to count. To compare two sets \(E\) and \(F\), we will also need flips confined to their intersection. Two simple properties let us pass from the full reversal to these partial flips.

\hd{Composing flips}
Flipping the same sign twice cancels, so \(R_{u+u'}=R_uR_{u'}\). The triangle inequality, with \(R_u\mu_{P,E}\) as intermediate law, gives
\[
 \beta_E(u+u')\le\beta_E(u)+\beta_E(u').
\]
Here we used that applying the same permutation to both laws preserves their distance.

\hd{Testing flips}
The best test of a flip \(u\) has score \(\beta_E(u)\). Indeed, apply \eqref{eq:testdual} for each \(P\), ignore the positions outside \(E\), then average over \(P\). The maximizing family satisfies \(f_P(R_u z)=-f_P(z)\). A parity \(\chi_S\) changes by the factor \((-1)^{S\cdot u}\) under this flip. Uniqueness of Fourier coefficients implies that every frequency in the family obeys
\begin{equation}\label{eq:flipfreq}
 S\subseteq E,\qquad S\cdot u=1.
\end{equation}
Whenever two masks live on different sets of positions, we extend them by zeros to all \(t\) coordinates before taking a dot product.

\hd{Why a binary vector appears}
Call \(u\) a \emph{weak flip} on \(E\) if \(\beta_E(u)\le\eta/t\). At most \(t\) weak flips in succession can change the law by at most \(\eta\). On an exceptional set, full reversal must therefore lie outside their span. A binary linear functional separating it from this span can be written as a dot product with a mask \(w_E\). Each bit of \(w_E\) says whether a flip at that position counts towards the parity of the functional. This vector is selected separately for each \(E\), while the quantum state \(\psi\) stays fixed throughout.

\begin{lemma}[A binary witness for reversal]\label{lem:witness}
For each exceptional \(E\) there is a vector \(w_E\in\F^t\) supported on \(E\), of odd weight, such that for every \(u\in\F^E\), extended by zero,
\begin{equation}\label{eq:witness}
 w_E\cdot u=1\quad\Longrightarrow\quad\beta_E(u)>\eta/t .
\end{equation}
\end{lemma}
\begin{proof}
Let \(U\) be the span of the weak flips. Its elements may have many representations. Choose a basis of \(U\) from the weak flips themselves. Every element is now a sum of at most \(\dim U\le|E|\le t\) such flips. By composition its detectability is at most \(t(\eta/t)=\eta\). In particular \(\one_E\notin U\).

Extend the basis by \(\one_E\) and then to a basis of \(\F^E\). Specify a linear functional by assigning value one to \(\one_E\) and zero to every other basis element. Its values on the \emph{standard coordinate vectors} are the entries of the desired mask \(w_E\). Extend by zero off \(E\). The identity \(w_E\cdot\one_E=1\) means that its weight is odd. Every weak flip is in the kernel, proving \eqref{eq:witness} by contraposition.
\end{proof}

\begin{aside}{A three-coordinate example}
Suppose \(E=\{1,2,3\}\) and the weak flips span the space generated by \(110\) and \(011\). Its four members are \(000,110,011,101\). Full reversal \(111\) is outside this space. We may choose \(w_E=111\), which certifies that every odd flip is detectable above \(\eta/t\). The lemma makes a one-way assertion. A flip pairing to zero with the mask can still be detectable. In particular, we have not assumed that the parity of the three outcomes itself has a large mean.
\end{aside}

Figure~\ref{fig:proof} summarizes the argument up to this point and the two steps that remain. We will show that masks for sets with small intersection must be orthogonal. We will then turn these zeros in the matrix of mask pairings into a count of the sets.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\sffamily\footnotesize,>=Latex,
 card/.style={rounded corners=2pt,minimum width=4.75cm,minimum height=1.48cm,align=center,draw=teal!50,fill=pale,text=ink},
 line/.style={->,muted,thick}]
\node[card] (A) at (0,0){\textbf{One arbitrary state}\\ \(\sigma\) on \(t\) registers\\score \(\mathcal B_p(\sigma)\)};
\node[card] (B) at (5.36,0){\textbf{Averaged observables}\\ \(A(f)\) for bounded tests\\small commutators};
\node[card] (C) at (10.72,0){\textbf{One unit vector}\\ \(\psi\in\mathcal H\) for all tests\\scores \(\Phi(f)\) obey \eqref{eq:scalar}};
\node[card,fill=light,draw=rust!50] (D) at (10.72,-2.16){\textbf{An exceptional set \(E\)}\\ gets a mask \(w_E\in\F^t\)\\detectable partial flips};
\node[card,fill=light,draw=rust!50] (E) at (5.36,-2.16){\textbf{Small intersections}\\ \(|E\cap F|\le k\) forces\\ \(w_E\cdot w_F=0\)};
\node[card,fill=light,draw=rust!50] (F) at (0,-2.16){\textbf{A rank bound}\\count each size \(r\), then\\sum its probability};
\draw[line](A)--(B);\draw[line](B)--(C);\draw[line](C)--(D);\draw[line](D)--(E);\draw[line](E)--(F);
\end{tikzpicture}
\caption{\textbf{Proof of Lemma~\ref{lem:subset}.} Read clockwise. The top row uses a complex Hilbert space. The bottom row uses binary vectors on the set of register positions. The link is a test of whether flipping a chosen group of signs changes their law.}\label{fig:proof}
\end{figure}

\subsection{Two exceptional sets with small intersection}\label{sec:orth}
The counting argument will use a matrix of pairings \(w_E\cdot w_F\). The diagonal equals one by odd weight, and the rank is at most \(t\). We now show that many off-diagonal entries are forced to be zero. The bridge to the quantum argument is \eqref{eq:scalar}, which forbids two large test scores when \emph{every} pair of their Fourier frequencies has odd overlap.

The next argument has to match two different kinds of information. The masks control \emph{which flips} can be detected. The operator bound controls \emph{which Fourier frequencies} two good tests can use. We turn one into the other in two stages. First choose a flip on \(E\) suggested by the mask on \(F\). Then isolate one pattern on \(E\cap F\) in the resulting test and use that pattern as a flip on \(F\). Figure~\ref{fig:pattern} shows why this produces the required odd overlaps.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\footnotesize]
\fill[pale] (1.55,0) rectangle (6.2,2);
\fill[light] (6.2,0) rectangle (10.35,2);
\fill[grey] (10.35,0) rectangle (14.87,2);
\foreach \x/\lab in {3.875/{E\setminus F},8.275/{R=E\cap F},12.61/{F\setminus E}}{
 \node[font=\sffamily\bfseries\small,text=ink] at (\x,2.31){\(\lab\)};}
\draw[white,very thick](1.55,1)--(14.87,1);
\draw[white,very thick](6.2,0)--(6.2,2) (10.35,0)--(10.35,2);
\node[anchor=east,text=ink] at (1.48,1.5){\(S\) in \(f^{(a)}\)};
\node[anchor=east,text=ink] at (1.48,.5){\(T\) in \(g\)};
\node[text=teal] at (3.875,1.5){free};
\node[text=muted] at (3.875,.5){zero};
\node[text=rust] at (8.275,1.5){fixed mask \(a\)};
\node[text=rust] at (8.275,.5){\(a\cdot T=1\)};
\node[text=muted] at (12.61,1.5){zero};
\node[text=teal] at (12.61,.5){free};
\draw[draw=rust,line width=.7pt] (6.25,-.08)--(6.25,-.19)--(10.30,-.19)--(10.30,-.08);
\node[text=rust] at (8.275,-.50){Only this block contributes to \(S\cdot T\).};
\end{tikzpicture}
\caption{\textbf{How the first test determines the second.} Project the first test onto a single intersection pattern \(a\). Choose the second to change sign under flip \(a\). This forces \(S\cdot T=1\) for every surviving pair, even though neither entire frequency is fixed.}\label{fig:pattern}
\end{figure}

\begin{lemma}[Orthogonality on small intersections]\label{lem:orth}
Set \(k=\lfloor 2m/25\rfloor\). For sufficiently large \(m\), any exceptional \(E,F\) with \(|E\cap F|\le k\) satisfy \(w_E\cdot w_F=0\). This includes \(E=F\), so every exceptional set has more than \(k\) elements.
\end{lemma}
\begin{proof}
\step{Getting a test on the first set}
Assume \(|E\cap F|\le k\) and \(w_E\cdot w_F=1\). Put \(R=E\cap F\) and \(u=w_F|_E\), extending by zero outside \(E\). Since \(w_F\) is supported on \(F\), this flip acts only in \(R\). Since \(w_E\) is supported on \(E\), it satisfies \(w_E\cdot u=1\). By Lemma~\ref{lem:witness} the flip is detectable on \(E\). Equation~\eqref{eq:flipfreq} supplies a test \(f\) with
\[
 \Phi(f)>\eta/t,\qquad
 S\subseteq E\ \text{and}\ S\cdot u=1
 \quad\text{for every supported }S .
\]

\step{Fixing one pattern on the intersection}
We need the frequencies of \(f\) to agree on \(R\). We can enforce this while losing a factor at most \(2^{|R|}\) in the score. This is the only step that requires the intersection to be small.

The supported \(S\)'s may meet \(R\) in different patterns. For each \(a\in\F^R\), define
\[
 f_P^{(a)}(z)=2^{-|R|}\sum_{h\in\F^R}(-1)^{a\cdot h}f_P(R_h z),
\]
extending \(h\) by zero. This signed average still has absolute value at most one. By the character identity of Section~\ref{sec:ops}, each frequency \(S\) is multiplied by
\[
 2^{-|R|}\sum_{h\in\F^R}(-1)^{(a+S|_R)\cdot h}=\one_{S|_R=a}.
\]
Thus the projections sum to \(f\). By linearity, some \(a\) has \(\Phi(f^{(a)})>\eta/(t\,2^{|R|})\). Its support is nonempty, and each frequency there has \(S\cdot u=1\), so \(a\cdot w_F=1\) after extending \(a\) by zero.

\step{Using that pattern as a second flip}
The retained pattern \(a\) is supported on \(R\), hence on \(F\). Since \(a\cdot w_F=1\), Lemma~\ref{lem:witness} on \(F\) gives \(\beta_F(a)>\eta/t\). Choose its optimal test \(g\). Then \(\Phi(g)>\eta/t\), and every frequency \(T\) of \(g\) is contained in \(F\) and satisfies \(a\cdot T=1\). Every frequency \(S\) of the first projection meets \(F\) in exactly \(a\). Thus \(S\cdot T=a\cdot T=1\) for \emph{every} such pair.

\step{Contradiction}
Both scores are evaluated on the same state \(\proj\psi\), so \eqref{eq:scalar} applies. It gives
\[
 2v\ \ge\ |\Phi(f^{(a)})\Phi(g)|
 >\frac{\eta^2}{t^2\,2^k}\ge 2^{-m(2/9+2/1000+2/25)}.
\]
This contradicts \(v=2^{-5m/16}\) for large \(m\) because \(2/9+2/1000+2/25<5/16\). Taking \(E=F\) would give \(w_E\cdot w_E=0\) for \(|E|\le k\), contrary to odd weight.
\end{proof}

\subsection{Counting the sets of each size by binary rank}\label{sec:rank}
We have finished using the quantum state. The remaining information is a list of odd-weight masks with known orthogonality relations. Our task is to bound the number of sets in
\[
 \mathcal F_r=\{E\in\mathcal F: |E|=r\}.
\]
Only \(r>k\) is possible. We fix such an \(r\) and take all matrix ranks over \(\F\). The argument uses intersection matrices as in~\cite{gh}.

\hd{What the first matrix accomplishes}
Make a matrix \(W\) with one row \(w_E\) for each \(E\in\mathcal F_r\), and set \(G=WW^{\mathsf T}\). Then \(G_{EF}=w_E\cdot w_F\) and \(\rank G\le t\). Its diagonal consists of ones. If every off-diagonal entry vanished, it would be the identity and we would have at most \(t\) sets. Lemma~\ref{lem:orth} already makes the entries vanish for \(|E\cap F|\le k\). Only the intermediate intersection sizes \(k+1,\ldots,r-1\) can cause trouble.

\hd{Removing the remaining off-diagonal entries}
We seek a matrix \(B\) whose entries vanish throughout the range where we still need zeros, and whose diagonal is one. We will multiply \emph{entry by entry}. The values of \(B\) where \(G\) already vanishes are immaterial. This freedom lets us keep the rank of \(B\) small.

Put \(h=r-k-1\) and define
\[
 b(x)=\binom{x-k-1}{h},\qquad B_{EF}=b(|E\cap F|)\pmod 2 .
\]
For \(x=r\) the upper argument is \(h\) and the binomial is one. For \(k+1\le x\le r-1\) it lies between \(0\) and \(h-1\), so the binomial vanishes. For smaller \(x\) we use the integer convention \(\binom{-a}{h}=(-1)^h\binom{a+h-1}{h}\) for \(a>0\). We evaluate over the integers \emph{before} reducing modulo two. For instance, if \(r=k+2\), we have \(h=1\) and \(b(x)=x-k-1\). This removes the single unwanted size \(k+1\).

\hd{Why the rank is small}
Extracting the coefficient of \(z^h\) from \((1+z)^x(1+z)^{-k-1}\) gives
\[
 b(x)=\sum_{j=0}^h\binom{x}{j}\binom{-k-1}{h-j}.
\]
Indeed, the second factor is the product of \(k+1\) geometric series. Its coefficient at degree \(i\) is \((-1)^i\binom{i+k}{k}\), obtained by splitting \(i\) into \(k+1\) nonnegative parts. Now each entry \(\binom{|E\cap F|}{j}\) counts the \(j\)-sets present in both \(E\) and \(F\). If \(v_U(E)=\one_{U\subseteq E}\), the matrix of these counts is
\[
 \sum_{\substack{U\subseteq[t]\\ |U|=j}} v_U v_U^{\mathsf T}.
\]
Each summand has rank at most one. The expansion of \(b\) therefore gives \(\rank B\le\sum_{j=0}^h\binom tj\).

\hd{Putting the two matrices together}
The entrywise product \(G\circ B\) is the identity. The entrywise product of two outer products is again an outer product, since \((uv^{\mathsf T})\circ(xy^{\mathsf T})=(u\circ x)(v\circ y)^{\mathsf T}\). Decomposing each matrix into as many outer products as its rank gives
\begin{equation}\label{eq:rankcount}
 |\mathcal F_r|=\rank(G\circ B)\le\rank G\,\rank B
 \le t\sum_{j=0}^{r-k-1}\binom tj .
\end{equation}

\subsection{From the count to the probability}
A specified set of size \(r\) has probability \(p^r(1-p)^{t-r}=(1-p)^tx^r\) with \(x=p/(1-p)\). The important feature of \eqref{eq:rankcount} is the shift by \(k+1\). A term indexed by \(j\) can only occur at sizes \(r\ge j+k+1\). For \(p<1/2\), \(x<1\), so each such shift decreases the weight. Summing first over sizes and then interchanging the sums yields
\begin{align*}
 \Pr_E[E\in\mathcal F]
 &= (1-p)^t\sum_{r=k+1}^t|\mathcal F_r|x^r\\
 &\le t(1-p)^t\sum_{j=0}^t\binom tj\sum_{r=j+k+1}^t x^r\\
 &\le t(1-p)^t\sum_{j=0}^t\binom tj x^j\,\frac{x^{k+1}}{1-x}
 = \frac{t x^{k+1}}{1-x}.
\end{align*}
We bounded the inner sum by an infinite geometric series and used \((1-p)(1+x)=1\). Substituting into \eqref{eq:payeta} proves Lemma~\ref{lem:subset}.\donepf

\parthead{Noise and quantum memory}{From retained signs to noisy quantum records}\label{sec:memory}
We return to Theorem~\ref{lem:random}. Lemma~\ref{lem:subset} controls a random selection of exact signs. The theorem concerns noisy observations of all signs and also allows quantum memory. We handle these two differences in order.

\subsection{Why the relevant retention probability is the squared bias}\label{sub:comparison}
This step is a squared-error version of the comparison between a noisy channel and an erasure channel studied in~\cite{pw}. A noisy observation of bias \(\alpha\) can be produced by seeing a clean sign with probability \(\alpha\) and guessing otherwise. To obtain the stronger result we compare only how much each observation increases the squared conditional mean of a hidden bit. For that purpose, seeing a clean sign with probability \(\alpha^2\) already suffices.

\begin{lemma}[Noise versus erasure]\label{lem:comparison}
Let \(B\) be a fair sign, \(X=(X_1,\ldots,X_t)\) any sign vector jointly distributed with \(B\), and \(U\) any common side information. Let \(Y\) be the independently corrupted vector with sign bias \(\alpha\) and let \(R=(E,X_E)\) retain independent positions with probability \(\alpha^2\). All channel randomness is independent of the input. Then
\[
 \E[\E(B\mid U,Y)^2]\le \E[\E(B\mid U,R)^2].
\]
If \(d_Y,d_R\) are the variation distances between the respective observation laws for \(B=+1\) and \(B=-1\), including \(U\), then \(d_Y^2\le d_R\).
\end{lemma}
\begin{proof}
Think of the posterior mean \(\E[B\mid O]\) as the best squared-error estimate of the sign given an observation \(O\). For any observation,
\[
 \E[(B-\E[B\mid O])^2]=1-\E[\E[B\mid O]^2].
\]
Thus the quantity we compare measures the reduction in squared error. Start with all positions noisy. Replace them one at a time by either the exact sign or an erasure flag, according to independent retention coins. The final observation is equivalent to \((E,X_E)\). It suffices to show that each replacement can only improve that estimate on average.

Consider position \(i\) at its replacement step. Condition on \(W\) consisting of \(U\) and all the other observed coordinates. Write \(a=\E[X_i\mid W]\) and \(c=\cov(B,X_i\mid W)\). For a binary observation \(V\), conditional expectation of \(B\) given \(W,V\) is affine in \(V\). Its increment from \(\E[B\mid W]\) is
\[
 \frac{\cov(B,V\mid W)}{\var(V\mid W)}(V-\E[V\mid W]).
\]
Indeed, the increment has zero conditional mean and the indicated covariance with \(V\), which determine an affine function. A constant observation gives zero increment. By squaring and averaging, the increase in the expected squared conditional mean is the squared covariance divided by the variance.

For the corrupted sign the covariance is \(\alpha c\) and the variance \(1-\alpha^2 a^2\). On erasure there is no gain, and on retention one observes \(X_i\) itself. The gains thus satisfy
\[
  \frac{\alpha^2 c^2}{1-\alpha^2a^2}
  \ \le\ \alpha^2\frac{c^2}{1-a^2}.
\]
Both gains vanish for a deterministic \(X_i\). The conditioning law of \(W\) is the same before and after this replacement. Average and iterate, without any independence requirement on the \(X_i\).

To go from squared error back to variation distance, write \(p_\pm(o)\) for the observation laws under \(B=\pm1\). Since the prior is fair, the posterior mean at \(o\) is \((p_+(o)-p_-(o))/(p_+(o)+p_-(o))\) whenever the denominator is positive. Its mean absolute value under the mixture is \(d_O=\tv(p_+,p_-)\). With \(m_Y=\E[B\mid U,Y]\) and \(m_R=\E[B\mid U,R]\) this gives
\[
 d_Y^2=(\E|m_Y|)^2\le \E m_Y^2\le \E m_R^2
 \le \E|m_R|=d_R ,
\]
where the last inequality uses \(|m_R|\le1\).
\end{proof}

\begin{corollary}[Classical records]\label{cor:classical}
The left hand side of \eqref{eq:noisydual} is bounded by \(\sqrt{B_{\alpha^2}}\) for \(0<\alpha<1/\sqrt2\), and also by \(B_\alpha\) when \(\alpha<1/2\).
\end{corollary}
\begin{proof}
Fix one normalized effect \(\sigma_a\) from Section~\ref{sub:effects}. Draw \(P\), measure \(P\) on each register to get \(Z\), and draw an independent fair sign \(B\). Set \(X=BZ\) and \(U=P\) in Lemma~\ref{lem:comparison}. Under erasure the observer learns \(P,E,BZ_E\), so conditioning on the common flags \(P,E\) gives \(d_R=\mathcal B_{\alpha^2}(\sigma_a)\). Under noise the observer learns \(P\) and the independently corrupted vector \(BZ\), so \(d_Y\) equals the average reversal distance for \(\sigma_a\) in \eqref{eq:noisydual}. We conclude
\[
 d_Y\le\sqrt{\mathcal B_{\alpha^2}(\sigma_a)}\le\sqrt{B_{\alpha^2}} .
\]
Sum with weights \(w_a\). The second bound follows by forgetting the marks in Corollary~\ref{cor:marked}.
\end{proof}
The implication from \(p<1/2\) to \(\alpha<1/\sqrt2\) is the source of the improved error range. The square root in the distance estimate changes the exponent and hence the fraction of quantum memory that we may allow.

\subsection{One finite measurement before disclosure}
Corollary~\ref{cor:classical} controls a classical record. A decoder with \(q\) qubits has an extra option. It can wait until it learns \(P,y\) and then choose a measurement. We will replace the retained register by the outcome of a single measurement chosen in advance that allows us to upper bound \(\dist\big(\M(\tau_{P,y,+}),\M(\tau_{P,y,-})\big)\). The same measurement must preserve a useful fraction of the distinguishability for \emph{every} pair of inputs, since we have yet to learn which pair the decoder will face.

Let \(K=2^q\). A finite measurement on \(\mathbb C^K\) is a list of positive semidefinite matrices \(F_g\) summing to \(I_K\). It returns outcome \(g\) with probability \(\tr(F_g\rho)\) on input \(\rho\). For two inputs with difference \(H\), the total variation distance of the resulting laws is \(\tfrac12\sum_g|\tr(F_g H)|\). We need this expression also for differences of blocks of unequal trace.

\begin{lemma}[One fixed finite measurement]\label{lem:gauss}
For each \(K\) there is a finite measurement \((F_g)_g\) such that every Hermitian \(K\times K\) matrix \(H\) satisfies
\begin{equation}\label{eq:gauss}
  \norm H_1\le\sqrt{24K}\sum_g|\tr(F_g H)|.
\end{equation}
\end{lemma}

\hd{Construction}
We choose the measurement so that the second and fourth moments of its quadratic forms are easy to calculate. Let \(R\) take the values \(0,1,2,5\) with respective probabilities \(9/30,15/30,5/30,1/30\). Independently choose \(J\) uniformly from \(\{0,1,2,3,4\}\) and put \(\omega=e^{2\pi i/5}\). Form a vector \(g\in\mathbb C^K\) with independent coordinates distributed as \(\sqrt R\,\omega^J\). Each coordinate takes just sixteen values, including zero. Write \(\pi_g\) for the probability of the vector \(g\) in this finite list and set
\[
  F_g=\pi_g gg^\dagger .
\]
Each coordinate has mean zero and mean squared modulus one. Independence therefore gives \(\sum_g F_g=\E gg^\dagger=I_K\). One may omit the zero effect. The weights \(\pi_g\) define the matrices. The actual probability of observing \(g\) is \(\pi_g g^\dagger\rho g\), which depends on the state.

This is an ordinary finite measurement. For example, the map \(\ket{\psi}\mapsto\sum_g\sqrt{\pi_g}(g^\dagger\psi)\ket{\mathrm{lab}(g)}\), with distinct basis labels for the vectors, is an isometry because the effects sum to identity. Measuring the label register in its computational basis realizes the required probabilities. The comparison is information-theoretic, so we need no efficiency assumption on this measurement.

\subsection{Applying the measurement to a classical and quantum record}
The output of \(\M\) has a quantum block \(\M_a(\rho)\) for each classical outcome \(a\). The trace of the block is the probability of \(a\). For fixed \(P,y\) write
\[
 H_a=\M_a(\tau_{P,y,+})-\M_a(\tau_{P,y,-}).
\]
The two signs can give \(a\) different probabilities. This is why Lemma~\ref{lem:gauss} must allow \(\tr H_a\ne0\).

Let \(\M'\) retain \(a\), measure the register with \((F_g)_g\) and return \((a,g)\). The difference of the two probabilities of this outcome is exactly \(\tr(F_gH_a)\). Trace norms add across the classical blocks. Applying \eqref{eq:gauss} to each block therefore gives
\begin{align*}
 \dist\big(\M(\tau_{P,y,+}),\M(\tau_{P,y,-})\big)
 &=\tfrac12\sum_a\norm{H_a}_1\\
 &\le \tfrac{\sqrt{24K}}2\sum_{a,g}|\tr(F_gH_a)|\\
 &=\sqrt{24K}\,\tv\big(\M'(\tau_{P,y,+}),\M'(\tau_{P,y,-})\big).
\end{align*}
The channel \(\M'\) is fixed before \(P,y\) are drawn. Averaging over these labels and applying Corollary~\ref{cor:classical} now costs a factor of at most \(\sqrt{24K}=\sqrt{24}\,2^{q/2}\). It remains to justify the measurement comparison.

\subsection{Why the cost is a square root of dimension}
\begin{proof}[Proof of Lemma~\ref{lem:gauss}]
Put \(Y=g^\dagger H g\), a real random variable under the weights \(\pi_g\). Then
\[
 \sum_g|\tr(F_g H)|=\E|Y|.
\]
We compare \(\E Y^2\) with \(\tr(H^2)\) and bound \(\E Y^4\) to rule out a second moment dominated by rare outcomes.

\step{The coordinate moments}
For \(1\le j\le4\) the choice of probabilities gives
\[
 \E R^j=\frac{15+5\cdot2^j+5^j}{30}=j!.
\]
For \(0\le a,b\le4\), averaging \(\omega^{(b-a)J}\) gives zero unless \(a=b\), since the only multiple of five in \([-4,4]\) is zero. Consequently
\[
 \E\big[\overline{g_i}^{\,a}g_i^b\big]=
 \begin{cases}a!&a=b,\\0&a\ne b.\end{cases}
\]
This explains both choices in the construction. The phases cancel unequal powers, and the squared moduli give factorials for equal powers.

\step{From coordinate moments to traces}
For \(1\le r\le4\), let \(S_r\) be the permutations of \(\{1,\ldots,r\}\). Independence gives the identity
\[
 \E\!\left[\prod_{h=1}^r\overline{g_{i_h}}g_{j_h}\right]
 =\sum_{\sigma\in S_r}\prod_{h=1}^r\one_{\{j_h=i_{\sigma(h)}\}}.
\]
Indeed, both sides vanish unless each coordinate occurs equally often in the two lists. A coordinate occurring \(a\) times in each list contributes \(a!\) on the left and allows \(a!\) ways of matching its occurrences on the right.

Expand \(Y=\sum_{i,j}\overline{g_i}H_{ij}g_j\) and apply this identity to \(Y^r\). For a fixed permutation the factors become \(H_{i_h,i_{\sigma(h)}}\). Around a cycle of length \(j\) their sum over its indices is \(\tr(H^j)\). For instance, a two-cycle gives \(\sum_{u,v}H_{uv}H_{vu}=\tr(H^2)\). Disjoint cycles use disjoint summation variables. Thus, writing \(p_j=\tr(H^j)\),
\[
 \E Y^r=\sum_{\sigma\in S_r}\prod_{c\ \mathrm{cycle\ of}\ \sigma}p_{|c|}.
\]
The identity and the transposition give \(\E Y^2=p_1^2+p_2\). For \(j\ge2\), the real eigenvalues \(\lambda_i\) of \(H\) satisfy
\[
 |p_j|\le\sum_i|\lambda_i|^j\le p_2^{j/2},
 \qquad p_2=\sum_i\lambda_i^2 .
\]
Hence a cycle of length \(j\), including \(j=1\), contributes at most \((\E Y^2)^{j/2}\) in absolute value. Each of the \(4!=24\) permutations contributes at most \((\E Y^2)^2\) to the fourth moment, giving \(\E Y^4\le24(\E Y^2)^2\).

\step{From the second moment to the mean absolute value}
H\"older's inequality with exponents \(3/2\) and \(3\) gives
\[
 \E Y^2=\E\big[|Y|^{2/3}|Y|^{4/3}\big]
 \le(\E|Y|)^{2/3}(\E Y^4)^{1/3}.
\]
For \(H\ne0\) the second moment is positive. Rearranging and using the fourth-moment bound gives
\[
 \E|Y|\ge \frac{(\E Y^2)^{3/2}}{(\E Y^4)^{1/2}}
 \ge\sqrt{\frac{\E Y^2}{24}}
 \ge\sqrt{\frac{p_2}{24}}.
\]
Finally, \(\norm H_1=\sum_i|\lambda_i|\le\sqrt{Kp_2}\) by Cauchy--Schwarz. This last step accounts for the square root of \(K\) in \eqref{eq:gauss}. The case \(H=0\) is immediate.
\end{proof}

\hd{A short outcome label}
The list has at most \(16^K\) entries, and one can shorten it. For each \(g\) list the real and imaginary entries of \((gg^\dagger)^{\otimes r}\) for \(r=1,2,4\), giving \(D=2(K^2+K^4+K^8)\) real numbers. If more than \(D+1\) vectors have positive weight, these lists admit an affine dependence. Vary the weights along it until one vanishes, keeping their sum and the weighted list fixed. Repeat. This preserves completeness and both moments for every \(H\), so the same proof works with at most \(D+1\) outcomes and \(O(q+1)\) bits per label.

Combining this comparison with Corollary~\ref{cor:classical} proves Theorem~\ref{lem:random}. With \(\lambda(p)\) defined in Lemma~\ref{lem:subset}, the explicit estimate \eqref{eq:subset} gives the following exponents.

For polynomial \(t\), \(\sqrt{B_{\alpha^2}}\le 2^{-c_\alpha m}\) for any fixed \(0<c_\alpha<\lambda(\alpha^2)/2\) and sufficiently large \(m\). Keeping \(q\le c_\alpha m\) leaves exponential decay. At \(\alpha=1/4\), the direct marked bound \(B_{1/4}\le2\eta\) allows \(q\le m/5=n/10\), with exponent \(q/2-m/9\le-m/90\). Indeed, any fixed fraction \(q/n<1/9\) bounded away from \(1/9\) works at this bias.

\parthead{Discussion}{Discussion and open questions}\label{sec:discussion}
\subsection{Which resource creates the separation?}
For the states of Section~\ref{sec:family} the exact answer function has linear size. Proposition~\ref{prop:exhaustive} needs only pairs of copies and linear total copies at fixed bias. The lower bounds still hold if evaluation takes unlimited time. Thus the obstruction in this example is obtaining a useful record during efficient construction. If we insist on measuring fresh copies separately, even the copy complexity becomes exponential.

\hd{One copy at a time} Take \(n=2m\), \(d=2^m\) and the uniform structured labels of Section~\ref{sec:gap}. Suppose only classical information passes between measurements. We show that even with unlimited computation, constant sign advantage on uniform labels requires \(\Omega(2^{m/2})\) copies. First we bound how much one measurement can distinguish the true input from a maximally mixed copy.

Fix \(s\) and any state \(\sigma\) on \(2m\) qubits. Its diagonal blocks \(\sigma_x=\bra{x}\sigma\ket{x}\) on the second register are positive and their traces sum to one. Hence \(H_s=\sum_x(-1)^{s\cdot x}\sigma_x\) has trace norm at most one. Orthogonality of Paulis gives
\[
 \sum_P|\tr(H_sP)|^2=d\,\tr(H_s^2)\le d.
\]
Since \(\tr(H_sP)=\tr(\sigma(Z^s\otimes P))\), the mean absolute coefficient over \(P\ne I\) is at most \(\sqrt{d/(d^2-1)}\) by Cauchy--Schwarz. Apply this to each normalized effect \(M_a/\tr M_a\) with weight \(\tr M_a/2^n\). The weights sum to one, so the mean one-copy total variation against \(I/2^n\) is at most \((\gamma/2)\sqrt{d/(d^2-1)}\).

Replace the input copies by mixed copies in chronological order. At replacement \(i\) all earlier copies have already been replaced, so the preceding transcript is independent of the labels. The one-copy estimate applies conditionally. For fixed labels, later processing is the same channel in the two adjacent experiments. Summing and comparing both signs to the all-mixed experiment bounds the mean sign distance by \(t\gamma\sqrt{d/(d^2-1)}\), proving the claim. \donepf

\subsection{Efficient Pauli boxes for a distribution of queries}\label{sub:pac}
Definition~\ref{def:pauli-box} requires a \emph{single} record to answer every query correctly. For the family \(\rho_{R,b,\gamma}\) this includes the exceptional \(R\), even if it is almost never asked. Suppose instead that we know how to sample the questions that will be asked. We can then allow a small probability of error on a fresh question. This is the probably approximately correct (PAC) formulation of prediction for quantum states~\cite{aaronsonPAC}, specialized here to Pauli observables.

For example, under a uniform query the program that returns one on identity and zero elsewhere misses only a \(4^{-n}\) fraction of queries on the family \(\rho_{R,b,\gamma}\) when \(\eps<\gamma\). At the other extreme, a sampler concentrated on \(R\) supplies that label during construction. The following result handles both examples and every distribution between them, for arbitrary input states.

\begin{theorem}[PAC Pauli boxes]\label{thm:pac}
Fix a constant \(\eps>0\) and let \(0<\eta,\delta<1\). Given independent copies of any \(n\)-qubit state \(\rho\) and independent classical samples from a distribution \(\nu\) on \(\Pset_n\), a learner produces, with probability $1-\delta$ over the randomness of the construction, a classical program \(B\) such that
\[
    \Pr_{P\sim\nu}\!\left[\,|B(P)-\tr(P\rho)|>\eps\,\right]\le\eta.
\]
Here \(\nu\) denotes the query law. It may depend on \(\rho\) and is fixed throughout the experiment. The learner needs only sample access during construction. The numbers of copies and samples, the program length and the evaluation time are polynomial in \(n,1/\eta,\log(1/\delta)\). Construction time is polynomial in the same parameters for an efficient sampler.
\end{theorem}

The difficulty is predicting the answers to questions that did not occur in the sample. The idea behind the construction is to group sampled Paulis with large expectations into commuting families. Measuring a family also gives estimates for all its products, which can include many previously unseen Paulis. A counting argument shows that these products cover enough of the query distribution. The proof is differed to Appendix~\ref{sec:PAC-Pauli-boxes}.

\subsection{A conjectured threshold for efficient construction}\label{sec:conjecture}
Define \(\eps_*\) to be the infimum of the fixed positive errors for which a uniform polynomial-time constructor can produce a classical Pauli box for every state from polynomially many copies.

\begin{conjecture}[Pauli-box threshold]\label{conj:threshold}
The threshold for universal efficient construction is \(\eps_*=1/\sqrt2\). In particular, for every fixed \(\eps>1/\sqrt2\) there is a uniform efficient construction, and for every fixed \(\eps<1/\sqrt2\) there is none.
\end{conjecture}

Three observations motivate this value.

\hd{The lower bound approaches it}
Under either general oracle hardness hypothesis at arbitrarily small \emph{fixed positive} noise rates, for each \(\eps<1/\sqrt2\) we may choose \(\nu\) with \(\eps<(1-2\nu)/\sqrt2\). Combining Section~\ref{sec:oracles} with Theorem~\ref{thm:upper} then gives
\[
  1/\sqrt2\ \le\ \eps_*\ \le\ 1-2h_2^{-1}(1/2).
\]
The right inequality is unconditional. The assumption at \(\nu=1/4\) alone gives only \(1/(2\sqrt2)\) on the left. The limit uses no noiseless LPN assumption.

\hd{Above this value the necessary observables commute}
If \(P,Q\) anticommute, then \((aP+bQ)^2=(a^2+b^2)I\). Take \(a=\mu_P\), \(b=\mu_Q\). The expectation of \(aP+bQ\) is \(a^2+b^2\) and its operator norm is \(\sqrt{a^2+b^2}\), so
\[
 \mu_P^2+\mu_Q^2\le1.
\]
Thus all observables of magnitude strictly above \(1/\sqrt2\) commute pairwise. The geometric bound is tight. The one-qubit state \((I+(X+Z)/\sqrt2)/2\) attains equality with \(X\) and \(Z\).

Given generators of its binary span, one could measure them jointly on each copy and recover all products with their known phases. A union bound would estimate the expectations throughout the span simultaneously. Outside the span the evaluator could answer zero. The difficulty is learning a useful record before knowing which family to measure. This observation motivates the algorithmic half of the conjecture but leaves it open.

\hd{The auxiliary erasure problem has an exact boundary}
The proof reaches \(1/\sqrt2\) through \(p=\alpha^2\). Lemma~\ref{lem:subset} gives a vanishing reversal score below \(p=1/2\). The following converse for the auxiliary problem explains why that particular lemma cannot extend beyond \(1/2\).

\begin{proposition}[Reversal above half retention]\label{prop:retention}
For every fixed \(1/2<p<1\) there are \(t=O_p(m)\) registers and a pure state \(\sigma\) on them for which \(\mathcal B_p(\sigma)\ge 1-2^{-\Omega_p(m)}\).
\end{proposition}
\begin{proof}
Choose odd \(t\) proportional to \(m\), large enough that \(k=(t-2m-1)/2\) exceeds \((1-p)t\) by a positive constant fraction of \(t\). Draw a uniform self-orthogonal \(k\)-dimensional subspace \(C\) of the even-weight space as in Appendix~\ref{sec:code}. For \(m\)-qubit queries the construction of Section~\ref{sec:maskdesign} gives odd masks \(w_P\) with a commuting family consisting of \(P^{w_P}\) and all \(P^c\) for \(c\in C\). Choose any common unit eigenvector and let \(\sigma\) be its pure state.

Let \(R=[t]\setminus E\) be the erased positions. Suppose the projection of \(C\) onto \(R\) is all of \(\F^R\). For each \(P\), choose \(c\in C\) agreeing with \(w_P\) on \(R\). Then \(w_P+c\) is odd and supported on \(E\). Measuring \(P\) on the retained registers gives a deterministic product on this mask because \(P^{w_P+c}=P^{w_P}P^c\) has a definite eigenvalue on \(\sigma\). Full reversal negates that product, so the two laws have disjoint support.

It remains to show that the projection usually is onto. For some fixed \(\delta>0\), concentration gives \(|R|\le k-\delta t\) except with probability \(2^{-\Omega_p(t)}\). For any such fixed \(R\), failure of surjectivity requires a nonzero vector supported on \(R\) orthogonal to \(C\). This vector cannot be the all-ones vector since \(|R|<t\). Equation~\eqref{eq:collision}, with block length \(t\) and dimension \(k\), bounds the probability for each candidate by \(2^{-k}\). A union bound over the candidates gives at most \(2^{|R|-k}\le2^{-\delta t}\). Averaging over \(C,E\) and then fixing a good code proves the claim.
\end{proof}

The comparison in Lemma~\ref{lem:comparison} bounds noisy information from above by erasure information. Its direction matters. Large reversal distance under erasures alone gives no lower bound for noisy signs and supplies no construction at the conjectured threshold.

\subsection{Other open questions}

It remains open whether ordinary LPN hardness suffices for arbitrary efficient constructors. The transcript argument relies on the explicit stabilizer probabilities. Finally, for inverse-polynomial error the general rapid-retrieval question discussed in~\cite{king} is distinct from full-list tomography. The counterexamples of Stempin, Llorens and Huber~\cite{stempin} rule out the proposed universal \(O(\eps^{-2})\) fractional coloring bound. They do not exclude every polynomial bound or other forms of representation.

\section*{Acknowledgments and AI disclosure}
The author is thankful for discussions with Lennart Bittel, Lorenzo Leone, Jose Carrasco, Johannes Jakob Meyer, Vedran Dunjko, and Richard Kueng about this problem. The constructions and proofs presented in this work were generated by OpenAI’s GPT-6.2 Astra and GPT-6.3 Astra. The author reviewed the mathematical arguments and takes full responsibility for the correctness and content of this work.

\clearpage
\appendix
\parthead{Syndrome correction}{A self-orthogonal code with efficient correction}\label{sec:code}
We prove Lemma~\ref{lem:code}. A random short binary code lets us decode by enumeration. To obtain a linear total length and exponentially small error, we regard each block's remaining uncertainty as one field symbol and protect the symbols by an outer code. The central requirement is that all added checks remain orthogonal to each other.

\subsection{Inner checks on a logarithmic block}
Choose \(\theta_0<\theta'<1/2\) and a positive rational \(\lambda<1-2h_2(\theta')\). Take an odd integer \(s\) and let \(r\) be the least odd integer at least \(s/\lambda\). Write \(k=(r-s)/2\). Then \(k/r\ge(1-\lambda)/2>h_2(\theta')\). We will take \(s=\Theta(\log(n+1))\).

In the even-weight symplectic space \(V=\one_r^\perp\subseteq\F^r\), sample a uniform totally isotropic \(k\)-space \(C_i\), meaning that the dot product vanishes on all pairs in it. Starting at the zero space \(U\), choose the next vector uniformly in \((U^\perp\cap V)\setminus U\) and add it to the span. All ordered isotropic bases are equally likely since the numbers of choices depend only on the current dimension. All \(k\)-spaces in question have equally many ordered bases. Each step is Gaussian elimination followed by uniform sampling and rejection of vectors in \(U\). The rejection probability is at most \(1/4\) before the final choice. We analyze ideal sampling and cap each rejection loop at a sufficiently large multiple of \(n+\log(rN+2)\) trials in the implementation, declaring failure on timeout. Here \(N\) below is the number of blocks. The total timeout probability can be made less than \(2^{-4n-6}\).

For a nonzero \(a\ne\one_r\), its projection \(\bar a=a+(a\cdot\one_r)\one_r\) is nonzero in \(V\). Then
\begin{equation}\label{eq:collision}
 \Pr[a\in C_i^\perp]=
 \frac{2^{r-1-k}-1}{2^{r-1}-1}\le2^{-k}.
\end{equation}
Indeed, every nonzero vector of \(V\) can be the first member of a symplectic basis. A change of such bases preserves the law of \(C_i\). All nonzero vectors therefore have equal inclusion probability in \(C_i^\perp\cap V\), which has dimension \(r-1-k\). Counting gives \eqref{eq:collision}.

Enumerate the errors of weight at most \(\theta' r\) and look for a unique match to the inner syndrome. On failure choose any consistent representative by elimination. The true error misses this ball with probability \(e^{-\Omega(r)}\) by the concentration estimate of Lemma~\ref{lem:bell}. The ball has at most \(2^{rh_2(\theta')}\) elements, since each has probability at least \(2^{-rh_2(\theta')}\) under independent \(\Ber(\theta')\) bits. Two different candidates differ by neither zero nor \(\one_r\). Conditioned on a fixed true error in the ball, the union bound and \eqref{eq:collision} give collision probability at most \(2^{rh_2(\theta')-k}\). Thus the inner estimate equals the true error except with probability at most \(e^{-c r}\) for some \(c>0\) and all sufficiently large \(r\). Enumeration costs \(2^{O(r)}\).

\subsection{The remaining uncertainty as a field symbol}
Let \(F=\mathbb F_{2^s}\) and write \(\mathrm{T}(x)=\sum_{j=0}^{s-1}x^{2^j}\) for its trace to \(\F\). We can construct the field by enumerating monic degree \(s\) binary polynomials and testing irreducibility by trial division, in \(2^{O(s)}\) time. Existence also follows by taking the roots of \(x^{2^s}-x\) in a splitting field. These \(2^s\) distinct roots form a field, and elements of proper subfields number at most \(\sum_{j=1}^{\lfloor s/2\rfloor}2^j<2^s\), so some element has degree \(s\).

On \(F\) the binary pairing \((x,y)\mapsto\mathrm{T}(xy)\) is nondegenerate, since \(s\) is odd and \(\mathrm{T}(x x^{-1})=1\) for \(x\ne0\). Also \(\mathrm{T}(x^2)=\mathrm{T}(x)\). Thus the orthogonal complement of \(1\) is alternating and nondegenerate. On the other hand, \(C_i^\perp/C_i\) has dimension \(r-2k=s\), with the same decomposition into the line of \(\one_r\) and its symplectic complement. Matching symplectic bases and the two distinguished vectors gives a binary linear isometry. Choose a linear lift \(\ell_i:F\to C_i^\perp\) by choosing representatives for a basis. Consequently
\[
  \ell_i(x)\cdot\ell_i(y)=\mathrm{T}(xy),\qquad
  C_i^\perp=C_i\oplus\ell_i(F).
\]
Since the inner estimate has the right syndrome, its difference from truth lies in this direct sum. The second component is the only one still needed.

\subsection{Outer checks and decoding}
Let \(N=2^s-1\), index blocks by \(x\in F^\times\), and set \(K=\lfloor N/4\rfloor\). Use independent inner codes. Define the field-linear code
\[
 R=\left\{\left(\sum_{j=1}^{K} a_jx^j\right)_{x\in F^\times}: a_j\in F\right\}.
\]
For \(1\le j<N\), \(\sum_{x\ne0}x^j=0\). Multiplying all indices by a field element whose \(j\)-th power differs from one proves the identity, and such an element exists by the polynomial root bound. Hence \(R\) is self-orthogonal for the field dot product. Its dual consists exactly of evaluations of polynomials of degree \(< N-K\). These evaluations are orthogonal to \(R\) by the same sum and form an \(N-K\) dimensional space by the root bound. Orthogonality to every element of \(R\) for the trace pairing gives the same dual since every field multiple of a check is again a check.

Let \(C\) be the sum of the inner checks and all blockwise lifts of \(R\). They are mutually orthogonal by the isometries. Its odd length and quotient dimension are
\[
 t=rN,\qquad t-2\dim C=rN-2(kN+sK)=s(N-2K).
\]
Subtract the contributions of the inner estimates from the outer syndrome. What remains is the syndrome of the residual symbol vector \(d\in F^N\), with one possible nonzero coordinate for each incorrectly decoded block. Find any \(a\) having that syndrome by binary elimination. Then \(a+d\) belongs to \(R^\perp\). If at most \(u=\lfloor K/2\rfloor\) blocks failed, \(a\) differs from this codeword at at most \(u\) evaluations.

For clarity, the following interpolation solves the decoding problem. Find a nonzero pair of polynomials \((L,Q)\) with
\[
 \deg L\le u,\qquad \deg Q<N-K+u,\qquad Q(x)=a_xL(x)\quad(x\in F^\times).
\]
These are linear constraints. If \(f\) evaluates to \(a+d\), a locator \(L\) vanishing on the erroneous coordinates gives a solution with \(Q=Lf\). Any nonzero solution has \(L\ne0\), since otherwise \(Q\) would vanish at all \(N\) points. The difference \(Q-Lf\) vanishes on at least \(N-u\) points and has degree \(<N-K+u\le N-u\). Thus division gives \(f\), and hence \(d\). Correcting each inner estimate by \(\ell_i(d_i)\) leaves only elements of the inner checks, as required. On an inconsistent solve the decoder may report failure.

\hd{Parameters}
With ideal sampling the block failure events are independent for a fixed query. The probability of more than \(u\) failures is at most \(2^N\exp[-cr(u+1)]\le e^{-c' rN}\) for some \(c'>0\) once \(s\) is large. Choose the smallest sufficiently large odd \(s\) with \(s(2^s-1)\ge A(n+1)\), for a sufficiently large fixed \(A\). Successive candidate values of this product grow by a bounded factor. Thus \(t=O_{\theta_0}(n)\), \(s(N-2K)\ge2n+1\), and the last bound together with sampling timeouts is below \(2^{-4n-4}\). All enumerations have polynomial cost. This proves Lemma~\ref{lem:code}.\donepf

\parthead{Simultaneous localization}{Why almost commuting tests admit one useful state}\label{sec:local}
This appendix proves Lemma~\ref{lem:local}. The argument takes place on an arbitrary \(D\)-dimensional space. We will associate two objects with each history \(h\) in a binary measurement tree. The first is a unit vector \(\phi_h\), the actual state at that time. The second is a density matrix \(\rho_h\), the average state at the \emph{end} of the experiment conditional on history \(h\). Variance is computed in the former and entropy in the latter.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,font=\sffamily\small,
 state/.style={draw=teal!55,fill=pale,rounded corners=2pt,text=ink,minimum width=2.2cm,minimum height=.76cm},
 avgstate/.style={draw=rust!55,fill=light,rounded corners=2pt,text=ink,minimum width=2.2cm,minimum height=.76cm}]
\node[state] (a) at (1.3,0) {\(\phi_h\)};
\node[state] (b) at (5.0,.73) {\(\phi_{h+}\)};
\node[state] (c) at (5.0,-.73) {\(\phi_{h-}\)};
\node[avgstate] (d) at (10.4,.73) {\(\rho_{h+}\)};
\node[avgstate] (e) at (10.4,-.73) {\(\rho_{h-}\)};
\node[avgstate] (f) at (14.2,0) {\(\rho_h\)};
\draw[muted,->](a)--node[above]{\(p\)}(b);
\draw[muted,->](a)--node[below]{\(1-p\)}(c);
\draw[muted,->,dashed](b)--node[above,font=\sffamily\footnotesize]{future average}(d);
\draw[muted,->,dashed](c)--node[below,font=\sffamily\footnotesize]{future average}(e);
\draw[muted,->](d)--node[above]{\(p\)}(f);
\draw[muted,->](e)--node[below]{\(1-p\)}(f);
\end{tikzpicture}
\caption{\textbf{A single step of the entropy argument.} The arrows at right express the convex combination of two conditional means. Every matrix on the right refers to the same final time.}\label{fig:tree}
\end{figure}
Use \(v,\delta,L,A_0\) as in Lemma~\ref{lem:local}. We argue by contradiction. If no such vector exists, we can repeatedly measure an observable of large variance while staying near the maximum of \(A_0\) on most branches. Each measurement then leaves evidence of its outcome in the final state. We will quantify this evidence using entropy. A \(D\)-dimensional state cannot retain the amount that \(L\) such steps would require.

\subsection{Constructing the measurement tree}\label{sub:tree}
Assume the conclusion of Lemma~\ref{lem:local} is false. Start at a top eigenvector of \(A_0\) and proceed for \(L\) steps. A node is a particular history of measurement outcomes, together with the unit vector \(\phi\) reached on that history.

If \(\lambda_{\max}(A_0)-\br{A_0}_\phi>v\), stop measuring on this branch and keep the state fixed until the final step. Call all other nodes active. At an active node the assumed failure of the lemma guarantees an \(A\in\A\) with \(\var_\phi(A)>v\). Choose one such \(A\), possibly depending on the history. Only finitely many choices are needed even if the family is infinite.

We use a binary measurement that gives partial information about \(A\). For \(b=\pm1\), set
\[
 M_b=(I+bA/2)/2,\qquad K_b=\sqrt{M_b}.
\]
The two effects sum to identity and their eigenvalues lie in \([1/4,3/4]\). Outcome \(b\) has probability \(\norm{K_b\phi}^2\), and its child vector is \(K_b\phi/\norm{K_b\phi}\). In particular, all branches remain pure. The lower bound \(K_b\ge I/2\) lets us control the disturbance of other observables.

\subsection{How far can later steps move an expectation?}
Fix \(C\in\A\). The expected value of \(C\) after one step, averaged over that step's outcome, is the expectation before the step of \(\sum_b K_b C K_b\). To compare this with \(C\), first bound the commutator \(U=[K_b,C]\). Expanding the products gives
\[
 K_bU+UK_b=[M_b,C],\qquad
 U=\int_0^\infty e^{-uK_b}[M_b,C]e^{-uK_b}\,du .
\]
For the integral identity differentiate \(e^{-uK_b}Ue^{-uK_b}\) and integrate to infinity. Its boundary term there vanishes because \(\norm{e^{-uK_b}}_\infty\le e^{-u/2}\). Since \(\norm{[M_b,C]}_\infty\le\delta/4\), we have \(\norm U_\infty\le\delta/4\). It follows that
\[
 \left\|\sum_b K_b C K_b-C\right\|_\infty
 =\left\|\sum_b[K_b,C]K_b\right\|_\infty\le \delta/2.
\]
At a stopped node the change is zero. Conditioning on successive histories and adding the expected changes shows that, starting at \emph{any} node, the mean final expectation of the fixed \(C\) is within \(L\delta\) of its present value. Future measurements may be adaptive.

Apply this conclusion to \(C=A_0\) at the root. The final loss from its maximum is nonnegative, has mean at most \(L\delta\), and exceeds \(v\) on each stopped branch. Hence the probability of stopping is at most \(L\delta/v\le1/8\). At every depth at least \(7/8\) of the probability mass is active.

\subsection{An entropy inequality for a binary choice}\label{sec:entropy}
Each active node has two possible children. To count the information that survives later steps, associate to each child the \emph{average final state} conditioned on taking that child. We first prove that if a bounded observable distinguishes the two child averages, the parent average has detectably larger entropy than their mean entropy.

Using natural logarithms, the von Neumann entropy is \(S(\rho)=-\tr(\rho\log\rho)\), with \(0\log0=0\). For states in dimension \(D\), \(0\le S(\rho)\le\log D\). Indeed, for positive eigenvalues \(\lambda_i\), concavity of \(\log\) gives \(\sum_i\lambda_i\log(1/\lambda_i)\le\log(\sum_i\lambda_i/\lambda_i)\le\log D\).

\begin{lemma}[Entropy gained by mixing]\label{lem:entropy}
Let \(\rho=p\rho_++(1-p)\rho_-\) for two states and \(p\in[0,1]\). For any Hermitian contraction \(C\) write \(x_\pm=\tr(C\rho_\pm)\). Then
\begin{equation}\label{eq:entropy}
 S(\rho)-pS(\rho_+)-(1-p)S(\rho_-)
 \ge \tfrac12 p(1-p)(x_+-x_-)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Set \(H=\rho_+-\rho_-\) and \(R(u)=\rho_-+uH\). On the span of the ranges of the two states, \(R(u)\) is positive definite for \(0<u<1\). Work there and compress \(C\) to this space. We will bound the curvature of \(S(R(u))\) along this line.

By diagonalization the scalar formula for the logarithm and its matrix derivative give
\begin{align*}
 \log R&=\int_0^\infty\big((1+r)^{-1}I-(R+rI)^{-1}\big)\,dr,\\
 \frac{d}{du}\log R&=\int_0^\infty (R+rI)^{-1}H(R+rI)^{-1}\,dr .
\end{align*}
Differentiate the inverse using \((R+rI)(R+rI)^{-1}=I\). Locally the integrand of the derivative is bounded by \(\norm H_\infty/(\lambda_{\min}(R)/2+r)^2\), which is integrable. In an eigenbasis of \(R\), the trace of \(R\frac{d}{du}\log R\) is \(\sum_i H_{ii}=\tr H=0\). Thus the first derivative of the entropy is \(-\tr(H\log R)\), and
\[
 -\frac{d^2}{du^2}S(R(u))=
 \sum_{i,j}|H_{ij}|^2\int_0^\infty\frac{dr}{(\lambda_i+r)(\lambda_j+r)}
 \ge\sum_{i,j}\frac{2|H_{ij}|^2}{\lambda_i+\lambda_j}.
\]
For the inequality bound the denominator by the square of the arithmetic mean and integrate. Weighted Cauchy--Schwarz bounds \(|\tr(CH)|^2\) by this last sum times
\(\sum_{i,j}(\lambda_i+\lambda_j)|C_{ij}|^2/2=\tr(RC^2)\le1\).
Consequently \(S(R(u))+\tfrac12u^2|\tr(CH)|^2\) is concave. Compare its value at \(p\) with the chord between zero and one, using continuity at the endpoints. Rearranging gives \eqref{eq:entropy}.
\end{proof}

We finish the proof of Lemma~\ref{lem:local}. The crucial point is to use the same final time for every node. This will allow intermediate entropy terms to cancel.

\subsection{How evidence of one outcome survives}
Condition on reaching an active node with vector \(\phi\) and chosen observable \(A\). Let \(B\) be the next sign. Let \(X_b\) be the expectation of \(A\) immediately after outcome \(b\). Since \(K_b\) commutes with \(A\),
\[
 \E B=\br A_\phi/2,\qquad \E X_B=\br A_\phi,\qquad
 \E[BX_B]=\br{A^2}_\phi/2.
\]
For example, the last identity uses \(\sum_b b K_b A K_b=A^2/2\). The covariance, defined by \(\cov(U,V)=\E[UV]-\E U\,\E V\), therefore satisfies
\[
 \cov(B,X_B)=\tfrac12\var_\phi(A)>v/2 .
\]

Let \(\rho_b\) be the conditional mean of the final state given this node and outcome \(b\). Put \(x_b=\tr(A\rho_b)\). Applying Section~\ref{sub:tree} from each child with \(C=A\) yields \(|x_b-X_b|\le L\delta\). Each of the two terms in the covariance changes by at most \(L\delta\), so
\[
 \cov(B,x_B)\ge v/2-2L\delta\ge v/4.
\]
With \(p=\Pr[B=+1]\), direct expansion gives \(\cov(B,x_B)=2p(1-p)(x_+-x_-)\). By Lemma~\ref{lem:entropy}, the entropy of \(p\rho_++(1-p)\rho_-\) exceeds the mean child entropy by at least
\[
 \frac{\cov(B,x_B)^2}{8p(1-p)}\ge\frac{v^2}{32}.
\]

\subsection{Adding over the tree}
Attach to each node the entropy of the average final state conditioned on reaching it. A stopped node contributes zero difference. Multiply each parent-minus-children difference by the probability of reaching that parent, and sum. Each non-root internal entropy appears once positively and once negatively, both times multiplied by its own node probability.

Only the root entropy minus the mean leaf entropy remains. This is at most \(\log D\). On the other hand, the active mass is at least \(7/8\) at every depth. Hence the same sum is at least
\[
 \frac78 L\frac{v^2}{32}>\log D ,
\]
by our choice of \(L\). The contradiction proves Lemma~\ref{lem:local}. \donepf

\begin{aside}{Why use the final time}
The immediate postmeasurement vectors are useful for computing the covariance. Their entropies would be useless for this sum. They are all pure, and an immediate postmeasurement state need not equal the average final state of its descendants.
\end{aside}

\parthead{The distance oracle}{A direct protocol for the distance oracle}\label{sec:oracle}
Section~\ref{sub:oraclequery} asked about two circuits of total length \(N\) preparing states \(\rho_0,\rho_1\) on the same register \(R\). Write \(\epsilon=2^{-10-\lceil\log_2(N+1)\rceil^2}\). The yes case has distance at least \(1-\epsilon\), the no case at most \(\epsilon\). We prove that this particular promise problem belongs to \(\QS\).

\subsection{What has to be proved}
A polynomial-time quantum verifier interacts with an unbounded prover. We must verify three requirements.
\begin{enumerate}
\item \emph{Completeness.} On a yes instance the honest prover causes acceptance with probability at least \(2/3\).
\item \emph{Soundness.} On a no instance no prover causes acceptance with probability above \(1/3\).
\item \emph{Statistical zero knowledge.} On yes instances, for each efficient verifier, even a dishonest one, an efficient simulator can reproduce its final view with negligible trace distance. The guarantee includes arbitrary auxiliary inputs entangled with an untouched reference.
\end{enumerate}
We follow the state distinguishability and rewinding ideas of Watrous~\cite{watrous}. The protocol uses one idea. The prover commits to a first register before learning which of two pure states the verifier will test. In the yes case a local operation on the remaining register suffices to pass either test.

\subsection{Preparing the two tests}
A purification of \(\rho_i\) is a unit vector \(\ket{\phi_i}_{RT}\) whose reduced state on \(R\) is \(\rho_i\). Keep discarded work registers and record measurement outcomes coherently to purify each circuit, padding \(T\) with zeros to a common dimension at least that of \(R\). Add a flag qubit \(F\), put \(S=FT\), and define
\[
 \ket{u_j}=\frac{\ket0_F\ket{\phi_0}_{RT}+(-1)^j\ket1_F\ket{\phi_1}_{RT}}{\sqrt2},
 \qquad j=0,1 .
\]
The two vectors differ only in the relative phase of the flagged branches. They can be prepared by controlling each purified circuit on the flag and changing the phase when \(j=1\). The verifier can project onto either vector by undoing this preparation and testing whether all the qubits are zero. We use controlled elementary gates and their inverses, or negligible-error implementations.

\begin{aside}{Why the phase is useful}
If \(\rho_0,\rho_1\) are almost perfectly distinguishable on \(R\), a unitary on \(R\) can supply opposite phases to their two branches with little disturbance. The verifier can check the resulting phase by testing the full state on \(S,R\). We quantify this overlap below.
\end{aside}

\subsection{The challenge and the honest response}\label{sub:honest}
For a Hermitian matrix, its spectral sign acts by \(+1\) on nonnegative eigenvalues and by \(-1\) on negative ones. Let \(V\) be the spectral sign of \(\rho_0-\rho_1\). It is a Hermitian unitary and
\[
 \tr\big(V(\rho_0-\rho_1)\big)=\norm{\rho_0-\rho_1}_1 .
\]
The prover alone will use \(V\). The verifier only needs the efficient tests for \(u_j\).

\begin{enumerate}
\item The prover prepares \(\ket{u_0}\), sends \(S\) to the verifier, and keeps \(R\).
\item The verifier samples a fair bit \(j\) and sends it to the prover in the computational basis.
\item The prover measures the challenge bit in that basis, applies \(V^j\) to \(R\), and sends \(R\) back. The measurement of the challenge is specified even for a verifier that sends a superposition.
\item The verifier accepts exactly when the joint projection onto \(\ket{u_j}\) succeeds.
\end{enumerate}

\subsection{Completeness and an estimate for simulation}
Write \(\ket{v_j}=(I_S\otimes V^j)\ket{u_0}\) for the actual joint state after the honest response. For challenge zero the desired state is obtained exactly. For challenge one the orthogonal flags remove cross terms, giving
\begin{align*}
 \br{u_1|v_1}
 &=\tfrac12\big(\bra{\phi_0}V_R\ket{\phi_0}-\bra{\phi_1}V_R\ket{\phi_1}\big)\\
 &=\tfrac12\tr(V(\rho_0-\rho_1))=\dist(\rho_0,\rho_1).
\end{align*}
Here \(V_R\) acts as identity on \(T\). On a yes instance this real overlap is at least \(1-\epsilon\). Averaging the squared overlaps over the two challenges gives acceptance at least
\[
 \tfrac12\big(1+(1-\epsilon)^2\big)\ge1-\epsilon.
\]
We also obtain
\begin{equation}\label{eq:unitcloseness}
 \norm{\ket{u_j}-\ket{v_j}}\le\sqrt{2\epsilon}\quad(j=0,1),
\end{equation}
since the squared norm equals two minus twice the real overlap. This estimate matters because a simulator can prepare the \(u_j\)'s efficiently, whereas producing the \(v_j\)'s directly would require the prover's operation.

We will repeat this interaction five times with fresh registers and accept only when all five tests pass. The union bound gives overall completeness at least \(1-5\epsilon>2/3\). We next verify soundness.

\subsection{Soundness against a cheating prover}\label{sec:sound}
The prover sends \(S\) before receiving the challenge. Its later action on \(R\) cannot change the reduced state already held by the verifier. We will show that on a no instance the two desired states have almost perfectly distinguishable reductions on \(S\). A single first message cannot be close to both.

\hd{Close outputs admit close purifications}
We claim that \(\dist(\rho_0,\rho_1)\le\epsilon\) implies the existence of a unitary \(W\) on \(T\) such that
\begin{equation}\label{eq:purif}
 \operatorname{Re}\br{\phi_0|I_R\otimes W|\phi_1}\ge1-\epsilon .
\end{equation}
Set \(A=\sqrt{\rho_0}\), \(B=\sqrt{\rho_1}\), \(X=A-B\), and let \(J\) be the spectral sign of \(X\). Using \(A^2-B^2=AX+XB\) and cyclicity of trace,
\[
 \norm{\rho_0-\rho_1}_1\ge\tr(J(A^2-B^2))
 =\tr(|X|(A+B))\ge\tr X^2.
\]
In each eigenvector of \(X\) of eigenvalue \(x\), positivity of \(A,B\) gives \(\br{A+B}\ge|\br{A-B}|=|x|\), proving the last step. Expanding \(\tr X^2=2-2\tr(AB)\) gives \(\tr(AB)\ge1-\epsilon\).

In fixed bases the vector \(\sum_{ij}A_{ij}\ket i_R\ket j_T\) purifies \(\rho_0\) since \(AA^\dagger=\rho_0\). The analogous vector for \(B\) purifies \(\rho_1\). Their overlap is \(\tr(AB)\). For any purification, expanding in an eigenbasis on \(R\) gives mutually orthogonal coefficient vectors on \(T\) with squared lengths the eigenvalues. A unitary on \(T\) matching the normalized nonzero vectors and extended on their complements therefore relates any two purifications of the same state. Apply this to both canonical vectors and combine the two unitaries to obtain \eqref{eq:purif}.

\hd{Incompatible first messages}
Let \(\sigma_j=\tr_R\proj{u_j}\). The observable \(C=\ket0\!\bra1_F\otimes W+\ket1\!\bra0_F\otimes W^\dagger\) on \(S\) squares to identity. Its two expectations are the real overlap in \eqref{eq:purif} and its negative. Section~\ref{sec:basics} gives \(\dist(\sigma_0,\sigma_1)\ge1-\epsilon\).

For any strategy let \(\omega\) be the first message and \(p_j\) its acceptance probability on challenge \(j\). Then \(\dist(\omega,\sigma_j)\le\sqrt{1-p_j}\). Indeed, purify the joint state at the test, project onto \(u_j\), and normalize. The overlap with the original vector is \(\sqrt{p_j}\). Two unit vectors of overlap of modulus \(c\) have trace distance \(\sqrt{1-c^2}\), by diagonalizing the projector difference on their span. Trace out all but \(S\). For \(p_j=0\) the bound is automatic.

Thus \(1-\epsilon\le\sqrt{1-p_0}+\sqrt{1-p_1}\le2\sqrt{1-(p_0+p_1)/2}\). Single-round success is at most \(1-(1-\epsilon)^2/4<0.76\). The bound holds even conditioned on earlier successes, since the argument allowed an arbitrary initial prover strategy. Five consecutive successes therefore have probability at most \(0.76^5<1/3\). \donepf

\subsection{Simulation against a dishonest verifier}\label{sec:sim}
We must reproduce the verifier's view without the unbounded prover. An efficient simulator can prepare the intended final vector \(u_j\) if it knows the challenge in advance. But a dishonest verifier may choose its challenge only after processing the first message. The simulator will guess the challenge coherently and correct an incorrect guess with a reflection.

We first analyze an ideal procedure that uses the actual response vectors \(v_j\). It exactly reproduces the honest interaction. We will then replace these vectors by the efficiently preparable \(u_j\)'s and bound the error.

\hd{The ideal procedure}
Let \(W\) be the verifier's prior memory. Its computation from receipt of \(S\) until it sends a challenge qubit can be implemented by a unitary \(U\) with fresh zero ancillas, keeping the environment. The simulator has the verifier's circuit and can reverse it. An untouched reference can be included throughout by tensoring every map with identity.

An isometry is a linear map \(J\) satisfying \(J^\dagger J=I\), such as adjoining clean registers and then applying a unitary. Define an isometry \(J_*\) on \(W\) by the following operations.
\begin{enumerate}
\item Prepare a private guess register \(G\) in \((\ket0+\ket1)/\sqrt2\).
\item Conditioned on \(G=j\), prepare \(\ket{v_j}\) on \(S,R\).
\item Run \(U\) on the prior memory, the supplied \(S\) and its fresh workspace. Call the challenge qubit \(C\).
\end{enumerate}
Let \(\Pi\) project onto agreement of \(G,C\). The vectors \(v_j\) differ from \(u_0\) only by a unitary on \(R\), which \(U\) never accesses. Thus the probabilities of the two challenge values are independent of the guess. Agreement has probability \(1/2\) on every unit input \(w\). Since equality of quadratic forms determines a Hermitian operator, this means
\begin{equation}\label{eq:half}
 J_*^\dagger\Pi J_*=\tfrac12 I .
\end{equation}

Conditioned on agreement, discarding the guess and challenge and supplying \(R\) gives the real interaction. To see why, commute the controlled \(V^j\) on \(R\) past \(U\) and the agreement projection. After the projection, the guess equals the challenge. Tracing out the two equal bit registers removes coherence between challenge values, just as the honest prover's measurement does. The factor \(1/\sqrt2\) from guessing cancels on normalization.

\begin{aside}{Why we cannot simply restart}
An unknown auxiliary quantum input may be entangled with another register. We have no fresh copy of it after a failed guess. The identity \eqref{eq:half} makes it possible to correct the failure on the same registers.
\end{aside}

\hd{Correcting a failed guess}
For a unit input \(w\), define the normalized success and failure vectors
\[
 s=\sqrt2\,\Pi J_* w,\qquad f=\sqrt2\,(I-\Pi)J_*w .
\]
They have norm one by \eqref{eq:half}, and \(J_*w=(s+f)/\sqrt2\). The operator \(J_*J_*^\dagger\) projects onto the image of \(J_*\). The reflection about this image is \(2J_*J_*^\dagger-I\). Since \(J_*^\dagger f=w/\sqrt2\), we have
\[
 (2J_*J_*^\dagger-I)f=\sqrt2 J_*w-f=s.
\]
Thus we can compute the agreement bit into a fresh flag and apply the reflection only on failure. In this ideal procedure, both branches now have the success vector, so the flag is independent of the input. No postselection is needed.

\hd{Replacing the ideal procedure by an efficient one}
Define \(J\) by replacing \(v_j\) with \(u_j\) in the preparation of \(J_*\). The simulator uses \(J\), the same agreement flag, and the controlled reflection \(2JJ^\dagger-I\). To implement this reflection, undo the circuit for \(J\), reflect about the subspace in which every initially clean ancilla is zero, and apply the circuit again. This leaves the unknown input register unrestricted.

By \eqref{eq:unitcloseness} and orthogonality of the guesses, \(\norm{J-J_*}_\infty\le\sqrt{2\epsilon}\). To compare the two reflections, write
\[
 JJ^\dagger-J_*J_*^\dagger=(J-J_*)J^\dagger+J_*(J^\dagger-J_*^\dagger).
\]
The two isometries have norm one, so
\[
 \norm{(2JJ^\dagger-I)-(2J_*J_*^\dagger-I)}_\infty
 \le 4\sqrt{2\epsilon}.
\]
The same bound holds for the controlled versions. Replacing the preparation and then the reflection therefore changes the final vector by at most \(5\sqrt{2\epsilon}\).

For pure states, trace distance is bounded by the norm of the difference of the vectors, since \(1-|z|^2\le2-2\operatorname{Re}z\) for the overlap \(z\). Discarding private registers and performing the verifier's remaining computation cannot increase trace distance. Purifying an arbitrary mixed input proves the same estimate with an untouched reference.

Finally, replace the five rounds one at a time. At each replacement the earlier rounds may have left arbitrary memory, which the single-round estimate allows. The triangle inequality gives total error at most \(25\sqrt{2\epsilon_N}\), negligible in the circuit description length \(N\). This verifies statistical zero knowledge, completing the proof of oracle membership for the near-extreme promise. \donepf

\parthead{The entropy oracle}{Noninteractive membership of entropy approximation}\label{sec:ni}
Theorem~\ref{thm:qea} uses the membership part of~\cite[Theorem 62]{cckv}. We give a verification here to specify the resource precisely. In the noninteractive model the parties begin with polynomially many maximally entangled pairs. The prover sends a single message. On yes instances the joint state of the verifier's initial halves and the message must be statistically simulable in polynomial time. This also suffices for arbitrary subsequent verifier processing.

We first turn a gap in output entropy into a gap in distance from the maximally mixed state. We then test the latter using the shared pairs. In this appendix, all entropies and logarithms are in bits.

\subsection{Concentration of a tensor-power spectrum}
Let the given circuit have description length \(n_0\) and output \(\rho\) on \(l\) qubits. An explicit circuit encoding has \(l\le\poly(n_0)\). We may assume \(1\le k< l\), since for other thresholds the promise has at most one possible answer. Draw an eigenvalue \(\lambda_i>0\) with probability \(\lambda_i\). The variable \(Z=-\log_2\lambda_i\) has mean \(S_2(\rho)\). Very small eigenvalues pose no difficulty since at most \(2^l\) eigenvalues occur and hence
\[
  \Pr[Z>l+b]\le2^{-b}\quad (b\ge0).
\]
Put \(L=l+n_0+10\), \(a=L^4\), \(D=2^{al}\), and \(\omega=\rho^{\otimes a}\). With probability \(1-\delta\) under the eigenvalue weights of \(\omega\), its eigenvalue lies between
\[
 2^{-a(S_2(\rho)+1/2)}
 \quad\text{and}\quad
 2^{-a(S_2(\rho)-1/2)}
\]
for negligible \(\delta\). Indeed, truncate \(Z\) at \(L\). The change in its mean is at most \(2^{l-L}/\ln2\) by integrating the tail, and any truncation among \(a\) draws has probability at most \(a2^{l-L}\). The bounded variables have sample mean within \(1/4\) of their mean except with probability \(2\exp(-a/(8L^2))\), by the same moment argument as in Lemma~\ref{lem:bell}, rescaled to \([0,L]\). Eigenvalue weights of the tensor power are product weights. This proves the claim without requiring any lower bound on the positive eigenvalues.

\subsection{Turning entropy into closeness to uniform}
Set \(r=a(l-k)\). Choose a uniform binary affine map \(F:\F^r\to\F^{2al}\) by sampling its matrix and offset. Choose independent uniform \(u\in\F^r\), conjugate \(\omega\) by the Pauli labelled by \(F(u)\), and discard \(u\). Output the classical description of \(F\) and the quantum state. Conditioned on \(F\), this state is
\[
 \omega_F=2^{-r}\sum_u P_{F(u)}\,\omega\,P_{F(u)} .
\]
This is a polynomial-size circuit. The map description is a uniform flag, so the distance of the entire output \(\sigma\) from uniform equals \(\E_F\dist(\omega_F,I/D)\).

\hd{High entropy}
If \(S_2(\rho)\ge k+1\), project \(\omega\) onto the spectral interval above and normalize, obtaining \(\omega'\) at distance at most \(\delta\). Its purity is bounded by its largest eigenvalue, at most \(2^{-a(k+1/2)}/(1-\delta)\). For distinct \(u,u'\), the labels \(F(u),F(u')\) are independent and uniform. Indeed, their difference is the image of a fixed nonzero vector under a uniform matrix, and the independent offset makes the first value uniform given that difference. Averaging an operator of trace one over Pauli conjugations yields \(I/D\), since every nonidentity Pauli coefficient cancels. In the squared Hilbert--Schmidt norm of the centered average, all cross terms therefore vanish. With \(\omega'_F\) defined as above,
\[
 \E_F\tr\big((\omega'_F-I/D)^2\big)
  =2^{-r}\big(\tr((\omega')^2)-1/D\big).
\]
By Cauchy--Schwarz on the eigenvalues and then on the average, the mean distance for the original state is at most
\[
 \delta+\tfrac12\sqrt{D\,2^{-r}\tr((\omega')^2)}
 \le\delta+\tfrac12\sqrt{2^{-a/2}/(1-\delta)}.
\]

\hd{Low entropy}
If \(S_2(\rho)\le k-1\), the same spectral interval carries mass at least \(1-\delta\) on at most \(2^{a(k-1/2)}\) eigenvectors. For each fixed \(F\), the span of their images under the \(2^r\) conjugating Paulis has dimension at most \(D\,2^{-a/2}\). The projector onto this span accepts \(\omega_F\) with probability at least \(1-\delta\) and the uniform state with probability at most \(2^{-a/2}\). The mean distance is at least \(1-\delta-2^{-a/2}\).

\subsection{One message from shared entanglement}
Let \(U\) denote the uniform state on the entire output register \(A\), including the seed. The verifier takes \(A\) to be its share of maximally entangled qubit pairs (EPR pairs). Purifying the circuit just constructed gives an efficiently preparable vector \(\ket\phi_{AB}\) with marginal \(\sigma\) on \(A\), padding \(B\) if necessary. The prover sends \(B\) and the verifier projects onto \(\ket\phi\).

On a high-entropy instance \(\dist(\sigma,U)\le\delta'\) for negligible \(\delta'\). The purification argument of Appendix~\ref{sec:oracle}, equation~\eqref{eq:purif}, gives a purification of \(U\) with overlap at least \(1-\delta'\) with \(\phi\). The prover can prepare it by an isometry on its halves and fresh ancillas, because these purifications have the same marginal \(U\) as the shared pairs. Acceptance is at least \((1-\delta')^2\). Preparing \(\phi\) directly simulates the entire view to distance at most \(\sqrt{2\delta'}\).

On a low-entropy instance \(\dist(\sigma,U)\ge1-\delta''\) for negligible \(\delta''\). The prover cannot change the marginal \(U\). If its joint state passed the projection with probability \(p\), purification and projection as in Section~\ref{sec:sound} would imply \(\dist(\sigma,U)\le\sqrt{1-p}\). Thus \(p\le 1-(1-\delta'')^2\). This gives the required gap, enlarging the fixed padding in \(L\) if needed. No communication from the verifier occurs. This proves the membership used in Theorem~\ref{thm:qea}.\donepf

\parthead{Uniform Pauli labels}{Randomizing the exceptional Pauli}\label{sec:uniform}
The remark after Theorem~\ref{thm:clifford} applies to both oracle reductions and to the classical Clifford simulation. We give one proof that uses only Clifford operations and fair coins.

The exceptional observable \(Z^s\otimes P\) has special structure. We show that hardness extends to a uniformly random nonidentity \(n\)-qubit Pauli \(Q\) and a uniform sign in \((I+b\gamma Q)/2^n\). The task is to randomize an unknown Pauli by efficient operations while retaining enough information to transform the later query.

\emph{One random step.} Draw a uniform \(n\)-qubit Pauli \(R\), including identity. Conjugate all copies by the same \(U_R=(I+iR)/\sqrt2\). If \(R=I\) its global phase can be omitted. Expanding \(U_R Q U_R^\dagger\) shows that a commuting \(Q\) stays fixed and an anticommuting \(Q\) becomes \(iRQ\). This is a Clifford operation. Rotate the nonidentity factors of \(R\) to \(Z\), compute their parity onto one support qubit with controlled-NOT gates, apply \(e^{i\pi Z/4}\) there, and undo the parity computation and rotations.

\emph{Convergence to the uniform law.} Use the binary labels of Section~\ref{sec:basics}, now on \(n\) qubits. From a nonzero label \(u\) the next label stays at \(u\) with probability \(1/2\) and moves to each anticommuting \(v\) with probability \(4^{-n}\), from the choice \(r=u+v\). The transition matrix is symmetric, so it preserves the uniform law.

For distinct nonzero \(u,v\), exactly \(4^n/4\) labels anticommute with both. Indeed, the commutation formula gives two independent binary equations since \(u,v\) are distinct nonzero binary vectors. For \(u=v\) there are \(4^n/2\) such labels. Summing the probabilities of these two-step paths gives at least \(1/(4\cdot4^n)\) for every target, at least \(1/8\) of the uniform mass. Thus two steps are a mixture of a uniform draw with weight \(1/8\) and a transition preserving uniformity with weight \(7/8\). After \(2n\) steps the chance of no uniform draw is at most \((7/8)^n\), which also bounds the total variation from uniform.

\emph{Decoding.} Record the gates classically. Once the original query is supplied, conjugate it through these gates, decode on the new query, and correct the sign from Pauli multiplication. An independent fair original sign remains fair conditioned on the transformed label. The change in average success from using an approximately uniform label is at most \((7/8)^n\). Any inverse-polynomial advantage for fully uniform Paulis would contradict the corresponding structured-label theorem. All preprocessing gates here are Clifford.

\parthead{PAC Pauli boxes}{PAC Pauli boxes}\label{sec:PAC-Pauli-boxes}

We provide here a proof of Theorem~\ref{thm:pac}.

\hd{A constructive covering lemma}
Identify a Pauli \(P_p\) with its label \(p\in\F^{2n}\) as in Section~\ref{sec:basics}. A subspace \(V\) is \emph{isotropic} if \([u,v]=0\) for every \(u,v\in V\). Equivalently, all the Paulis labelled by \(V\) commute. The anticommutation graph of a set \(T\) joins two labels when their Paulis anticommute. Its clique number is the largest size of a pairwise anticommuting subset. The next lemma gives a direct symplectic proof of the covering bound needed here, related to the coloring result of King \emph{et al.}~\cite[Lemma~11]{king}.

\begin{lemma}[Covering an explicit list]\label{lem:paccover}
If a finite list \(T\subseteq\F^{2n}\) has anticommutation clique number at most \(k\ge1\), one can cover it by at most \((2n+1)^{k-1}\) isotropic subspaces. Given the list and the bound \(k\), one can compute a basis for each subspace in time polynomial in \(n\) and \(|T|\) for fixed \(k\).
\end{lemma}
\begin{proof}
When \(k=1\) every pair commutes. By bilinearity the span of \(T\) is isotropic, so one subspace suffices. For the empty list use \(\{0\}\).

For \(k\ge2\), select labels \(b_1,\ldots,b_d\) from \(T\) forming a basis of its span. One can scan the list and keep a label whenever it is outside the span of those already kept. There are at most \(2n\) such labels. Put \(u\in T\) into \(T_0\) if it commutes with every \(b_i\). Otherwise put it into \(T_i\) for the first \(i\) with \([u,b_i]=1\).
\begin{itemize}
 \item Every label in \(T_0\) commutes with the whole span of \(T\). Thus the span of \(T_0\) is isotropic.
 \item In \(T_i\) for \(i\ge1\), any clique can be enlarged by adjoining \(b_i\). Indeed, \(b_i\in T\) and it anticommutes with every member of \(T_i\). Therefore each such part has clique number at most \(k-1\).
\end{itemize}
Cover \(T_0\) by its span and recurse on the nonempty remaining parts. By induction the number of subspaces is at most
\[
 1+d(2n+1)^{k-2}\le(2n+1)^{k-1}.
\]
The recursion has depth at most \(k-1\) and uses only binary elimination and pairings of listed vectors. No step requires finding a maximum clique.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pac}]
If \(\eps\ge1\), the zero program suffices. For \(0<\eps<1\) we may use a fixed rational tolerance, decreasing it if necessary. Write \(\mu_P=\tr(P\rho)\) and \(S_u=\{P:|\mu_P|>u\}\). An answer of zero is accurate outside \(S_\eps\). It therefore suffices to find a cover \(C\) for which \(\nu(S_\eps\setminus C)\le\eta\) and to estimate all expectations on \(C\). Set
\[
 k=\left\lceil16/\eps^2\right\rceil,\qquad K=(2n+1)^{k-1},
 \qquad M=\left\lceil\frac{4Kn^2\ln 2+\ln(3/\delta)}{\eta}\right\rceil .
\]

\step{Find and cover the significant sampled queries}
Draw \(P_1,\ldots,P_M\) independently from \(\nu\). For each \(P_i\), measure it separately on
\[
 N_0=\left\lceil\frac{32}{\eps^2}\ln\frac{6M}{\delta}\right\rceil
\]
fresh copies and let \(\widehat\mu_i\) be the mean of the signs. The concentration estimate in the proof of Lemma~\ref{lem:bell} and a union bound give
\(\max_i|\widehat\mu_i-\mu_{P_i}|\le\eps/4\) except with probability at most \(\delta/3\).
Keep the labels with \(|\widehat\mu_i|>\eps/2\), discarding duplicates, and call the resulting set \(S'\). On this event,
\[
 S_\eps\cap\{P_1,\ldots,P_M\}\subseteq S'\subseteq S_{\eps/4}.
\]

To see why the cover is small, take any pairwise anticommuting set \(A\) and form \(H=\sum_{P\in A}\mu_P P\). With \(u=\sum_{P\in A}\mu_P^2\), the cross terms cancel in the square, giving \(H^2=uI\). Thus \(u=\tr(\rho H)\le\norm{H}_\infty=\sqrt u\), so \(u\le1\). If \(A\subseteq S'\), each term exceeds \(\eps^2/16\). Hence the clique number of \(S'\) is at most \(k\).

Apply Lemma~\ref{lem:paccover} to the explicit list \(S'\), obtaining \(C=\bigcup_{j=1}^K V_j\), padding with \(\{0\}\) if necessary. We identify a subspace with the Paulis it labels when writing this union. To bound the running time on every outcome, return the zero program if the recursion reaches \(k=1\) with a noncommuting list. This cannot happen when all preliminary estimates are accurate.

\step{Control the probability of missing a significant query}
The cover depends on the sample. A guarantee for one cover fixed in advance would therefore be insufficient. Each subspace has a description by a \(2n\times 2n\) binary matrix whose rows are a basis padded with zeros. There are at most \(2^{4Kn^2}\) ordered lists of \(K\) such descriptions, hence at most that many possible unions.

For a fixed \(C\) with \(\nu(S_\eps\setminus C)>\eta\), the probability that all \(M\) queries miss \(S_\eps\setminus C\) is at most \((1-\eta)^M\). A union bound over the descriptions gives
\[
 \Pr\!\left[\exists C:\ \nu(S_\eps\setminus C)>\eta,\
  S_\eps\cap\{P_1,\ldots,P_M\}\subseteq C\right]
 \le 2^{4Kn^2}e^{-\eta M}\le\delta/3 .
\]
This estimate concerns the original independent queries, before conditioning on any measurement outcomes. Outside this bad event, if the preliminary estimates are accurate, our chosen cover satisfies \(\nu(S_\eps\setminus C)\le\eta\).

\step{Build a record that answers every covered query}
For each \(V_j\) jointly measure the commuting Paulis of a basis on
\[
 N_1=\left\lceil\frac{2}{\eps^2}\ln\frac{6K\,4^n}{\delta}\right\rceil
\]
fresh copies, storing the basis labels and one row of outcome signs per copy. The commuting measurements can be made successively on each copy. For example, an ancilla prepared in \(\ket{+}\), a controlled Pauli and an \(X\) measurement of the ancilla implement the two spectral projections of that Pauli. The projections commute, so each row is a joint outcome.

On query \(P\), use Gaussian elimination to find the first \(V_j\) containing its label. If none exists, return zero. Otherwise express the label in the stored basis. For basis Paulis \(Q_i\) and coefficients \(a_i\in\F\) this gives
\[
 P=\sigma\prod_i Q_i^{a_i},\qquad \sigma\in\{\pm1\}.
\]
The sign \(\sigma\) is obtained by multiplying the Pauli strings. If the stored outcome in row \(h\) for \(Q_i\) is \(z_{hi}\), return
\[
 B(P)=\frac{1}{N_1}\sum_{h=1}^{N_1}\sigma\prod_i z_{hi}^{a_i}.
\]
Each summand is the eigenvalue of \(P\) on that joint outcome and has mean \(\mu_P\). Conditioned on the chosen cover, the new copies are independent. The probability that any such estimate in any basis errs by more than \(\eps\) is at most \(2K4^n e^{-N_1\eps^2/2}\le\delta/3\). Correlation between different queries answered from the same rows causes no problem for this union bound.

\step{Combine the guarantees}
Outside three events of total probability at most \(\delta\), all covered queries are accurate, and an uncovered query fails only if it belongs to \(S_\eps\setminus C\). Its probability is at most \(\eta\). The construction uses \(M\) sampled queries and at most \(MN_0+KN_1\) copies. For fixed \(\eps\) these numbers are polynomial in the stated parameters. The record stores only bases and signs. Construction and evaluation use the basis descriptions without enumerating any subspace. The exponent in the polynomial depends on \(\eps\) through \(k\).
\end{proof}

\hd{Where the computational saving occurs}
The rapid-retrieval compression of King \emph{et al.}~\cite[Corollary~12]{king} guarantees accuracy for every Pauli at fixed error with exponential construction time. Here the learner searches only its polynomial list of sampled questions. Counting covers certifies what this search may miss. The resulting promise is distributional. Even a single exceptional query outside the cover can violate Definition~\ref{def:pauli-box}.

\markright{References}


\end{document}